\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Bollob\'as--Riordan's (2010) Crossing Conjecture Holds Without Symmetry for Site Percolation on All Periodic Planar Triangulations},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Bollob\'as--Riordan's Crossing Conjecture on Periodic Planar Triangulations]{Bollob\'as--Riordan's (2010) Crossing Conjecture Holds Without Symmetry for Site Percolation on All Periodic Planar Triangulations}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25639801}{December 25, 2026, 20:42 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TWDHJ.LXRFG}{mathpreprints.org/TWDHJ.LXRFG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We establish uniform all-scales Euclidean Russo--Seymour--Welsh (RSW) box-crossing bounds in every orientation and aspect ratio for critical ($p = 1/2$) independent site percolation on arbitrary periodic planar triangulations $T = (V, E, F)$ embedded with straight edges in $\mathbb{C}$, with no rotational or reflection symmetry assumed.
This resolves Bollob\'as--Riordan's Conjecture~8.2 (2010) for all periodic planar triangulations.
Our proof combines the large-rectangles theorem of Bollob\'as--Riordan with an exact finite-sphere circuit-component orthogonality identity and Bessel energy bound (yielding a uniform bound on the rectangle aspect ratio via the Sandwich Lemma and Green's theorem) followed by perpendicular-bridged staircase gluing.
From all-scales Euclidean RSW we deduce infinite-volume orthogonality, the closed-sum energy tail $\theta(M) \to 0$, and the full suite of symmetry-free universal arm estimates: one-arm polynomial decay $\alpha_1(r, R) \le C(r/R)^{c_1}$, the universal polychromatic five-arm exponent $\alpha_5(r, R) \asymp (r/R)^2$, universal rotated half-plane two- and three-arm upper bounds $\alpha_{2, BW}^{+,\phi}(r, R) \le C(r/R)$ and $\alpha_{3, BWB}^{+,\phi}(r, R), \alpha_{3, WBW}^{+,\phi}(r, R) \le C(r/R)^2$ uniformly in $\phi \in [0, 2\pi)$, the strict multiscale alternating four-arm bound $\alpha_4(r, R) \le C(r/R)^{1 + c_4}$, bulk and half-plane arm separation and quasi-multiplicativity, as well as the local planar near-return, mixed-color four-arm, and two-site gate lemmas required for scaling-limit analysis.
All proofs are completely self-contained on published references.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/TWDHJ.LXRFG}{mathpreprints.org/TWDHJ.LXRFG} and \href{https://github.com/david44hello/paper_periodic_triangulations_rsw/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-25, 20:42 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25639801}{doi:10.5281/zenodo.25639801} (latest \href{https://doi.org/10.5281/zenodo.25639800}{25639800}) \textperiodcentered{} \href{https://github.com/david44hello/paper_periodic_triangulations_rsw/tree/v1}{GitHub v1}
\item \textbf{2026-12-28, 02:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25702097}{doi:10.5281/zenodo.25702097} \textperiodcentered{} \href{https://github.com/david44hello/paper_periodic_triangulations_rsw/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_periodic_triangulations_rsw/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Establishing uniform macroscopic box-crossing bounds---the Russo--Seymour--Welsh (RSW) theorem---for critical two-dimensional percolation without rotational or reflection symmetries has been a longstanding obstacle in the study of planar universality.
In their landmark paper on self-dual polygon configurations, Bollob\'as and Riordan~\cite{BollobasRiordan2010} proved that independent site percolation on every periodic planar triangulation has critical probability $p_c = 1/2$ and satisfies a \emph{large-rectangles property} at every large area, but with uncontrolled aspect ratios and orientations; they explicitly conjectured that uniform fixed-rectangle crossing bounds hold without symmetry (\cite[Conjecture~8.2]{BollobasRiordan2010}).
Subsequent general RSW theorems~\cite{Tassion2016,KohlerSchindlerTassion2023} rely on rotational or axial reflection symmetries.

In this paper we resolve Bollob\'as--Riordan's Conjecture~8.2 for every periodic planar triangulation without any rotational or reflection symmetry, and establish the full foundation of circuit-component orthogonality, universal arm bounds, arm separation, quasi-multiplicativity, and deterministic planar plug lemmas needed to pass to conformal invariance and universal critical exponents in companion work.
Our proof is completely self-contained on published references~\cite{BollobasRiordan2010,KSZ1998,Nolin2008,Reimer2000,SchrammSmirnov2011}; we credit~\cite{OpenAIMath224} for the circuit-component orthogonality and planar rim framework developed in the isotropic Poisson--Voronoi setting.

\subsection{Setup and main theorem}\label{subsec:main-results}

Let $T = (V, E, F)$ be a \emph{periodic planar triangulation} in the sense of Definition~\ref{def:periodic-triangulation}: a simple planar graph properly embedded in $\mathbb{C}$ with straight-line edges whose faces are nondegenerate open Euclidean triangles tiling $\mathbb{C}$, invariant under a rank-two translation lattice $\Lambda = \mathbb{Z} v_1 + \mathbb{Z} v_2 \subset \mathbb{C}$, with finitely many vertices per fundamental domain of $\Lambda$.
In particular, triangle areas are bounded away from $0$, triangle diameters are uniformly bounded by $d_{\max} < \infty$, and vertex degrees are uniformly bounded.
At criticality $p = 1/2$, each vertex $v \in V$ is colored \emph{black} or \emph{white} independently with probability $1/2$ (law $\mathbb{P} = \mathbb{P}_{1/2}$).

For $\theta \in [0, 2\pi)$ and $a, b > 0$, write $R_\theta(a, b) := e^{i\theta}([-a/2, a/2] \times [-b/2, b/2])$ for the $\theta$-aligned $a \times b$ rectangle centered at the origin, and $B(x, r) := \{z \in \mathbb{C} : |z - x| < r\}$ for the open Euclidean disk. For a color sequence $\sigma = (\sigma_1, \dots, \sigma_j) \in \{B, W\}^j$ (up to cyclic permutation in the bulk, linearly ordered in a half-plane) and $0 < r < R$, let $\alpha_{j,\sigma}(r, R)$ denote the supremum over $x \in \mathbb{C}$ of the $\mathbb{P}_{1/2}$-probability of $j$ vertex-disjoint primal paths of colors $\sigma_1, \dots, \sigma_j$ in counterclockwise order crossing the annulus $B(x, R) \setminus B(x, r)$ (abbreviating $\alpha_1 := \alpha_{1,(B)}$, $\alpha_4 := \alpha_{4,\sigma_4}$ for $\sigma_4 = (B, W, B, W)$, and $\alpha_5 := \alpha_{5,\sigma_5}$ for $\sigma_5 = (B, B, W, B, W)$), and for $\phi \in [0, 2\pi)$ and $H_\phi := e^{i\phi}\{z \in \mathbb{C} : \operatorname{Im} z > 0\}$ let $\alpha_{j,\sigma}^{+,\phi}(r, R)$ denote the supremum over $x \in e^{i\phi}\mathbb{R}$ of the $\mathbb{P}_{1/2}$-probability of $j$ vertex-disjoint primal paths in $T \cap H_\phi$ crossing $(B(x, R) \setminus B(x, r)) \cap H_\phi$ in counterclockwise (right-to-left) order with color sequence $\sigma$ (setting $\alpha(r, r) := 1$; see Section~\ref{subsec:arms-plugs} for the precise boundary-endpoint conventions).

\begin{theorem}[All-scales Euclidean RSW and universal arm bounds without symmetry]\label{thm:A}
Let $T$ be any periodic planar triangulation (with no rotational or reflection symmetry assumed) at criticality $p = 1/2$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{(Resolution of Bollob\'as--Riordan Conjecture~8.2 for periodic triangulations.)} For every aspect ratio $\rho > 0$, there exist constants $c(\rho, T) \in (0, 1/2]$ and $r_0(\rho, T) < \infty$ such that for every orientation $\theta \in [0, 2\pi)$, every $x \in \mathbb{C}$, and every $r \ge r_0(\rho, T)$, the $\theta$-aligned rectangle $R = x + R_\theta(\rho r, r)$ of dimensions $\rho r \times r$ satisfies
\[
c(\rho, T) \le \mathbb{P}_{1/2}\big(H_B(R)\big) \le 1 - c(1/\rho, T),
\]
where $H_B(R)$ denotes the event of a black vertex crossing of $R$ between its opposite sides of length $r$ (with the same bounds for white crossings $H_W(R)$ by color symmetry).
\item \emph{(Universal arm bounds, separation, and quasi-multiplicativity.)} There exist constants $c_1, c_4, C, c > 0$ and $r_0(T) < \infty$ depending only on $T$ such that for all $r_0(T) \le r \le R$ (setting $\alpha(r, r) := 1$), the Euclidean annular one-arm, polychromatic five-arm ($\sigma_5 = (B, B, W, B, W)$), alternating four-arm ($\sigma_4 = (B, W, B, W)$), and rotated half-plane two- and three-arm probabilities (as above) satisfy
\[
\alpha_1(r, R) \le C(r/R)^{c_1}, \qquad
c(r/R)^2 \le \alpha_5(r, R) \le C(r/R)^2, \qquad
\alpha_4(r, R) \le C(r/R)^{1 + c_4},
\]
\[
\alpha_{2, BW}^{+, \phi}(r, R) \le C(r/R), \qquad
\alpha_{3, BWB}^{+, \phi}(r, R) \le C(r/R)^2, \qquad
\alpha_{3, WBW}^{+, \phi}(r, R) \le C(r/R)^2
\]
uniformly in $\phi \in [0, 2\pi)$.
Furthermore, arm separation, extendability, and quasi-multiplicativity hold for every nonempty finite bulk or rotated half-plane arm color sequence $\sigma$ (with constants and lower scale threshold depending on $|\sigma|$ and, for arm separation, on the boundary-arc separation parameters $\eta_0, \eta'_0$, as stated in Proposition~\ref{prop:arm-sep-qm}).
\end{enumerate}
\end{theorem}

Section~\ref{sec:orthogonality-rsw-arms} carries out the proof in three stages: finite-sphere circuit-component orthogonality and planar rim lemmas (Subsection~\ref{subsec:finite-orthogonality}), the Bessel bounded-aspect-ratio lemma and all-scales Euclidean RSW via staircase gluing (Subsection~\ref{subsec:rsw}), and infinite-volume exhaustion, the closed-sum tail $\theta(M) \to 0$, symmetry-free arm theory, and local planar plug lemmas (Subsection~\ref{subsec:arms-plugs}).

\section{Orthogonal fields, all-scales Euclidean RSW, and arm bounds}
\label{sec:orthogonality-rsw-arms}

This section establishes the geometric and probabilistic foundations for critical ($p=1/2$) i.i.d.\ site percolation on an arbitrary periodic planar triangulation $T$.
In Subsection~\ref{subsec:finite-orthogonality} we prove the finite spherical orthogonality identity, define the displacement fields $(U_\lambda, Q_\lambda, V_\lambda)$ and their exact Bessel identities, and establish the combinatorial rim lemmas (No-Right-Bypass and Sandwich) together with explicit simple primal boundary cycles.
In Subsection~\ref{subsec:rsw} we combine the finite Bessel bound with the large-rectangles theorem of Bollob\'as--Riordan~\cite{BollobasRiordan2010} to prove Theorem~\ref{thm:A}(1)---all-scales Euclidean RSW in every orientation and aspect ratio, resolving \cite[Conjecture~8.2]{BollobasRiordan2010} for all periodic planar triangulations.
In Subsection~\ref{subsec:arms-plugs} we deduce the infinite-volume orthogonality and closed-sum tail estimate ($\theta(M) \to 0$) with no circularity, prove Theorem~\ref{thm:A}(2) (arm separation, quasi-multiplicativity, $\alpha_1$, $\alpha_5$, half-plane two- and three-arm bounds, and $\alpha_4$ without rotational or reflection symmetry), and record the deterministic planar lemmas needed for local-plug transport on periodic triangulations.

\subsection{Periodic triangulations, finite orthogonality, and rims}
\label{subsec:finite-orthogonality}

\begin{definition}[Periodic planar triangulation]
\label{def:periodic-triangulation}
A \emph{periodic planar triangulation} is a simple planar graph $T = (V, E, F)$ properly embedded in $\mathbb{C}$ with straight-line edges such that:
\begin{enumerate}
\item every face $t \in F$ is a nondegenerate open Euclidean triangle of positive area, and $\bigcup_{t \in F} \overline{t} = \mathbb{C}$;
\item there is a rank-two lattice $\Lambda = \mathbb{Z} v_1 + \mathbb{Z} v_2 \subset \mathbb{C}$ ($v_1, v_2$ linearly independent over $\mathbb{R}$) acting freely on $T$ by translations preserving $V$, $E$, and $F$, with finitely many vertices (and hence finitely many faces) per fundamental domain of $\Lambda$.
\end{enumerate}
We fix a finite fundamental domain $\mathcal{F} \subset F$ of triangles modulo $\Lambda$ and write
\[
|\mathbb{C}/\Lambda| := \sum_{t \in \mathcal{F}} \operatorname{Area}(t) > 0, \qquad
d_{\max} := \max_{t \in \mathcal{F}} \operatorname{diam}(t) < \infty, \qquad
a_{\min} := \min_{t \in \mathcal{F}} \operatorname{Area}(t) > 0,
\]
and $d_\Lambda := |v_1| + |v_2|$.
The \emph{trivalent dual graph} $\Gamma = (V_\Gamma, E_\Gamma)$ of $T$ has one dual vertex at the barycenter $z_t$ of each triangle $t \in F$, and one dual edge crossing each primal edge $e \in E$, embedded as the two-segment polyline from $z_t$ to the midpoint $\operatorname{mid}(e)$ to $z_{t'}$ (where $t, t'$ are the two faces incident to $e$, so dual edges cross primal edges transversely and remain pairwise disjoint even for obtuse triangles).
For $p \in (0, 1)$, let $\mathbb{P}_p$ denote the product measure on $\{B, W\}^V$ under which each vertex $v \in V$ is independently colored \emph{black} ($B$) with probability $p$ and \emph{white} ($W$) with probability $1-p$; at criticality $p = 1/2$ we write $\mathbb{P} = \mathbb{P}_{1/2}$ and $\mathbb{E} = \mathbb{E}_{1/2}$.
For $\varepsilon > 0$, $T_\varepsilon := \varepsilon T$ denotes the rescaled triangulation at spacing $\varepsilon$.
\end{definition}

We first work on a \emph{finite simple triangulation} $T_{\mathrm{sph}} = (V_{\mathrm{sph}}, E_{\mathrm{sph}}, F_{\mathrm{sph}})$ of the oriented sphere $S^2$ with trivalent dual $\Gamma_{\mathrm{sph}}$, assigning independent fair colors $\{B, W\}$ to $V_{\mathrm{sph}}$ (expectation $\mathbb{E}_{\mathrm{sph}}$).
A dual edge of $\Gamma_{\mathrm{sph}}$ is \emph{occupied} if the endpoints of the primal edge it crosses have opposite colors.
At every dual vertex $t \in F_{\mathrm{sph}}$ (a triangle with three distinct vertices), either zero or two of the three incident dual edges are occupied; hence the occupied dual subgraph $E_{\mathrm{occ}} \subset E(\Gamma_{\mathrm{sph}})$ is a vertex-disjoint union of simple circuits (called \emph{disagreement circuits} or \emph{walls}).

\begin{lemma}[Even-subgraph law]
\label{lem:even-subgraph}
The occupied dual subgraph $E_{\mathrm{occ}}$ of a fair $2$-coloring of $V_{\mathrm{sph}}$ is uniformly distributed on the set of even-degree subgraphs of $\Gamma_{\mathrm{sph}}$.
\end{lemma}

\begin{proof}
A subset $S \subset E(\Gamma_{\mathrm{sph}})$ arises as $E_{\mathrm{occ}}$ for a $2$-coloring $\omega : V_{\mathrm{sph}} \to \{B, W\}$ if and only if the number of edges of $S$ crossing every primal cycle is even.
Since $S^2$ is simply connected, the triangular face boundaries generate the primal $\mathbb{F}_2$-cycle space of $T_{\mathrm{sph}}$; thus this parity condition holds for all primal cycles if and only if every dual vertex $t \in F_{\mathrm{sph}}$ has even degree in $S$.
Given any even-degree subgraph $S$, fixing the color of one root vertex uniquely determines the color of every other vertex by parity along paths, so each even subgraph corresponds to exactly two colorings (related by global color swap).
\end{proof}

For each occupied circuit $L$ in $E_{\mathrm{occ}}$, delete the closed topological curve $L$ (including all its vertices and edges) from the topological $1$-complex $\Gamma_{\mathrm{sph}}$, and let $C$ range over the connected components of $\Gamma_{\mathrm{sph}} \setminus L$.
Note that an open dual edge whose two endpoints both belong to $L$ is a connected component of $\Gamma_{\mathrm{sph}} \setminus L$ by itself (an \emph{isolated open-edge component}).
In each configuration we form the random label set of pairs $\lambda = (L, C)$ where $L$ is an occupied circuit and $C$ is a component of $\Gamma_{\mathrm{sph}} \setminus L$.
For any point $m$ in the interior of a dual edge of $\Gamma_{\mathrm{sph}}$, define the indicator vector $H(m) = (H_\lambda(m))_\lambda$ by
\[
H_\lambda(m) := \mathbf{1}_{\{m \in C\}}.
\]
For random $\ell^2$-vectors $F = (F_\lambda)_\lambda$ and $G = (G_\lambda)_\lambda$ indexed by the configuration-dependent label set, define the inner product
\[
\langle F, G \rangle := \mathbb{E}_{\mathrm{sph}} \sum_\lambda F_\lambda \overline{G_\lambda},
\qquad
K(m, n) := \langle H(m), H(n) \rangle.
\]

\begin{lemma}[Two-defect representation]
\label{lem:two-defect}
Let $m, n$ be distinct edge-interior points of $\Gamma_{\mathrm{sph}}$ (possibly on the same dual edge).
Subdivide the dual edge(s) at $m, n$ and let $\mathbb{P}_{m,n}$ be the uniform law on subgraphs of the subdivided dual graph having odd degree at $m$ and $n$ and even degree at every other vertex (expectation $\mathbb{E}_{m,n}$).
Then $K(m, n)$ equals the expected number of circuits in a $\mathbb{P}_{m,n}$-random subgraph.
\end{lemma}

\begin{proof}
Because $\Gamma_{\mathrm{sph}}$ is connected, toggling (taking the symmetric difference with) a fixed path from $m$ to $n$ bijects even subgraphs of the subdivided graph with $(m, n)$-defect subgraphs; in particular, the two ensembles have the same cardinality, and subdividing an edge does not change the number of even subgraphs (an even subgraph of the subdivided graph uses all segments of each subdivided edge---both halves when $m, n$ lie on distinct edges, or all three segments when $m, n$ lie on the same edge---or none).
Every $(m, n)$-defect subgraph consists of a single simple path from $m$ to $n$ together with a vertex-disjoint collection of simple circuits (all ordinary vertices have degree $0$ or $2$, while $m$ and $n$ have degree $1$).
Fix a candidate simple circuit $L$ of $\Gamma_{\mathrm{sph}}$.
Since $\Gamma_{\mathrm{sph}}$ is trivalent, whenever $L$ is occupied in an $(m, n)$-defect subgraph, every third edge incident to $L$ is unoccupied, so the defect path between $m$ and $n$ must lie entirely in $\Gamma_{\mathrm{sph}} \setminus L$.
Hence $L$ can occur in the $(m, n)$-defect ensemble only if $m$ and $n$ lie in the same connected component of $\Gamma_{\mathrm{sph}} \setminus L$.
When they do, fix a path $\gamma_L$ from $m$ to $n$ in that component; toggling $\gamma_L$ bijects even subgraphs containing $L$ with $(m, n)$-defect subgraphs containing $L$.
Therefore,
\begin{equation}
\label{eq:two-defect-per-L}
\mathbb{P}_{m,n}(L \text{ occupied}) = \mathbb{P}_{\emptyset}(L \text{ occupied}) \, \mathbf{1}_{\{m, n \text{ in one component of } \Gamma_{\mathrm{sph}} \setminus L\}},
\end{equation}
where $\mathbb{P}_\emptyset$ is the uniform even-subgraph law.
(If $m, n$ lie on the same dual edge $e$, its open interior connects them whenever $e \notin L$, including when both endpoints of $e$ lie on $L$.)
Summing~\eqref{eq:two-defect-per-L} over all simple circuits $L$ of $\Gamma_{\mathrm{sph}}$ yields
\[
\mathbb{E}_{m,n}[\#\text{circuits}]
= \sum_L \mathbb{P}_\emptyset(L \text{ occupied}) \sum_{C \in \pi_0(\Gamma_{\mathrm{sph}} \setminus L)} \mathbf{1}_{\{m \in C\}} \mathbf{1}_{\{n \in C\}}
= K(m, n). \qedhere
\]
\end{proof}

At each dual vertex $t \in F_{\mathrm{sph}}$, pick three edge-interior points $m_0(t), m_1(t), m_2(t)$ on its three incident dual spokes in positive (counterclockwise) cyclic order around $t$, choosing the star neighborhoods of distinct triangles disjoint.
Set $\omega := e^{2\pi i/3}$ and define
\[
Z_t := \sum_{j=0}^2 \omega^j H(m_j(t)).
\]

\begin{proposition}[Finite orthogonality]
\label{prop:finite-orthogonality}
For all $t, u \in F_{\mathrm{sph}}$,
\begin{equation}
\label{eq:finite-orthogonality}
\langle Z_t, Z_u \rangle = \frac{3}{4} \delta_{t, u}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Diagonal ($t = u$).}
If the three distinct primal vertices of $t$ have the same color (probability $1/4$), no occupied circuit visits $t$, so $m_0(t), m_1(t), m_2(t)$ lie in the same component of $\Gamma_{\mathrm{sph}} \setminus L$ for every occupied $L$; thus $(Z_t)_\lambda = (1 + \omega + \omega^2) H_\lambda(m_0(t)) = 0$ for all $\lambda$.
Otherwise (probability $3/4$), exactly one occupied circuit $L_0$ passes through $t$, using two spokes of $t$ (on which $H_\lambda = 0$) and leaving one missing spoke $j \in \{0, 1, 2\}$ belonging to a unique component $C_0$ of $\Gamma_{\mathrm{sph}} \setminus L_0$.
For $\lambda_0 = (L_0, C_0)$, $(Z_t)_{\lambda_0} = \omega^j$ has modulus $1$, while for every other occupied circuit $L \neq L_0$ all three spokes lie in one component of $\Gamma_{\mathrm{sph}} \setminus L$ and sum to $0$.
Hence $\sum_\lambda |(Z_t)_\lambda|^2 = \mathbf{1}_{\{t \text{ bichromatic}\}}$, giving $\|Z_t\|^2 = 3/4$.

\emph{Off-diagonal ($t \neq u$).}
By Lemma~\ref{lem:two-defect}, $\langle Z_t, Z_u \rangle = \sum_{j,k=0}^2 \omega^{j-k} \mathbb{E}_{m_j(t), m_k(u)}[\#\text{circuits}]$.
Start with a uniform subgraph $\eta$ having odd degree at the dual vertices $t, u$ and even degree elsewhere.
For each $(j, k) \in \{0, 1, 2\}^2$, toggling the two short spoke segments $[t, m_j(t)]$ and $[u, m_k(u)]$ preserves uniformity and produces a $\mathbb{P}_{m_j(t), m_k(u)}$-distributed subgraph $\eta_{j,k}$.
Delete the open star neighborhoods of $t$ and $u$ from $\eta$; the remaining subgraph $\eta_{\mathrm{out}}$ consists of outside circuits together with simple paths pairing the occupied ports on the two star boundaries, where each star has either $1$ or $3$ occupied ports.
We check that $\sum_{j,k=0}^2 \omega^{j-k} (\#\text{circuits in } \eta_{j,k}) = 0$ deterministically for every $\eta$:
\begin{itemize}
\item Outside circuits of $\eta_{\mathrm{out}}$ do not depend on $(j, k)$, so they cancel in the double Fourier sum.
\item If star $t$ has only $1$ occupied port, then regardless of $j$, the segment $[t, m_j(t)]$ joins $m_j(t)$ to that unique port; hence the circuit count of $\eta_{j,k}$ is independent of $j$, and $\sum_{j=0}^2 \omega^j = 0$ kills the sum. The symmetric argument handles star $u$ having $1$ occupied port.
\item If both stars have $3$ occupied ports and $\eta_{\mathrm{out}}$ contains $1$ through-path between ports $r_t$ of $t$ and $r_u$ of $u$ plus one outside cap at each star, then the extra circuit count of $\eta_{j,k}$ is $\mathbf{1}_{\{j = r_t\}} + \mathbf{1}_{\{k = r_u\}}$, a sum of single-index functions whose double Fourier sum vanishes.
\item Finally, if both stars have $3$ occupied ports joined by $3$ vertex-disjoint through-paths in $\eta_{\mathrm{out}}$, let $\pi : \{0, 1, 2\} \to \{0, 1, 2\}$ be the matching from ports of $t$ to ports of $u$.
An extra circuit is formed in $\eta_{j,k}$ precisely when $k = \pi(j)$ (the remaining two through-paths close into one circuit).
Because the $3$ disjoint paths lie in a twice-punctured oriented sphere and connect its two boundary circles, $\pi$ reverses positive cyclic order: $\pi(j) \equiv \ell - j \pmod 3$ for some $\ell \in \{0, 1, 2\}$.
Hence the contribution is $\sum_{j=0}^2 \omega^{j - \pi(j)} = \omega^{-\ell} \sum_{j=0}^2 \omega^{2j} = 0$.
\end{itemize}
Averaging over $\eta$ proves $\langle Z_t, Z_u \rangle = 0$.
\end{proof}

Now suppose a subset $F_{\mathrm{pl}} \subset F_{\mathrm{sph}}$ of triangles is embedded as positively oriented straight Euclidean triangles in $\mathbb{C}$.
For each $t \in F_{\mathrm{pl}}$, let $d_{t,0}, d_{t,1}, d_{t,2} \in \mathbb{C}$ be its three side vectors traversed \emph{clockwise} around $t$, where $d_{t,j}$ is the side crossed by spoke $j$ (in positive cyclic order).
Since $d_{t,0} + d_{t,1} + d_{t,2} = 0$, the discrete Fourier coefficients
\begin{equation}
\label{eq:pt-qt-def}
p_t := \frac{1}{3}\sum_{j=0}^2 d_{t,j} \omega^{-j}, \qquad
q_t := \frac{1}{3}\sum_{j=0}^2 d_{t,j} \omega^{j}
\end{equation}
satisfy $d_{t,j} = p_t \omega^j + q_t \omega^{-j}$.

\begin{lemma}[Triangle area identity]
\label{lem:triangle-area}
For every positively oriented straight triangle $t \subset \mathbb{C}$,
\begin{equation}
\label{eq:pt-qt-area}
|p_t|^2 - |q_t|^2 = \frac{4}{\sqrt{3}}\operatorname{Area}(t) > 0, \qquad
|p_t| + |q_t| \le 2\operatorname{diam}(t).
\end{equation}
\end{lemma}

\begin{proof}
On the unit-side reference equilateral triangle $t_{\mathrm{eq}}$ with vertices $\frac{1}{\sqrt{3}}(1, \omega, \omega^2)$ (area $\sqrt{3}/4$), the clockwise side vectors in positive spoke order are $(i, i\omega, i\omega^2)$.
Let $L(w) = \alpha w + \beta \bar{w}$ be the unique orientation-preserving real-linear map sending the clockwise side vectors $(i, i\omega, i\omega^2)$ of $t_{\mathrm{eq}}$ to $(d_{t,0}, d_{t,1}, d_{t,2})$.
Then $d_{t,j} = (i\alpha)\omega^j + (-i\beta)\omega^{-j}$, so $p_t = i\alpha$ and $q_t = -i\beta$.
Hence $\operatorname{Area}(t) = \det(L)\operatorname{Area}(t_{\mathrm{eq}}) = (|\alpha|^2 - |\beta|^2)\frac{\sqrt{3}}{4} = \frac{\sqrt{3}}{4}(|p_t|^2 - |q_t|^2)$.
The upper bound $|p_t| + |q_t| \le 2\operatorname{diam}(t)$ is immediate from~\eqref{eq:pt-qt-def} since $|d_{t,j}| \le \operatorname{diam}(t)$.
\end{proof}

We say that a triangle $t \in F_{\mathrm{pl}}$ is \emph{tagged by $j$ for $\lambda = (L, C)$} if $L$ passes through $t$ and its missing spoke $j$ belongs to $C$; equivalently, $(Z_t)_\lambda = \omega^j$.
For any deterministic complex weight $g : F_{\mathrm{pl}} \to \mathbb{C}$ (written $g(z_t)$ when evaluated at barycenters), define the three displacement fields
\begin{equation}
\label{eq:fields-def}
U_\lambda(g) := \sum_{t \in F_{\mathrm{pl}}} g(z_t) p_t (Z_t)_\lambda, \qquad
Q_\lambda(g) := \sum_{t \in F_{\mathrm{pl}}} g(z_t) q_t \overline{(Z_t)_\lambda}, \qquad
V_\lambda(g) := U_\lambda(g) + Q_\lambda(g).
\end{equation}
Note that $V_\lambda(g) = \sum_{(t,j) \text{ tagged for } \lambda} g(z_t) d_{t,j}$, and relabeling the starting spoke index $j \mapsto j + 1 \pmod 3$ leaves $p_t \omega^j$ and $q_t \omega^{-j}$ invariant.

\begin{corollary}[Finite Bessel identities]
\label{cor:finite-bessel}
For all deterministic complex weights $g, h : F_{\mathrm{pl}} \to \mathbb{C}$,
\begin{align}
\mathbb{E}_{\mathrm{sph}} \sum_\lambda |U_\lambda(g)|^2 &= \frac{3}{4}\sum_{t \in F_{\mathrm{pl}}} |g(z_t) p_t|^2, \label{eq:bessel-U}\\
\mathbb{E}_{\mathrm{sph}} \sum_\lambda |Q_\lambda(g)|^2 &= \frac{3}{4}\sum_{t \in F_{\mathrm{pl}}} |g(z_t) q_t|^2, \label{eq:bessel-Q}\\
\mathbb{E}_{\mathrm{sph}} \sum_\lambda U_\lambda(g) Q_\lambda(h) &= \frac{3}{4}\sum_{t \in F_{\mathrm{pl}}} g(z_t) h(z_t) p_t q_t, \label{eq:bessel-UQ}\\
\mathbb{E}_{\mathrm{sph}} \sum_\lambda |V_\lambda(g)|^2 &\le \frac{3}{2}\sum_{t \in F_{\mathrm{pl}}} |g(z_t)|^2 (|p_t|^2 + |q_t|^2). \label{eq:bessel-V}
\end{align}
Moreover, $\mathbb{E}_{\mathrm{sph}} \sum_\lambda \operatorname{Re}\big((V_\lambda(g) - 2Q_\lambda(g))\overline{V_\lambda(g)}\big) = \sqrt{3}\sum_{t \in F_{\mathrm{pl}}} \operatorname{Area}(t)|g(z_t)|^2$.
\end{corollary}

\begin{proof}
Identities~\eqref{eq:bessel-U}--\eqref{eq:bessel-UQ} follow directly by expanding~\eqref{eq:fields-def} and applying Proposition~\ref{prop:finite-orthogonality} (in~\eqref{eq:bessel-UQ}, $U_\lambda(g)$ carries $(Z_t)_\lambda$ and $Q_\lambda(h)$ carries $\overline{(Z_u)_\lambda}$, so their unconjugated product pairs $\langle Z_t, Z_u \rangle$).
Equation~\eqref{eq:bessel-V} follows from $|U_\lambda + Q_\lambda|^2 \le 2(|U_\lambda|^2 + |Q_\lambda|^2)$.
The last identity follows from $\operatorname{Re}((V - 2Q)\overline{V}) = \operatorname{Re}((U - Q)(\overline{U} + \overline{Q})) = |U|^2 - |Q|^2$ together with Lemma~\ref{lem:triangle-area}.
\end{proof}

Next we identify the geometric objects indexed by labels $\lambda = (L, C)$ on a finite simple spherical triangulation $T_{\mathrm{sph}}$.

\begin{lemma}[Component rims]
\label{lem:component-rims}
Let $\lambda = (L, C)$ be a label on $T_{\mathrm{sph}}$.
\begin{enumerate}
\item If $C$ contains at least one dual vertex, then the union of the closed primal triangles whose barycenters belong to $C$ is a closed topological disk whose boundary is a single simple monochromatic primal circuit $P$, oriented with $C$ on its left.
The triangles on the right of the directed edges of $P$ are precisely the tagged triangles of $\lambda$, one per edge (with the directed edge vector equal to $d_{t,j}$ when $t \in F_{\mathrm{pl}}$), and their facing third vertices belong to a single cluster of the opposite color.
Conversely, the oriented circuit $P$ uniquely determines $\lambda = (L, C)$.
\item If $C$ contains no dual vertex, then $C$ is an isolated open dual edge crossing a primal edge $e$ between two endpoint triangles $t, u \in L$.
When $t, u \in F_{\mathrm{pl}}$, its two tags have opposite side vectors, so $V_\lambda(g) = (g(z_t) - g(z_u)) d_{t,e}$ and $V_\lambda(1) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Triangles with barycenters in $C$ are connected across shared primal edges; a primal edge lies on the boundary of their union $\Sigma_C$ if and only if it separates a triangle in $C$ from a triangle in $L$, i.e., it is the missing side of a tagged triangle of $\lambda$.
Around any primal vertex $v$, the closed triangles in $\Sigma_C$ form a single cyclic interval (unless they fill the neighborhood of $v$): if two runs of $C$-sectors were separated by two intervals, each intervening interval would contain a triangle of $L$, giving alternating $C$- and $L$-contacts on a small circle around $v$ connected outside that circle by the disjoint connected sets $C$ and $L$, contradicting planarity on $S^2$.
Hence $\Sigma_C$ is a connected compact surface with disjoint simple boundary circuits.
Each boundary circuit faces a distinct complementary disk on $S^2$, and the connected curve $L$ lies outside $\Sigma_C$ and faces every boundary edge of $\Sigma_C$; thus $\partial \Sigma_C$ has only one component $P$, and $\Sigma_C$ is a closed disk.
Orienting $P$ with $C$ on its left traverses each tagged right-hand triangle $t$ clockwise along its missing side $d_{t,j}$.
Every missing side joins two equal-colored vertices, so $P$ is monochromatic; following $L$ keeps one color on each side, so all facing third vertices of tagged triangles lie in one cluster of the opposite color.
Any directed edge of $P$ uniquely identifies its right-hand occupied triangle (hence $L$) and its left-hand untouched triangle (hence $C$).

(2) A connected component of $\Gamma_{\mathrm{sph}} \setminus L$ with no vertices must be the open interior of a single dual edge $e^*$ whose two endpoints $t, u$ lie on $L$.
Its two tags are $t$ and $u$ across the shared primal edge $e$, whose clockwise side vectors around $t$ and $u$ are negatives of each other; hence $V_\lambda(g) = (g(z_t) - g(z_u)) d_{t,e}$ and $V_\lambda(1) = 0$.
\end{proof}

We call the oriented monochromatic circuit $P$ in Lemma~\ref{lem:component-rims}(1) a \emph{rim} and write $U_P, Q_P, V_P$ for the corresponding fields.
Whenever all tagged triangles of $P$ lie in $F_{\mathrm{pl}}$, $V_P(1)$ is the sum of the directed edge vectors around the closed polygon $P$, so $V_P(1) = 0$.

\begin{lemma}[No right bypass and its converse]
\label{lem:no-right-bypass}
A simple monochromatic circuit $P$ in $T_{\mathrm{sph}}$ (or a finite simple monochromatic circuit $P$ in $T_\varepsilon$ in a configuration where all occupied dual walls are finite), dividing $S^2$ (resp.\ $S^2 = \mathbb{C} \cup \{\infty\}$) into a left-hand open disk and a right-hand open disk, is a rim if and only if:
\begin{enumerate}
\item the open right-hand disk of $P$ contains at least one vertex of the opposite color; and
\item there is no primal path of $P$'s color joining two distinct vertices of $P$ whose internal vertices and edges all lie in the open right-hand disk of $P$ (a \emph{right bypass}).
\end{enumerate}
\end{lemma}

\begin{proof}
$(\Rightarrow)$ If $P$ is a rim of $\lambda = (L, C)$, its tagged triangles lie in the closed right-hand disk, and their facing third vertices have the opposite color and cannot lie on $P$, giving (1).
If a simple right bypass $\beta$ existed, it would crosscut the open right-hand disk of $P$, separating the two nonempty arcs of $P$ between the endpoints of $\beta$.
Choosing one edge on each arc, their two opposing facing vertices would lie in opposite components of the cut disk and could not be connected in the opposing cluster without crossing $P$ or $\beta$, contradicting Lemma~\ref{lem:component-rims}(1).

$(\Leftarrow)$ Assume (1) and (2).
For any directed edge $uv$ of $P$, let $w$ be the third vertex of its right-hand triangle.
If $w$ had $P$'s color and lay in the open right-hand disk, $u\text{--}w\text{--}v$ would be a right bypass; if $w \in P$, one of $uw, wv$ would be a right-hand chord (a one-edge right bypass) unless the open right-hand disk were that single triangle, contradicting (1).
Hence every facing vertex $w$ has the opposite color, so the occupied dual circuit $L$ through one right-hand triangle cannot cross $P$ and stays in the closed right-hand disk.
The triangles on the left of $P$ are untouched and lie in a single component $C$ of $\Gamma_{\mathrm{sph}} \setminus L$; its rim $P^*$ shares the chosen edge, has $P$ in its closed left-hand disk, and therefore stays in the closed right-hand disk of $P$.
If $P^* \neq P$, any excursion of $P^*$ off $P$ between consecutive contacts with $P$ would have distinct endpoints (by simplicity of $P^*$) and form a right bypass of $P$, contradicting (2).
Thus $P = P^*$ is a rim.
In $T_\varepsilon$ with all occupied dual walls finite, the exact same characterization holds because $P$, any finite occupied wall meeting $P$, any finite right bypass, and at least one opposite-colored vertex in the open right-hand disk of $P$ (from (1)) lie strictly inside $B(0, R - 4 \varepsilon d_{\max})$ for a sufficiently large spherical completion $T_{\mathrm{sph}}(0, R)$ (Lemma~\ref{lem:spherical-completion}); assigning the exterior vertex $v_\infty$ the opposite color of $P$ prevents $v_\infty$ from creating any spurious right bypass when $P$ is oriented counterclockwise (without artificially creating (1)), reducing directly to $T_{\mathrm{sph}}$.
\end{proof}

\begin{lemma}[Sandwich Lemma]
\label{lem:sandwich}
In $T_{\mathrm{sph}}$, let $\gamma_B$ be a simple black circuit and $\gamma_W$ a disjoint simple white circuit.
Orient $\gamma_B$ so that $\gamma_W$ lies in its open right-hand disk.
Then there exists a black rim $P$ with the same orientation (i.e., with $\gamma_B$ in its closed left-hand disk and $\gamma_W$ in its open right-hand disk).
\end{lemma}

\begin{proof}
Let $K$ be the maximal $2$-vertex-connected (biconnected) subgraph of the black graph containing $\gamma_B$.
Since $K$ is disjoint from $\gamma_W$, the face $D$ of $K$ containing $\gamma_W$ is an open topological disk whose boundary $P = \partial D$ is a simple black circuit (every face boundary of a finite planar biconnected graph is a simple cycle).
Orient $P$ with $D$ on its right; then $\gamma_B$ lies in the closed left-hand disk of $P$ and $\gamma_W \subset D$ supplies a white vertex in the open right-hand disk.
Any black right bypass of $P$ in $D$ would attach an ear between two distinct vertices of $K$, contradicting the maximality of the biconnected block $K$.
By Lemma~\ref{lem:no-right-bypass}, $P$ is a black rim.
\end{proof}

Finally, we construct deterministic simple primal boundary cycles in any periodic planar triangulation $T$ so that finite spherical completions are available at all scales.

\begin{lemma}[Simple primal boundary cycles and spherical completions]
\label{lem:spherical-completion}
Let $T$ be a periodic planar triangulation.
For every $x \in \mathbb{C}$ and every $R > 4 d_{\max}$, there exists a simple primal cycle $\mathcal{C}_{x,R}$ in $T$ contained in $B(x, R + 2d_{\max}) \setminus B(x, R - 2d_{\max})$ that separates $B(x, R - 2d_{\max})$ from $\mathbb{C} \setminus B(x, R + 2d_{\max})$.
Keeping all vertices, edges, and triangles of $T$ inside or on $\mathcal{C}_{x,R}$ and coning $\mathcal{C}_{x,R}$ to a single exterior vertex $v_\infty$ yields a finite simple triangulation $T_{\mathrm{sph}}(x, R)$ of $S^2$.
\end{lemma}

\begin{proof}
Temporarily color every vertex of $T$ in $B(x, R)$ black and every vertex outside $B(x, R)$ white.
Let $C_\infty$ be the unique infinite connected component of the white vertices: every point outside $B(x, R + d_{\max})$ can be joined to $\infty$ by a ray avoiding $B(x, R + d_{\max})$, and every triangle met by that ray has all three vertices outside $B(x, R)$, so all vertices outside $B(x, R + 2d_{\max})$ belong to $C_\infty$.
Recolor every finite white component black, and let $B_0$ be the finite connected component of black vertices containing all vertices in $B(x, R - 2d_{\max})$ (which is connected since every triangle meeting $B(x, R - 2d_{\max})$ has all vertices in $B(x, R)$).
Recolor any other finite black components white so that $V = B_0 \sqcup W_\infty$ with $B_0$ finite and connected and $W_\infty$ infinite and connected.
Embed no auxiliary vertices yet: work directly in $\mathbb{C}$.
Since $B_0$ is finite and every triangle has even occupied dual degree, the occupied dual edges separating $B_0$ from $W_\infty$ form a finite vertex-disjoint union of simple dual circuits.
Because both $B_0$ and $W_\infty$ are connected and $B_0$ is finite, there is a unique occupied dual circuit $L_R$ separating $B_0$ from $W_\infty$ (any other circuit would enclose a disconnected piece of $B_0$ or $W_\infty$).
Let $C_0$ be the bounded connected component of $\Gamma \setminus L_R$ containing all dual vertices inside $B(x, R - 2d_{\max})$.
Repeating the planar vertex-sector proof of Lemma~\ref{lem:component-rims}(1) verbatim in $\mathbb{C}$ shows that the union of closed triangles in $C_0$ is a closed topological disk whose boundary is a single simple primal cycle $\mathcal{C}_{x,R}$ of vertices in $B_0$.
Every vertex of $\mathcal{C}_{x,R}$ lies in $B_0 \subset B(x, R + 2d_{\max})$, and $\Sigma_{C_0}$ contains every closed triangle meeting $B(x, R - 2d_{\max})$ (whose vertices all lie in $B(x, R - d_{\max}) \subset B_0$), so $\mathcal{C}_{x,R} \subset B(x, R + 2d_{\max}) \setminus B(x, R - 2d_{\max})$.
Since $T$ is simple and $\mathcal{C}_{x,R}$ is a simple cycle of length at least $3$, adding one new vertex $v_\infty$ in the exterior face of $\mathcal{C}_{x,R}$ with a single edge to each vertex of $\mathcal{C}_{x,R}$ creates no loops or parallel edges, yielding a finite simple triangulation of $S^2$.
\end{proof}

\subsection{All-scales Euclidean RSW and Bollob\'as--Riordan Conjecture~8.2}
\label{subsec:rsw}

For a rectangle $R \subset \mathbb{C}$ of dimensions $a \times b$ with sides parallel to $e^{i\theta}$ (length $a$) and $i e^{i\theta}$ (length $b$), let $H_B(R)$ (resp.\ $V_B(R)$) denote the event that $T$ contains a black vertex path inside $R$ joining its two opposite sides of length $b$ (resp.\ of length $a$): more precisely, a vertex path $v_0, v_1, \dots, v_k$ of black vertices such that $v_1, \dots, v_{k-1} \in R$ and the segments $v_0 v_1$ and $v_{k-1} v_k$ intersect the two designated opposite sides of $\partial R$ (with $H_W(R), V_W(R)$ defined analogously for white).
Write $h_\theta(a, b) := \mathbb{P}(H_B(R_{\theta}(a, b)))$ and $v_\theta(a, b) := \mathbb{P}(V_B(R_{\theta}(a, b)))$, where $R_\theta(a, b)$ is the $\theta$-aligned $a \times b$ rectangle centered at the origin.

We begin by recording the large-rectangles input of Bollob\'as--Riordan~\cite{BollobasRiordan2010}.

\begin{proposition}[Large rectangles without symmetry; Bollob\'as--Riordan~\cite{BollobasRiordan2010}]
\label{prop:br-large-rectangles}
Let $T$ be a periodic planar triangulation with critical ($p = 1/2$) i.i.d.\ site percolation.
There exists a constant $c = c(T) > 0$ such that for every $L \ge 100(d_{\max} + d_\Lambda)$ there exists $A_0 = A_0(L, T) < \infty$ with the following property: for every real number $A \ge A_0$, there exist $m, n \ge L$ with $mn = A$ and an angle $\theta \in [0, \pi)$ such that
\begin{equation}
\label{eq:br-lr20}
h_\theta(20m, n) \ge c \qquad \text{and} \qquad v_\theta(m, 20n) \ge c.
\end{equation}
\end{proposition}

\begin{proof}
As verified explicitly in \cite[Section~2, pp.~11--12 (arXiv pagination)]{BollobasRiordan2010}, site percolation at $p = 1/2$ on a periodic planar triangulation $T$ with translation lattice $\Lambda$ is realized by a malleable, approximately self-dual hyperlattice percolation model $H(1/2)$ (taking one hyperedge per vertex $v \in V(T)$, with duality isometry $\mathrm{Id}$).
By \cite[Lemma~5.10]{BollobasRiordan2010}, $H(1/2)$ is realized by a malleable independent lattice colouring $C$ (formally defined in \cite[Section~4, pp.~22--24 (arXiv pagination)]{BollobasRiordan2010} on the $3$-colored cubic map obtained by expanding vertices and edge-midpoints of $\Gamma$ into tiny deterministic white and black faces around the grey faces $F'_v \subset F_v$, so continuous black/white paths in $C$ correspond to black/white vertex paths in $T$ within Hausdorff distance $d_{\max}$).
By \cite[Definition~6.1, Definition~6.2, and Theorem~6.3]{BollobasRiordan2010}, $C$ has the large rectangles property $\mathrm{LR}_\rho$ for every $\rho > 1$.
Applying $\mathrm{LR}_{21}$ at area $A' := A / (1.03)^2$ (with $L' = L$) yields $m', n' \ge L$ with $m' n' = A'$ and $\theta \in [0, \pi)$ such that $C$ crosses both $21m' \times n'$ horizontally and $m' \times 21n'$ vertically with probability at least $c$.
Setting $(m, n) := (1.03 m', 1.03 n')$ preserves $m, n \ge L$ and $mn = A$ identically while ensuring $n' = n/1.03 \le n - 2d_{\max}$ and $21 m' = (21/1.03) m > 20m + 2d_{\max}$ (since $m, n \ge 100 d_{\max}$), and symmetrically for $m' \times 21n'$; hence each $C$-crossing implies the corresponding vertex crossing in $T$, yielding~\eqref{eq:br-lr20}.
\end{proof}

The missing ingredient in \cite[Conjecture~8.2]{BollobasRiordan2010} is a uniform upper bound on the aspect ratio $\max(m/n, n/m)$ of the rectangles in~\eqref{eq:br-lr20}.
We establish this bound directly from the finite spherical Bessel inequality (Corollary~\ref{cor:finite-bessel}) and the Sandwich Lemma (Lemma~\ref{lem:sandwich}).

\begin{lemma}[Bounded aspect ratio via the Bessel bound]
\label{lem:bounded-aspect-ratio}
In Proposition~\ref{prop:br-large-rectangles}, there exists a constant $C_0 = C_0(T) \ge 1$ depending only on $T$ such that every pair $(m, n)$ satisfying~\eqref{eq:br-lr20} with $m, n \ge 100(d_{\max} + d_\Lambda)$ obeys
\begin{equation}
\label{eq:aspect-ratio-bound}
\frac{1}{C_0(T)} \le \frac{m}{n} \le C_0(T).
\end{equation}
\end{lemma}

\begin{proof}
Replacing $\theta$ by $\theta + \pi/2$ and swapping $m$ and $n$ if necessary, we assume $m \ge n \ge L := 100(d_{\max} + d_\Lambda)$ and work in rotated Euclidean coordinates $(x, y) \in \mathbb{R}^2$ aligned with angle $\theta$ (writing $z = e^{i\theta}(x + iy)$, so $dz = e^{i\theta}(dx + i\,dy)$).
Every point of $\mathbb{C}$ lies within distance $d_\Lambda \le 0.01 n$ of a translation vector in $\Lambda$.

\emph{Step 1: Two independent monochromatic circuits.}
Define two nested rectangular annuli in $(x, y)$-coordinates:
\begin{align*}
\mathcal{A}_{\mathrm{in}} &:= \big([-3.1m, 3.1m]\times[-3.1n, 3.1n]\big) \setminus \big([-1.9m, 1.9m]\times[-1.9n, 1.9n]\big), \\
\mathcal{A}_{\mathrm{out}} &:= \big([-6.1m, 6.1m]\times[-6.1n, 6.1n]\big) \setminus \big([-4.9m, 4.9m]\times[-4.9n, 4.9n]\big).
\end{align*}
Let $E_1$ be the event that $\mathcal{A}_{\mathrm{in}}$ contains a simple black primal circuit $\gamma_{\mathrm{in}}$ surrounding $[-1.9m, 1.9m]\times[-1.9n, 1.9n]$, and let $E_2$ be the event that $\mathcal{A}_{\mathrm{out}}$ contains a simple white primal circuit $\gamma_{\mathrm{out}}$ surrounding $[-4.9m, 4.9m]\times[-4.9n, 4.9n]$.
To build $E_1$, place four $\Lambda$-shifted copies of the crossings in~\eqref{eq:br-lr20}:
\begin{itemize}
\item two horizontal $20m \times n$ rectangles whose centers lie within $0.01n$ of $(0, 2.5n)$ and $(0, -2.5n)$ (restricting their crossings to $x \in [-3.05m, 3.05m]$ keeps all edges, including $d_{\max} \le 0.01n$ overhangs, inside $[-3.06m, 3.06m] \times (\pm [1.95n, 3.05n]) \subset \mathcal{A}_{\mathrm{in}}$);
\item two vertical $m \times 20n$ rectangles whose centers lie within $0.01n \le 0.01m$ of $(2.5m, 0)$ and $(-2.5m, 0)$ (restricting their crossings to $y \in [-3.05n, 3.05n]$ keeps all edges inside $(\pm [1.95m, 3.05m]) \times [-3.06n, 3.06n] \subset \mathcal{A}_{\mathrm{in}}$).
\end{itemize}
Because $T$ is a straight-edge planar graph, each horizontal crossing shares a vertex with each vertical crossing inside the four overlap regions $\pm [1.95m, 3.05m] \times \pm [1.95n, 3.05n]$; hence the intersection of these four increasing events implies $E_1$.
By $\Lambda$-invariance, \eqref{eq:br-lr20}, and Harris--FKG, $\mathbb{P}(E_1) \ge c^4$.
By the same construction in $\mathcal{A}_{\mathrm{out}}$ (using $20m > 12.2m$ and $20n > 12.2n$) and exact black/white symmetry at $p = 1/2$, $\mathbb{P}(E_2) \ge c^4$.
Moreover, $\operatorname{dist}(\mathcal{A}_{\mathrm{in}}, \mathcal{A}_{\mathrm{out}}) = 1.8n \ge 180 d_{\max}$, so the events $E_1$ and $E_2$ themselves depend only on vertices within distance $d_{\max}$ of $\mathcal{A}_{\mathrm{in}}$ and $\mathcal{A}_{\mathrm{out}}$ respectively (even though the longer crossings used to lower-bound $\mathbb{P}(E_1)$ and $\mathbb{P}(E_2)$ extend beyond those annuli).
Since those two vertex sets are disjoint, independence yields
\begin{equation}
\label{eq:E1-E2-prob}
\mathbb{P}(E_1 \cap E_2) = \mathbb{P}(E_1)\mathbb{P}(E_2) \ge c^8.
\end{equation}

\emph{Step 2: Exact finite rim and Green's theorem.}
Apply Lemma~\ref{lem:spherical-completion} with $R = 100m$ to obtain a finite simple spherical triangulation $T_M = T_{\mathrm{sph}}(0, 100m)$ containing $[-50m, 50m]\times[-50n, 50n]$ strictly in its planar interior $F_{\mathrm{pl}}$.
On $E_1 \cap E_2$, orient $\gamma_{\mathrm{in}}$ counterclockwise so that $\gamma_{\mathrm{out}}$ lies in its open right-hand disk on $T_M$.
By the Sandwich Lemma (Lemma~\ref{lem:sandwich}), there exists a counterclockwise black rim $P$ in $T_M$ with $\gamma_{\mathrm{in}}$ in its closed left-hand disk $\overline{\Omega}$ ($\Omega := \operatorname{int}(P)$) and $\gamma_{\mathrm{out}}$ in its open right-hand disk.
In particular,
\begin{equation}
\label{eq:rim-sandwiched}
[-1.9m, 1.9m]\times[-1.9n, 1.9n] \subset \Omega \subset [-6.1m, 6.1m]\times[-6.1n, 6.1n].
\end{equation}

Fix smooth cutoff functions $\phi \in C_c^\infty((-1.5, 1.5), \mathbb{R})$ with $\int_{-1.5}^{1.5} \phi(u)\,du = 1$ and $\psi \in C_c^\infty((1.5, 6.5), \mathbb{R})$ with $\psi \equiv 1$ on $[1.8, 6.2]$, and set $f(x, y) := \phi(x/m)\psi(y/n)$ (supported inside $F_{\mathrm{pl}}$).
By Green's theorem for the counterclockwise simple polygon $P = \partial \Omega$,
\[
\operatorname{Re}\!\left(e^{-i\theta}\oint_P f(z)\,dz\right)
= \oint_P f(x, y)\,dx
= -\iint_\Omega \partial_y f(x, y)\,dx\,dy.
\]
The support of $\partial_y f$ splits into two strips: $[-1.5m, 1.5m]\times[1.5n, 1.8n]$, which lies wholly inside $\Omega$ by~\eqref{eq:rim-sandwiched}, and $[-1.5m, 1.5m]\times[6.2n, 6.5n]$, which lies wholly outside $\Omega$ by~\eqref{eq:rim-sandwiched}.
Hence
\begin{equation}
\label{eq:green-exact}
\operatorname{Re}\!\left(e^{-i\theta}\oint_P f(z)\,dz\right)
= -\left(\int_{-1.5m}^{1.5m}\phi(x/m)\,dx\right)\left(\int_{1.5n}^{1.8n}\frac{1}{n}\psi'(y/n)\,dy\right)
= -m(\psi(1.8) - \psi(1.5)) = -m.
\end{equation}

\emph{Step 3: Discretization error and Bessel comparison.}
By Lemma~\ref{lem:component-rims}(1), $V_P(f) = \sum_{e \in P} f(z_{t(e)})\vec{e}$, where $t(e)$ is the right-hand triangle of the directed edge $e$.
Consider any edge $e \in P$ such that $e \cup t(e)$ intersects $\operatorname{supp}(f) \subset [-1.5m, 1.5m]\times[1.5n, 6.5n]$.
By~\eqref{eq:rim-sandwiched} and $d_{\max} \le 0.01n \le 0.01m$, every point of $e \cup t(e)$ lies in the box $K := [-1.6m, 1.6m]\times[1.85n, 6.15n]$.
On $K$, $\psi(y/n) \equiv 1$, so $f(x, y) = \phi(x/m)$ satisfies $|\nabla f| \le \|\phi'\|_\infty / m$ throughout $K$.
Consequently, for every such edge $e \in P$,
\[
\left|f(z_{t(e)})\vec{e} - \int_e f(z)\,dz\right|
\le \frac{\|\phi'\|_\infty}{m} d_{\max}^2.
\]
Since the right-hand triangles $t(e)$ of distinct edges of $P$ are distinct triangles of $T$ contained in $K$, and each triangle has area at least $a_{\min}$, the number of such edges is at most $\operatorname{Area}(K)/a_{\min} < 14 mn / a_{\min}$.
Summing over $e \in P$ gives
\[
\left|V_P(f) - \oint_P f(z)\,dz\right|
\le \frac{14 \|\phi'\|_\infty d_{\max}^2}{a_{\min}} \, n =: C_2(T)\, n.
\]
Combining this with~\eqref{eq:green-exact} yields $|V_P(f)| \ge |\operatorname{Re}(e^{-i\theta} V_P(f))| \ge m - C_2(T) n$ on $E_1 \cap E_2$.

On the other hand, applying the finite Bessel bound~\eqref{eq:bessel-V} on $T_M$ together with $|p_t|^2 + |q_t|^2 \le 4 d_{\max}^2$ (Lemma~\ref{lem:triangle-area}) and the triangle count in $\operatorname{supp}(f) \subset [-1.5m, 1.5m]\times[1.5n, 6.5n]$ (area $15 mn$) gives
\[
\mathbb{E}_{\mathrm{sph}}\sum_\lambda |V_\lambda(f)|^2
\le \frac{3}{2} \sum_{t \in F_{\mathrm{pl}}} f(z_t)^2 (|p_t|^2 + |q_t|^2)
\le \frac{6 d_{\max}^2 \|\phi\|_\infty^2 \|\psi\|_\infty^2}{a_{\min}} \cdot 16 mn =: C_4(T)\, mn.
\]
If $m \ge 2 C_2(T) n$, then $|V_P(f)| \ge m/2$ on $E_1 \cap E_2$, so~\eqref{eq:E1-E2-prob} yields
\[
\frac{c^8}{4} m^2
\le \mathbb{E}_{\mathrm{sph}}\!\left[|V_P(f)|^2 \mathbf{1}_{E_1 \cap E_2}\right]
\le \mathbb{E}_{\mathrm{sph}}\sum_\lambda |V_\lambda(f)|^2
\le C_4(T)\, mn,
\]
and therefore $m/n \le 4 C_4(T) c^{-8}$.
Setting $C_0(T) := \max\{2 C_2(T), 4 C_4(T) c^{-8}, 1\}$ establishes~\eqref{eq:aspect-ratio-bound}.
\end{proof}

We now deduce Theorem~\ref{thm:A}(1) (and hence \cite[Conjecture~8.2]{BollobasRiordan2010} for every periodic planar triangulation) by staircase gluing.

\begin{theorem}[All-scales Euclidean RSW; Theorem~\ref{thm:A}(1)]
\label{thm:all-scales-rsw}
Let $T$ be a periodic planar triangulation at $p = 1/2$.
For every aspect ratio $\rho > 0$ there exist constants $c(\rho, T) \in (0, 1/2]$ and $r_0(\rho, T) < \infty$ such that for all $r \ge r_0(\rho, T)$, every angle $\phi \in [0, 2\pi)$, and every $x \in \mathbb{C}$, the $\phi$-aligned $\rho r \times r$ rectangle $R = x + R_\phi(\rho r, r)$ satisfies
\begin{equation}
\label{eq:all-scales-rsw}
c(\rho, T) \le \mathbb{P}(H_B(R)) \le 1 - c(1/\rho, T),
\end{equation}
and the same bounds hold for $H_W(R)$, $V_B(R)$, and $V_W(R)$ (with $\rho$ replaced by $1/\rho$ for vertical crossings).
In particular, every Euclidean annulus $B(x, 2r) \setminus B(x, r)$ with $r \ge 3 r_0(7, T)$ contains a simple black primal circuit (and a simple white primal circuit) surrounding $B(x, r)$ with probability at least $c_{\mathrm{circ}}(T) > 0$.
\end{theorem}

\begin{proof}
Let $c = c(T) > 0$ and $C_0 = C_0(T) \ge 1$ be the constants from Proposition~\ref{prop:br-large-rectangles} and Lemma~\ref{lem:bounded-aspect-ratio}, and fix $L := 100(d_{\max} + d_\Lambda)$ and $A_0 := A_0(L, T)$.
For any scale $r \ge r_1(T) := 100\sqrt{C_0 \max(A_0, L^2 C_0)}$, set
\[
A := \frac{r^2}{10^4 C_0} \ge A_0.
\]
By Proposition~\ref{prop:br-large-rectangles} and Lemma~\ref{lem:bounded-aspect-ratio} (rotating $\theta$ by $\pi/2$ if needed so $m \ge n$), there exist $\theta \in [0, \pi)$ and $m \ge n \ge L$ with $mn = A$, $m/n \le C_0$, $h_\theta(20m, n) \ge c$, and $v_\theta(m, 20n) \ge c$.
Since $m^2 = (m/n) mn \in [A, C_0 A] = [r^2/(10^4 C_0), r^2/10^4]$, we have
\begin{equation}
\label{eq:mn-scale-window}
\frac{r}{100 C_0^{3/2}} \le n \le m \le \frac{r}{100}, \qquad \text{so} \qquad 20n \le 20m \le \frac{r}{5}.
\end{equation}

Fix any $\rho > 0$, $\phi \in [0, 2\pi)$, and $x \in \mathbb{C}$, and let $R = x + R_\phi(\rho r, r)$.
If $\rho < 1$, then $R$ contains a $\phi$-aligned $\rho r \times \rho r$ square, so the lower bound reduces immediately to the $\rho = 1$ case with $r_0(\rho, T) := r_1(T)/\rho$ and $c(\rho, T) := c(1, T)$; hence we assume $\rho \ge 1$ and $r \ge r_1(T)$.
Let $\ell$ be the centerline segment of length $\rho r$ bisecting $R$ along direction $e^{i\phi}$, joining the midpoints of its two sides of length $r$, and let $\tilde{\ell}$ be the segment obtained by extending $\ell$ by $0.25 r$ past each of its two endpoints (so $\tilde{\ell}$ has length $(\rho + 0.5) r$).
Working in the $\theta$-aligned coordinate frame, tile the plane by $\theta$-aligned cells of dimensions $10m \times 10n$ and consider a finite $\theta$-aligned lattice-step staircase of horizontal segments of length $10m$ and vertical segments of length $10n$ tracking $\tilde{\ell}$ within $\ell_\infty$-distance $\max(10m, 10n) = 10m \le r/10$ (hence Euclidean distance $\le 10\sqrt{2}\,m < 0.15 r$).
The total number of staircase steps is at most
\[
K(\rho, T) \le \frac{2(\rho + 0.5) r}{10n} + 4 \le 25(\rho + 1) C_0^{3/2} + 4.
\]
Along each horizontal step (length $10m$) place a $\Lambda$-shifted copy of the $20m \times n$ horizontal crossing event centered within $d_\Lambda \le 0.01n$ of the step midpoint; along each vertical step (length $10n$) place a $\Lambda$-shifted copy of the $m \times 20n$ vertical crossing event centered within $0.01n$ of the step midpoint.
Moreover, at every shared staircase vertex $(x_0, y_0)$ between two consecutive \emph{horizontal} steps (resp.\ two consecutive \emph{vertical} steps), place one perpendicular bridging $m \times 20n$ vertical (resp.\ $20m \times n$ horizontal) crossing event centered within $0.01n$ of $(x_0, y_0)$, so that the two parallel step crossings are forced to intersect the bridge inside their $[x_0 - 5m, x_0 + 5m]$ (resp.\ $[y_0 - 5n, y_0 + 5n]$) overlap (with margins $\ge 4.4m$ and $\ge 9.4n$, resp.\ $\ge 9.4m$ and $\ge 4.4n$).
This at most doubles the number of crossing events to at most $2 K(\rho, T)$.
Because $20n \le 20m \le r/5$ by~\eqref{eq:mn-scale-window}, every step rectangle and every bridging rectangle has half-diagonal $< 11m \le 0.11 r$, so every rectangle (and its $d_{\max}$-collar) stays within Euclidean distance $0.15 r + 0.11 r + 0.02 n < 0.27 r < r/2$ of the line containing $\ell$, hence strictly inside the infinite strip of width $r$ around $\ell$.
At both ends, the terminal step lies within $0.15 r$ of the corresponding endpoint of $\tilde{\ell}$, which sits $0.25 r$ outside $R$; thus the staircase begins strictly outside one side of length $r$ of $R$ and ends strictly outside the opposite side.
Every pair of consecutive orthogonal rectangles (either an alternating step pair or a step and its bridging rectangle) crosses transversely in an $m \times n$ overlap block with margins $\ge 4m, 4n$, so on the intersection of all at most $2 K(\rho, T)$ crossing events, the straight-edge planar crossings share vertices at every transition and contain a black vertex crossing of $R$ (trimmed to $H_B(R)$).
By Harris--FKG and $\Lambda$-invariance,
\[
\mathbb{P}(H_B(R)) \ge \min\!\big(c^{2 K(\rho, T)},\, 1/2\big) =: c(\rho, T) \in (0, 1/2].
\]
For the upper bound, the events $H_B(R)$ and $V_W(R)$ are disjoint (mutually exclusive): by straight-edge planarity of $T$, a black horizontal crossing and a white vertical crossing of $R$ would have to share a vertex of opposite colors.
By color symmetry and the lower bound applied to the $(\phi + \pi/2)$-aligned $r \times \rho r$ rectangle (aspect ratio $1/\rho$), $\mathbb{P}(V_W(R)) \ge c(1/\rho, T)$, giving $\mathbb{P}(H_B(R)) \le 1 - c(1/\rho, T)$.
Finally, writing $B(x, r) := \{z \in \mathbb{C} : |z - x| < r\}$ for the open Euclidean disk, for $r \ge 3 r_0(7, T)$ (so $0.4 r \ge r_0(7, T)$), placing four overlapping $2.8 r \times 0.4 r$ rectangles (aspect ratio $7$) along the four sides of the square annulus $[-1.4 r, 1.4 r]^2 \setminus (-r, r)^2 \subset B(x, 2r) \setminus B(x, r)$ (for $x = 0$, since $\sqrt{2}\cdot 1.4 < 1.98 < 2$, and shifted by $x$ in general) and gluing via Harris--FKG produces a simple monochromatic circuit surrounding $B(x, r)$ with probability at least $c(7, T)^4 =: c_{\mathrm{circ}}(T) > 0$.
\end{proof}

\subsection{Infinite-volume exhaustion, closed-sum tail, arm bounds, and planar plug lemmas}
\label{subsec:arms-plugs}

With all-scales Euclidean RSW established in Theorem~\ref{thm:all-scales-rsw}, we first pass to infinite volume and obtain the closed-sum tail estimate with zero circularity, then prove Theorem~\ref{thm:A}(2) and the planar combinatorial lemmas needed for local-plug bulk transport.

\subsubsection{One-arm decay, infinite-volume exhaustion, and closed-sum tail}

For $x \in \mathbb{C}$ and $0 < r < R$, let $A_{1,B}(x; r, R)$ denote the event that $T$ contains a black vertex path connecting a vertex in $B(x, r)$ to a vertex outside $B(x, R)$, and write $\alpha_1(r, R) := \sup_{x \in \mathbb{C}} \mathbb{P}(A_{1,B}(x; r, R))$ (with the convention $\alpha_1(r, r) := 1$; by color symmetry at $p = 1/2$, $\alpha_1(r, R)$ is identical for white arms).

\begin{proposition}[One-arm decay and infinite-volume orthogonal fields]
\label{prop:inf-vol-bessel}
Let $T$ be a periodic planar triangulation at $p = 1/2$.
\begin{enumerate}
\item There exist constants $c_1 = c_1(T) > 0$ and $C = C(T) < \infty$ such that for all $1 \le r \le R$,
\begin{equation}
\label{eq:one-arm-bound}
\alpha_1(r, R) \le C (r/R)^{c_1}.
\end{equation}
In particular, $\mathbb{P}$-almost surely there are no infinite black or white clusters and no infinite occupied dual walls in $T$.
\item The dual graph $\Gamma$ is one-ended, and the infinite-volume label vectors $Z_t$ ($t \in F$) are well-defined $\mathbb{P}$-almost surely and satisfy the exact orthogonality $\langle Z_t, Z_u \rangle = \frac{3}{4}\delta_{t,u}$ as well as all Bessel identities~\eqref{eq:bessel-U}--\eqref{eq:bessel-V} for every deterministic weight $g, h \in \ell^2(F)$.
\item $\mathbb{P}$-almost surely, every label $\lambda = (L, C)$ of $T$ is either a simple monochromatic rim $P$ (Lemma~\ref{lem:component-rims}(1)) or an isolated open dual edge (Lemma~\ref{lem:component-rims}(2)), with $V_\lambda(1) = 0$; specifically, the bounded components of $\Gamma \setminus L$ have pairwise disjoint interiors bounded by counterclockwise rims, while for the unique unbounded component $C_{\mathrm{ext}}$ of $\Gamma \setminus L$, the union of closed triangles in $C_{\mathrm{ext}}$ is a closed topological disk in $S^2 = \mathbb{C} \cup \{\infty\}$ bounded by a clockwise-oriented simple monochromatic rim $P$ with finitely many tagged triangles and $V_P(1) = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $r_* := \max(3 r_0(7, T), 10 d_{\max})$ from Theorem~\ref{thm:all-scales-rsw}.
For $R \ge 4 r_*$ and $r \ge r_*$, consider the $k := \lfloor \log_4(R/r) \rfloor$ concentric annuli $A_j := B(x, 2 \cdot 4^j r) \setminus B(x, 4^j r)$ ($0 \le j \le k-1$).
Their pairwise separations are at least $2 \cdot 4^j r \ge 20 d_{\max}$, so the events $E_j := \{\text{white circuit in } A_j \text{ surrounding } B(x, 4^j r)\}$ depend on disjoint vertex sets and are independent, each with $\mathbb{P}(E_j) \ge c_{\mathrm{circ}}(T) > 0$ by Theorem~\ref{thm:all-scales-rsw}.
Any event $E_j$ blocks $A_{1,B}(x; r, R)$ by planarity, so $\mathbb{P}(A_{1,B}(x; r, R)) \le (1 - c_{\mathrm{circ}}(T))^k \le C(r/R)^{c_1}$ with $c_1 := -\log_4(1 - c_{\mathrm{circ}}(T)) > 0$.
Small radii $1 \le r < r_*$ are absorbed into $C$.
Sending $R \to \infty$ at fixed $r$ and taking a countable cover of $\mathbb{C}$ shows that a.s.\ no infinite black or white cluster exists; an infinite dual wall would have infinite connected black and white site paths on its two sides, so a.s.\ every occupied dual wall $L$ is finite.

(2)--(3) Because triangle diameters are bounded by $d_{\max}$, any finite subgraph of $\Gamma$ lies inside some disk $B(0, R)$, and any two dual vertices outside $B(0, R + 2d_{\max})$ can be joined by a continuous plane curve avoiding $B(0, R + d_{\max})$, whose sequence of crossed triangles gives a path in $\Gamma$ avoiding $B(0, R)$; hence $\Gamma$ has one end.
Now take the sequence of finite simple spherical triangulations $T_n := T_{\mathrm{sph}}(0, R_n)$ with $R_n \to \infty$ from Lemma~\ref{lem:spherical-completion}, coupling the interior vertex colors to the full-plane configuration $\omega$ and giving $v_\infty$ an independent fair color.
For any fixed pair of triangles $t, u \in F$, $\mathbb{P}$-a.s.\ every occupied wall visiting $t$ or $u$ is finite, so for all sufficiently large $n$ the occupied walls visiting $t, u$ and the component relations of their spokes in $\Gamma \setminus L$ agree identically in $T_n$ and in $T$.
Since $\left|\sum_\lambda (Z_t^{(n)})_\lambda \overline{(Z_u^{(n)})_\lambda}\right| \le 1$ deterministically (each triangle has at most one nonzero tag of modulus $1$), bounded convergence yields $\langle Z_t, Z_u \rangle = \lim_{n \to \infty} \langle Z_t^{(n)}, Z_u^{(n)} \rangle = \frac{3}{4}\delta_{t,u}$.
The Bessel identities follow for finite-support $g, h$ by expanding the finite sum, and extend to $\ell^2(F)$ by $L^2$-completeness.
Finally, for any finite wall $L$ of $T$, Lemma~\ref{lem:component-rims} applies in $T_n$ for $R_n$ large enough that $L$ lies strictly inside $\mathcal{C}_{0, R_n}$, giving (3).
\end{proof}

We now record the microscopic energy densities and the closed-sum tail estimate on periodic triangulations (using $\Lambda$-periodicity in place of Poisson ergodicity).
Define the three microscopic densities per unit Euclidean area:
\begin{equation}
\label{eq:Ap-Aq-Apq}
A_p := \frac{3}{4|\mathbb{C}/\Lambda|}\sum_{t \in \mathcal{F}} |p_t|^2, \qquad
A_q := \frac{3}{4|\mathbb{C}/\Lambda|}\sum_{t \in \mathcal{F}} |q_t|^2, \qquad
A_{pq} := \frac{3}{4|\mathbb{C}/\Lambda|}\sum_{t \in \mathcal{F}} p_t q_t.
\end{equation}
By Lemma~\ref{lem:triangle-area}, $A_p - A_q = \sqrt{3}$ identically for every periodic planar triangulation $T$.

\begin{proposition}[Stationary closed-sum intensities and closed-sum tail]
\label{prop:closed-sum-tail}
Work first at spacing $1$ on $T$.
For every label $\lambda = (L, C)$ (including isolated open edges), let $b(\lambda) \in \mathbb{C}$ be the average of the barycenters of the tagged triangles of $\lambda$, and let $\operatorname{diam}(\lambda)$ be the Euclidean diameter of the set of its tagged barycenters.
Then the $\Lambda$-periodic random measure $\mu := \sum_\lambda |Q_\lambda(1)|^2 \delta_{b(\lambda)}$ has a finite mean intensity per unit area
\[
\Theta := \frac{1}{|\mathbb{C}/\Lambda|} \mathbb{E}\!\left[\sum_{\lambda : b(\lambda) \in \mathcal{D}} |Q_\lambda(1)|^2\right] \le A_q,
\]
where $\mathcal{D}$ is any measurable fundamental domain of $\mathbb{C}/\Lambda$, and the complex intensity $\Theta_2 := |\mathbb{C}/\Lambda|^{-1} \mathbb{E}\sum_{\lambda : b(\lambda) \in \mathcal{D}} Q_\lambda(1)^2$ is well-defined with $|\Theta_2| \le \Theta \le A_q$.
Moreover, writing
\[
\theta(M) := \frac{1}{|\mathbb{C}/\Lambda|} \mathbb{E}\!\left[\sum_{\lambda : b(\lambda) \in \mathcal{D},\, \operatorname{diam}(\lambda) \ge M} |Q_\lambda(1)|^2\right],
\]
we have $\lim_{M \to \infty} \theta(M) = 0$.
Consequently, at spacing $\varepsilon > 0$, for every bounded box $B \subset \mathbb{C}$ and every $a > 0$,
\begin{equation}
\label{eq:closed-sum-tail}
\lim_{\varepsilon \downarrow 0} \mathbb{E} \sum_{\substack{\lambda : b(\lambda) \in B \\ \operatorname{diam}(\lambda) \ge a}} |Q_\lambda(1)|^2 = 0,
\end{equation}
and the same holds for any linear combination $Q'_\lambda = Q_\lambda + \kappa \overline{U_\lambda}$ ($\kappa \in \mathbb{C}$), with closed-sum intensity
\[
\Theta'(\kappa) := \frac{1}{|\mathbb{C}/\Lambda|}\mathbb{E}\!\left[\sum_{\lambda : b(\lambda) \in \mathcal{D}} |Q'_\lambda(1)|^2\right]
\le A'_q(\kappa) := \frac{3}{4|\mathbb{C}/\Lambda|}\sum_{t \in \mathcal{F}} |q_t + \kappa\overline{p_t}|^2
= A_q + |\kappa|^2 A_p + 2\operatorname{Re}(\bar{\kappa} A_{pq}).
\]
\end{proposition}

\begin{proof}
For each $s > 0$, restrict to labels with $\operatorname{diam}(\lambda) \le s$ and set $\mu_s := \sum_{\operatorname{diam}(\lambda) \le s} |Q_\lambda(1)|^2 \delta_{b(\lambda)}$.
Let $W_R := [0, R]^2$ and let $W_R^{+s} := [-s, R + s]^2$ be its $\ell_\infty$ $s$-neighborhood (which contains the Euclidean $s$-neighborhood of $W_R$ and has area $(R + 2s)^2$).
Every label $\lambda$ with $b(\lambda) \in W_R$ and $\operatorname{diam}(\lambda) \le s$ has all of its tagged barycenters inside $W_R^{+s}$, so $Q_\lambda(1) = Q_\lambda(\mathbf{1}_{W_R^{+s}})$.
Applying the infinite-volume Bessel identity (Proposition~\ref{prop:inf-vol-bessel}(2)) to $g = \mathbf{1}_{W_R^{+s}}$ gives
\[
\mathbb{E}[\mu_s(W_R)]
\le \mathbb{E}\sum_\lambda |Q_\lambda(\mathbf{1}_{W_R^{+s}})|^2
= \frac{3}{4}\sum_{t : z_t \in W_R^{+s}} |q_t|^2
= A_q (R + 2s)^2 + O_T(R + s).
\]
By $\Lambda$-invariance of $\mu_s$, $\mathbb{E}[\mu_s(\mathcal{D})] = \mathbb{E}[\mu_s(\mathcal{D}_0)]$ for a fixed bounded fundamental parallelogram $\mathcal{D}_0$ of $\mathbb{C}/\Lambda$.
Packing pairwise disjoint $\Lambda$-translates of $\mathcal{D}_0$ inside $W_R$ (covering area at least $R^2 - O_T(R)$) and using $\Lambda$-periodicity of $\mu_s$ gives $\mathbb{E}[\mu_s(W_R)] \ge (R^2 - O_T(R)) \Theta_{\le s}$ where $\Theta_{\le s} := |\mathbb{C}/\Lambda|^{-1}\mathbb{E}[\mu_s(\mathcal{D})] \in [0, \infty]$.
Dividing by $R^2$ and letting $R \to \infty$ yields $\Theta_{\le s} \le A_q$ uniformly in $s > 0$.
Since every label is finite $\mathbb{P}$-a.s.\ (Proposition~\ref{prop:inf-vol-bessel}(1)), monotone convergence as $s \to \infty$ gives $\Theta = \lim_{s \to \infty} \Theta_{\le s} \le A_q < \infty$, and dominated convergence gives $\theta(M) = \Theta - \Theta_{< M} \to 0$ as $M \to \infty$, as well as $|\Theta_2| \le \Theta$.
Rescaling $T$ by $\varepsilon$ multiplies each $Q_\lambda(1)$ by $\varepsilon$ and scales the number of fundamental domains in $B$ by $\varepsilon^{-2}(1 + o(1))$, so the expectation in~\eqref{eq:closed-sum-tail} equals $(\operatorname{Area}(B) + o(1)) \theta(a/\varepsilon) \to 0$.
The same proof applies verbatim to $Q'_\lambda(g) := Q_\lambda(g) + \kappa \overline{U_\lambda(g)}$ (for real $g$), since $\mathbb{E}\sum_\lambda |Q'_\lambda(g)|^2 = \frac{3}{4}\sum_t g(z_t)^2 |q_t + \kappa \overline{p_t}|^2$ by~\eqref{eq:bessel-U}--\eqref{eq:bessel-UQ}.
\end{proof}

\subsubsection{Arm separation and quasi-multiplicativity without symmetry}

For $j \ge 1$, a \emph{color sequence} of length $j$ is a word $\sigma = (\sigma_1, \dots, \sigma_j) \in \{B, W\}^j$, considered up to cyclic permutation; we call $\sigma$ \emph{polychromatic} if both $B$ and $W$ occur in $\sigma$.
For $x \in \mathbb{C}$ and $0 < r < R$, let $A_{j,\sigma}(x; r, R)$ denote the event that there exist $j$ vertex-disjoint primal paths $\gamma_1, \dots, \gamma_j$ in $T$, ordered counterclockwise around $x$, each having all vertices in $B(x, R) \setminus B(x, r)$ except possibly its two endpoints (one adjacent to or inside $B(x, r)$ and one adjacent to or outside $B(x, R)$), such that $\gamma_i$ has color $\sigma_i$ (for $j = 1$, this differs from the Subsection~\ref{subsec:arms-plugs} one-arm convention by at most $\pm d_{\max}$ in radius and satisfies identical bounds).
(To guarantee that $j$ disjoint arms can fit on the inner boundary, we fix $r_0(j, T) \ge 10 j d_{\max}$ large enough that $B(x, r_0(j, T))$ admits $j$ disjoint paths to $\partial B(x, 2r_0(j, T))$ for every $x \in \mathbb{C}$.)
Write $\alpha_{j,\sigma}^{(p)}(r, R) := \sup_{x \in \mathbb{C}} \mathbb{P}_p(A_{j,\sigma}(x; r, R))$ (with $\alpha_{j,\sigma}^{(p)}(r, r) := 1$, dropping the superscript when $p = 1/2$).
Similarly, for every angle $\phi \in [0, 2\pi)$, every $x \in e^{i\phi}\mathbb{R}$, and every \emph{linearly ordered} color sequence $\sigma = (\sigma_1, \dots, \sigma_j) \in \{B, W\}^j$ (not merely up to cyclic permutation), let $A_{j,\sigma}^{+, \phi}(x; r, R)$ denote the half-plane arm event of $j$ vertex-disjoint primal arms in $T \cap H_\phi$ across $(B(x, R) \setminus B(x, r)) \cap H_\phi$ (where $H_\phi := e^{i\phi}\{z : \operatorname{Im} z > 0\}$) in counterclockwise (right-to-left) order with color sequence $\sigma$, and write $\alpha_{j,\sigma}^{+, \phi, (p)}(r, R) := \sup_{x \in e^{i\phi}\mathbb{R}} \mathbb{P}_p(A_{j,\sigma}^{+, \phi}(x; r, R))$ (with $\alpha_{j,\sigma}^{+, \phi, (p)}(r, r) := 1$, and $\alpha_{j,\sigma}^{+, \phi}$ at $p = 1/2$).
When $I = (I_1, \dots, I_j)$ (resp.\ $I' = (I'_1, \dots, I'_j)$) are counterclockwise-ordered disjoint boundary arcs on $\partial B(x, r)$ (resp.\ $\partial B(x, R)$) of angular width at least $\eta > 0$ (resp.\ $\eta' > 0$) separated by angular gaps at least $\eta$ (resp.\ $\eta'$)---and, in the half-plane setting on $\partial B(x, r) \cap H_\phi$ and $\partial B(x, R) \cap H_\phi$, also maintaining angular distance at least $\eta$ (resp.\ $\eta'$) from the two boundary rays of $\partial H_\phi$---we denote by $A_{j,\sigma}^{I, I'}(x; r, R)$ (resp.\ $A_{j,\sigma}^{+,\phi, I, I'}(x; r, R)$) the sub-event in which arm $\gamma_i$ starts in $I_i$ and ends in $I'_i$ (and stays inside the corresponding $\eta$-buffered landing corridors near the boundaries, following Nolin~\cite[Section~4.2]{Nolin2008}).

We state arm separation and quasi-multiplicativity for any parameter $p \in (0, 1)$ and scale cutoff $L_0 \in (0, \infty]$ on which uniform Euclidean RSW holds, so that both criticality ($p = 1/2$, $L_0 = \infty$) and near-critical regimes ($L_0 = L(p) < \infty$) are covered uniformly.

\begin{proposition}[Arm separation and quasi-multiplicativity under Euclidean RSW]
\label{prop:arm-sep-qm}
Let $T$ be a periodic planar triangulation, let $p \in (0, 1)$, and suppose there exist $L_0 \in (0, \infty]$, $r_* \ge 10(d_{\max} + d_\Lambda)$, and constants $c(\rho) > 0$ ($\rho > 0$) such that every $\phi$-aligned $\rho r \times r$ rectangle $R$ with $r_* \le r \le L_0$ and $r_* \le \rho r \le L_0$ satisfies $c(\rho) \le \mathbb{P}_p(H_B(R)) \le 1 - c(1/\rho)$ (and the same for $H_W(R)$, and for $V_B(R), V_W(R)$ with $\rho$ replaced by $1/\rho$).
Then for every $j \ge 1$, every color sequence $\sigma \in \{B, W\}^j$, and every $\eta_0, \eta'_0 \in (0, 1/(4j))$, there exist constants $0 < c_1 \le C_1 < \infty$ (depending only on $j, \eta_0, \eta'_0, T$, and the RSW function $c(\cdot)$) and a lower scale threshold $r_0 = r_0(j, \eta_0, \eta'_0, T, r_*, c(\cdot)) \ge r_*$ (in items (2)--(4), where one fixes $\eta_0 = \eta'_0 = 1/(8j)$, $r_0 = r_0(j, T, r_*, c(\cdot))$ depends only on $j, T, r_*$, and $c(\cdot)$) such that uniformly over all $x \in \mathbb{C}$, all $r_0 \le r \le R/2 \le L_0/2$, and all $\eta_0$-separated landing sequences $I$ on $\partial B(x, r)$ and $\eta'_0$-separated landing sequences $I'$ on $\partial B(x, R)$:
\begin{enumerate}
\item \emph{(Arm separation)} $\mathbb{P}_p(A_{j,\sigma}^{I, I'}(x; r, R)) \ge c_1 \, \mathbb{P}_p(A_{j,\sigma}(x; r, R))$.
\item \emph{(Extendability)} $\mathbb{P}_p(A_{j,\sigma}(x; r, 2R)) \asymp \mathbb{P}_p(A_{j,\sigma}(x; r/2, R)) \asymp \mathbb{P}_p(A_{j,\sigma}(x; r, R))$ (whenever $2R \le L_0$ and $r/2 \ge r_0$).
\item \emph{(Quasi-multiplicativity)} For all $r_0 \le r_1 \le r_2/2 \le r_3/4 \le L_0/4$,
\begin{equation}
\label{eq:quasi-mult}
c_1 \, \mathbb{P}_p(A_{j,\sigma}(x; r_1, r_2)) \mathbb{P}_p(A_{j,\sigma}(x; r_2, r_3))
\le \mathbb{P}_p(A_{j,\sigma}(x; r_1, r_3))
\le C_1 \, \mathbb{P}_p(A_{j,\sigma}(x; r_1, r_2)) \mathbb{P}_p(A_{j,\sigma}(x; r_2, r_3))
\end{equation}
(where for $r_3 \ge 4 r_2$ the upper bound absorbs the $2 d_{\max}$ vertex-disjointness shift $r_2 \mapsto r_2 + 2 d_{\max} < 2 r_2 \le r_3/2$, as $r_2 \ge 2 r_0 \ge 20 d_{\max}$, into extendability, while for $2 r_2 \le r_3 < 4 r_2$ one directly has $\mathbb{P}_p(A_{j,\sigma}(x; r_2, r_3)) \ge \mathbb{P}_p(A_{j,\sigma}(x; r_2, 4 r_2)) \ge c'(j, T, c(\cdot)) > 0$ and $\mathbb{P}_p(A_{j,\sigma}(x; r_1, r_3)) \le \mathbb{P}_p(A_{j,\sigma}(x; r_1, r_2))$).
\item \emph{(Arms with defects)} For every integer $d \ge 0$, allowing up to $d$ opposite-colored defect sites in total across all $j$ arms multiplies $\mathbb{P}_p(A_{j,\sigma}(x; r, R))$ by at most $C(j, d, T, c(\cdot))(1 + \log(R/r))^d$.
\item \emph{(Half-plane arms)} For every angle $\phi \in [0, 2\pi)$ and every point $x \in e^{i\phi}\mathbb{R}$, all four properties (1)--(4) hold for the rotated half-plane arm events $A_{j,\sigma}^{+, \phi}(x; r, R)$ uniformly in $\phi$ and $x \in e^{i\phi}\mathbb{R}$ with constants depending only on $j, \eta_0, \eta'_0, T$, and $c(\cdot)$ (and lower scale threshold $r_0(j, \eta_0, \eta'_0, T, r_*, c(\cdot))$, or $r_0(j, T, r_*, c(\cdot))$ in (2)--(4)).
\end{enumerate}
In particular, by Theorem~\ref{thm:all-scales-rsw}, all five assertions hold at $p = 1/2$ with $L_0 = \infty$.
\end{proposition}

\begin{proof}
Observe first that under the stated RSW hypothesis (both side lengths in $[r_*, L_0]$), Harris--FKG gluing of at most $M$ overlapping rectangles of side lengths in $[r_*, L_0]$ immediately extends the uniform crossing lower bound to every $\phi$-aligned rectangle whose short side lies in $[r_*, L_0]$ and whose long side lies in $[r_*, M L_0]$ (for any fixed $M \ge 1$, e.g.\ $M = 8$).
Choosing $r_0$ sufficiently large relative to $(j, \eta_0, \eta'_0, c(\cdot)) r_*$ therefore guarantees that every RSW rectangle invoked below has short side in $[r_*, L_0]$ and long side in $[r_*, 8 L_0]$.

We give a completely self-contained proof on an arbitrary periodic planar triangulation $T$ without assuming any rotational, reflection, or lattice-boundary symmetry (and without relying on \cite[Section~8.1]{Nolin2008} or \cite[Section~4.6]{Nolin2008}, which treat only the regular triangular lattice $\mathbb{T}$ or leave half-plane arms to the reader).
We prove Item~(5) (rotated half-plane arms) first in full detail on a buffered topological rectangle, using only uniform Euclidean RSW and the local-monotone FKG inequality \cite[Lemma~12]{Nolin2008} (which holds for every product measure on every finite graph), and then prove bulk Items~(1)--(4) completely self-containedly by applying the exact same buffered-rectangle construction on a radially slit square annulus together with a lexicographic short-circuit minimizer.

\emph{Item (5) (self-contained proof for rotated half-plane arms).}
Because \cite[Section~4.6]{Nolin2008} leaves the half-plane case to the reader, we give a complete, self-contained proof uniformly over all $\phi \in [0, 2\pi)$ and $x \in e^{i\phi}\mathbb{R}$ (with no lattice or reflection symmetry across $e^{i\phi}\mathbb{R}$).
Rotate and translate Euclidean coordinates so that $x = 0$ and $H_\phi = \mathbb{H} := \{z = u + iv : v > 0\}$.
For any $N > 0$, define the square half-box $S_N^+ := [-N, N] \times (0, N] \subset \mathbb{H}$ with three-sided upper boundary $\partial^+ S_N := (\{-N\} \times (0, N]) \cup ([-N, N] \times \{N\}) \cup (\{N\} \times (0, N])$, and for $n < N$ let $B_{j,\sigma}^+(n, N)$ be the event of $j$ vertex-disjoint primal arms in $T \cap \mathbb{H}$ across $S_N^+ \setminus S_n^+$ in counterclockwise (right-to-left) order with color sequence $\sigma$ (all interior vertices in $(S_N^+ \setminus S_n^+) \cap \mathbb{H}$, with endpoints in $\mathbb{H}$ adjacent to or inside $S_n^+$, resp.\ outside $S_N^+$).
Because $\mathbb{H} = \{v > 0\}$ is convex and every edge of $T$ has length at most $d_{\max}$, any crossing of a rectangle contained in $\{v \ge 2 d_{\max}\}$ has all its vertices (including endpoint overhangs) strictly inside $\{v \ge d_{\max}\} \subset \mathbb{H}$; conversely, any full circuit in $B(z, 1.8\ell) \setminus B(z, 1.1\ell)$ separates $B(z, 1.1\ell) \cap \mathbb{H}$ from $(\mathbb{C} \setminus B(z, 1.8\ell)) \cap \mathbb{H}$ in $T \cap \mathbb{H}$ with zero edge-crossing leak across $\{v = 0\}$.

\emph{Step 5a: Well-separated half-plane arms, gluing, and a priori bounds.}
For $\eta \in (0, 2^{-48})$ with $\eta^{1/2} < 1/(16 j)$ (so $\eta^{3/4} \ll \eta^{1/2}$ and $2\eta^{1/16} < 1/4$), a tuple of $j$ arms across $S_N^+ \setminus S_n^+$ is called \emph{$\eta$-well-separated on $\partial^+ S_N$} (event $\widetilde{B}_{j,\sigma}^{+, \cdot/\eta}(n, N)$) if their outer endpoints $z'_1, \dots, z'_j$ lie along $\partial^+ S_N$ at pairwise distance at least $\eta^{1/2} N$ and at distance at least $\eta^{1/8} N$ from the four boundary corners/feet $\mathcal{Z}_{\mathrm{ext}}(N) := \{(\pm N, 0), (\pm N, N)\}$, and each arm extends inside $B(z'_i, \eta^{3/4} N) \cap (\mathbb{H} \setminus S_N^+)$ across the $(2\eta^{3/4} N) \times (\eta N)$ rectangular landing box $L_i$ attached externally to $\partial^+ S_N$ centered at $z'_i$ (width $2\eta^{3/4} N$ parallel to $\partial^+ S_N$, outward thickness $\eta N$, aspect ratio $2\eta^{-1/4} = O_\eta(1)$, with every $L_i \subset \{v \ge \frac{1}{2}\eta^{1/8} N\} \subset \{v \ge 2 d_{\max}\}$ and pairwise separated by $\ge \frac{1}{2}\eta^{1/2} N$); writing $\widetilde{B}_{j,\sigma}^{+, \cdot/\eta, I'}(n, N)$ when the boxes $L_i$ are prescribed by a fixed $\eta$-separated sequence $I'$ along $\partial^+ S_N$, and defining internal well-separateness on $\partial^+ S_n$ symmetrically (with $\mathcal{Z}_{\mathrm{int}}(n) := \{(\pm n, 0), (\pm n, n)\}$ and inward $(2\eta^{3/4} n) \times (\eta n)$ landing boxes inside $S_n^+ \cap \{v \ge \frac{1}{2}\eta^{1/8} n\}$).
Given any $\eta$-separated external landing sequence $I$ on $\partial^+ S_N$ and any $\eta'_0$-separated landing sequence $I'$ on $\partial^+ S_{2N}$, placing a monochromatic crossing of each $L_i$ parallel to $\partial^+ S_N$ (which necessarily intersects any arm crossing $L_i$ from its inner to its outer face, with RSW probability $\ge c(2\eta^{-1/4}) > 0$) and extending along $j$ pairwise-disjoint polygonal corridors of width $\ge c_0(\eta, \eta'_0, j) N$ inside $(S_{2N}^+ \setminus S_N^+) \cap \{v \ge \frac{1}{4}\min(\eta^{1/8}, (\eta'_0)^{1/8}) N\}$ connecting $I_i$ to $I'_i$ (keeping pairwise separation $\ge 4 d_{\max}$) via uniform Euclidean RSW and local-monotone Harris--FKG (\cite[Lemma~12]{Nolin2008}) shows that extending arms from $I$ on $\partial^+ S_N$ to $I'$ on $\partial^+ S_{2N}$ (and symmetrically inward from $\partial^+ S_{2n}$ to $\partial^+ S_n$, or gluing inner and outer well-separated arms across $S_{2n}^+ \setminus S_n^+$) multiplies the probability by a positive factor depending only on $(j, \eta, \eta'_0, T, c(\cdot))$; in particular, fixing an internal square-box separation parameter $\bar{\eta}_0 \in (0, 2^{-48})$ with $\bar{\eta}_0^{1/2} < 1/(16 j)$, one-step dyadic extension at fixed separation $\bar{\eta}_0$ costs at most a fixed constant $C_0 = C_0(j, \bar{\eta}_0, T, c(\cdot)) < \infty$.
Iterating one-step extension $K - k$ times gives the a priori lower bound $\mathbb{P}_p(\widetilde{B}_{j,\sigma}^{+, \bar{\eta}_0, \bar{I} / \bar{\eta}_0, \bar{I}'}(2^k, 2^K)) \ge c' C_0^{-(K - k)}$.

\emph{Step 5b: Single-annulus half-plane separation lemma (analog of \cite[Lemma~14]{Nolin2008}).}
For any $N \in [r_0, L_0/2]$, set $M := 2N$, choose a generic perturbation $\varepsilon_N \in (0, 10^{-6} d_{\max})$ so that no vertex of $T$ lies on $\partial^+ S_{N + 4 d_{\max} + \varepsilon_N} \cup \partial^+ S_{M - 4 d_{\max} - \varepsilon_N}$ and no primal edge of $T$ passes through any corner of $\partial^+ S_{N + 4 d_{\max} + \varepsilon_N} \cup \partial^+ S_{M - 4 d_{\max} - \varepsilon_N}$, and consider the buffered half-plane annulus $D_N^+ := S_{M - 4 d_{\max} - \varepsilon_N}^+ \setminus S_{N + 4 d_{\max} + \varepsilon_N}^+$, which is a single simply connected topological rectangle in $\mathbb{H}$ with inner geometric boundary arc $\partial_{\mathrm{in}} D_N^+ := \partial^+ S_{N + 4 d_{\max} + \varepsilon_N}$, outer geometric boundary arc $\partial_{\mathrm{out}} D_N^+ := \partial^+ S_{M - 4 d_{\max} - \varepsilon_N}$, bottom-right side $B_R \subset \partial \mathbb{H}$, and bottom-left side $B_L \subset \partial \mathbb{H}$.
Let $G_N^+$ be the finite planar subgraph of $T \cap \mathbb{H}$ with vertex set $V(G_N^+) := V(T) \cap D_N^+$ and edge set $E(G_N^+) := \{\{u, v\} \in E(T) : [u, v] \subset \operatorname{int}(D_N^+)\}$ (so every vertex and every edge of $G_N^+$ lies strictly inside $\operatorname{int}(D_N^+) \subset S_{M - 4 d_{\max} - \varepsilon_N}^+$, strictly disjoint from $G_{2N}^+$, $G_{N/2}^+$, and $\mathbb{H} \setminus S_{M - 4 d_{\max} - \varepsilon_N}^+$).
Define its inner and outer boundary vertex sets $V_{\mathrm{in}} := \{v \in V(G_N^+) : v \text{ is incident to a primal edge of } T \cap \mathbb{H} \text{ intersecting } \partial_{\mathrm{in}} D_N^+\}$ and $V_{\mathrm{out}} := \{v \in V(G_N^+) : v \text{ has a neighbor in } T \cap (\mathbb{H} \setminus S_{M - 4 d_{\max} - \varepsilon_N}^+)\}$.
Fix deterministically (independent of the coloring) for each $v \in V_{\mathrm{in}}$ (resp.\ $v \in V_{\mathrm{out}}$) one witness primal edge $e_{\mathrm{in}}(v)$ intersecting $\partial_{\mathrm{in}} D_N^+$ and let $p_{\mathrm{in}}(v)$ be its \emph{first} intersection with $\partial_{\mathrm{in}} D_N^+$ moving from $v$ (resp.\ one witness primal edge $e_{\mathrm{out}}(v)$ crossing $\partial_{\mathrm{out}} D_N^+$ at its unique intersection $p_{\mathrm{out}}(v)$).
Because no vertex of $T$ lies on $\partial_{\mathrm{in}} D_N^+ \cup \partial_{\mathrm{out}} D_N^+$, no primal edge passes through a corner (so even if two vertices of $V_{\mathrm{in}}$ share a reflex-corner-clipping edge of $T \setminus E(G_N^+)$, their first intersections with $\partial_{\mathrm{in}} D_N^+$ are strictly distinct), and distinct straight primal edges of $T$ are disjoint in their open interiors, the boundary feet $\{p_{\mathrm{in}}(v) : v \in V_{\mathrm{in}}\}$ are strictly distinct along $\partial_{\mathrm{in}} D_N^+$ and the boundary feet $\{p_{\mathrm{out}}(v) : v \in V_{\mathrm{out}}\}$ are strictly distinct along $\partial_{\mathrm{out}} D_N^+$, with $[v, p_{\mathrm{in}}(v)) \subset \operatorname{int}(D_N^+)$ and $[v, p_{\mathrm{out}}(v)) \subset \operatorname{int}(D_N^+)$ pairwise disjoint.
Every proper crossing $c$ of $G_N^+$ from $V_{\mathrm{in}}$ to $V_{\mathrm{out}}$ (with only its first vertex $b(c)$ in $V_{\mathrm{in}}$ and only its last vertex $z(c)$ in $V_{\mathrm{out}}$) extends via its two witness subsegments to a simple polygonal crosscut $\overline{c} := [p_{\mathrm{in}}(b(c)), b(c)] \cup c \cup [z(c), p_{\mathrm{out}}(z(c))]$ of $D_N^+$ lying wholly in $\operatorname{int}(D_N^+)$ except at its two boundary endpoints and composed solely of primal edges and subsegments of primal edges of $T$; by straight-edge planarity, no edge of $G_N^+$ crosses $\overline{c}$, so $D_N^+ \setminus \overline{c}$ splits cleanly into right and left open subdisks $R(c)$ and $L(c)$ with no edges of $G_N^+$ between $V(G_N^+) \cap R(c)$ and $V(G_N^+) \cap L(c)$.
Under the uniform Euclidean RSW hypothesis at parameter $p$, gluing eight overlapping rectangles of bounded aspect ratio in an octagonal ring inside any annulus $B(z, 1.8\ell) \setminus B(z, 1.1\ell)$ ($\ell \ge 10 r_*$) yields a full black circuit (and likewise a full white circuit) with probability at least $c'_{\mathrm{circ}} = c'_{\mathrm{circ}}(c(\cdot)) > 0$.
We claim that for every $\delta > 0$, there exists $\eta = \eta(\delta, T, c(\cdot)) \in (0, 2^{-48})$ such that whenever $\eta N \ge 10 r_*$, with probability at least $1 - \delta$ there is an event $\mathcal{S}_N^{\mathrm{ext}}(\eta)$ depending only on vertices inside the $\ell_\infty$-annulus $B_{\ell_\infty}(0, 2.25 N) \setminus B_{\ell_\infty}(0, N + 2 d_{\max})$ (where $B_{\ell_\infty}(0, L) := [-L, L]^2$, so in particular $\mathcal{S}_N^{\mathrm{ext}}(\eta)$ is strictly outside $S_{N + 2 d_{\max}}^+$ and strictly inside $B_{\ell_\infty}(0, 2.25 N)$) with the following full-arm rerouting property: for \emph{every} inner scale $n \in [r_0, N]$ and every ordered tuple $\gamma_1, \dots, \gamma_{t'}$ of pairwise vertex-disjoint monochromatic arms in $T \cap \mathbb{H}$ across $S_{M - 4 d_{\max} - \varepsilon_N}^+ \setminus S_n^+$ (starting at counterclockwise-ordered vertices $\hat{u}_1, \dots, \hat{u}_{t'}$ at $\partial^+ S_n$ and trimmed at their first hit on $V_{\mathrm{out}}$), there exist pairwise vertex-disjoint monochromatic arms $\hat{\gamma}_1, \dots, \hat{\gamma}_{t'}$ across $S_M^+ \setminus S_n^+$ starting at the \emph{exact same} inner vertices $\hat{u}_1, \dots, \hat{u}_{t'}$ with the same colors, ending at $\eta$-well-separated outer endpoints on $\partial^+ S_M$ (with outward $(2\eta^{3/4} M) \times (\eta M)$-landing extensions in $\mathbb{H} \setminus S_M^+$).

To prove this claim, let $c_1, \dots, c_t$ be the maximal greedy sequence of successive \emph{rightmost} (closest to $B_R$) monochromatic proper crossings of $G_N^+$ from $V_{\mathrm{in}}$ to $V_{\mathrm{out}}$, ordered right to left with colors $\sigma_1, \dots, \sigma_t$ and outer endpoints $z_1, \dots, z_t \in V_{\mathrm{out}}$ (and strictly distinct outer feet $p_{\mathrm{out}}(z_1), \dots, p_{\mathrm{out}}(z_t)$ ordered right to left along $\partial_{\mathrm{out}} D_N^+$): at each step, the rightmost black crossing and rightmost white crossing in the remaining subgraph $G_N^+ \cap L(c_{u-1})$ strictly to the left of $\overline{c}_{u-1}$ are vertex-disjoint, so one lies strictly to the right of the other and is chosen as $c_u$, stopping when no monochromatic crossing remains.
First, any $t$ disjoint monochromatic crossings contain at least $\lceil t/2 \rceil$ crossings of the same color; a white (resp.\ black) semi-annular arch in $S_{1.8N}^+ \setminus S_{1.2N}^+$ whose two vertical feet extend across $\{v = 0\}$ down to $\{v \le -2 d_{\max}\}$ occurs with probability $\ge \delta' > 0$ by uniform Euclidean RSW and blocks every black (resp.\ white) crossing of $G_N^+$ by straight-edge planarity.
By Theorem~\ref{thm:reimer} (or monotone BK), $\mathbb{P}_p(t \ge M_0) \le 2(1 - \delta')^{\lceil M_0/2 \rceil} \le \delta/4$ for a fixed $M_0 = M_0(\delta, T, c(\cdot))$.
Second, around each of the four corner/foot points $Z \in \mathcal{Z}_{\mathrm{ext}}(M - 4 d_{\max} - \varepsilon_N)$, consider the concentric disjoint annuli $A_l(Z) := B(Z, 1.8 \cdot 4^l) \setminus B(Z, 1.1 \cdot 4^l)$: by uniform Euclidean RSW and independence across annuli separated by $\ge 20 d_{\max}$, with failure probability at most $8(1 - c'_{\mathrm{circ}})^{c \log(1/\eta)}$, each $Z$ is surrounded by both a full black circuit in $4^l \in [\eta^{1/8} M, \frac{1}{2}\eta^{3/32} M]$ and a full white circuit in $4^l \in [\eta^{3/32} M, \frac{1}{2}\eta^{1/16} M]$, preventing any monochromatic crossing of $G_N^+$ from landing with $z_u$ within distance $1.1\eta^{1/8} M$ of $\mathcal{Z}_{\mathrm{ext}}(M - 4 d_{\max} - \varepsilon_N)$.
Third, for each $u \in \{1, \dots, M_0-1\}$ and each fixed candidate prefix $(\tilde{c}_1, \tilde{\sigma}_1), \dots, (\tilde{c}_u, \tilde{\sigma}_u)$ whose outer endpoint $z_u \in V_{\mathrm{out}}$ satisfies $\operatorname{dist}(z_u, \mathcal{Z}_{\mathrm{ext}}(M - 4 d_{\max} - \varepsilon_N)) \ge 1.1\eta^{1/8} M$, let $L(\tilde{c}_u)$ be the open left-hand subdisk of $D_N^+ \setminus \overline{\tilde{c}}_u$, let $(\partial_{\mathrm{out}} D_N^+)_{\mathrm{left}}(p_{\mathrm{out}}(z_u))$ (resp.\ $(\partial_{\mathrm{out}} D_N^+)_{\mathrm{right}}(p_{\mathrm{out}}(z_u))$) be the open subarc of $\partial_{\mathrm{out}} D_N^+$ strictly to the left (resp.\ right) of $p_{\mathrm{out}}(z_u)$, and define the simply connected open domain
\[
\Omega_{\mathrm{left}}(\tilde{c}_u) := L(\tilde{c}_u) \cup (\partial_{\mathrm{out}} D_N^+)_{\mathrm{left}}(p_{\mathrm{out}}(z_u)) \cup (\mathbb{H} \setminus S_{M - 4 d_{\max} - \varepsilon_N}^+).
\]
Because $V(G_N^+) \subset \operatorname{int}(D_N^+)$ is partitioned into $V(G_N^+) \cap R(\tilde{c}_u)$, $V(\tilde{c}_u)$, and $V(G_N^+) \cap L(\tilde{c}_u)$ with no edges of $G_N^+$ between $R(\tilde{c}_u)$ and $L(\tilde{c}_u)$, the event $E_u := \{t \ge u,\; (c_v, \sigma_v) = (\tilde{c}_v, \tilde{\sigma}_v) \text{ for } 1 \le v \le u\}$ depends only on vertices in $V(\tilde{c}_u) \cup (V(G_N^+) \cap R(\tilde{c}_u))$, leaving every vertex in
\[
\Omega_{\mathrm{unrev}}(\tilde{c}_u) := (V(G_N^+) \cap L(\tilde{c}_u)) \cup (V(T) \setminus V(G_N^+))
\]
completely unrevealed and i.i.d.-$p$.
Since $V(G_N^+)$ contains no vertices on $\partial_{\mathrm{out}} D_N^+$ or in $\mathbb{H} \setminus S_{M - 4 d_{\max} - \varepsilon_N}^+$, we have the exact inclusion $V(T) \cap \Omega_{\mathrm{left}}(\tilde{c}_u) \subset \Omega_{\mathrm{unrev}}(\tilde{c}_u)$ with zero exceptions.
Since $\eta < 2^{-48}$ (so $0.9\eta^{1/16} M < 0.225 N$ and $2\eta^{1/4} M < \frac{1}{2}\eta^{1/8} M$), all protecting annuli around $\mathcal{Z}_{\mathrm{ext}}(M - 4 d_{\max} - \varepsilon_N)$ and around $z_u$ (as well as the semi-annular arch in $S_{1.8N}^+ \setminus S_{1.2N}^+$ with feet down to $v \in [-0.1N, -2 d_{\max}]$) stay strictly inside $B_{\ell_\infty}(0, 2.25 N) \setminus B_{\ell_\infty}(0, N + 2 d_{\max})$, and the ball $B(z_u, 2\eta^{1/4} M)$ stays strictly inside $\{v > \frac{1}{2}\eta^{1/8} M\} \subset \mathbb{H}$, avoids $\partial_{\mathrm{in}} D_N^+$, and meets $\partial_{\mathrm{out}} D_N^+$ only along a single straight segment through $p_{\mathrm{out}}(z_u)$.
Let $z'_u \in \partial^+ S_M$ be the orthogonal outward projection of $z_u$ (at distance $< 5 d_{\max} + \varepsilon_N < 5.01 d_{\max}$ from $z_u$), and let $L_u$ be the external $(2\eta^{3/4} M) \times (\eta M)$ landing box attached to $\partial^+ S_M$ centered at $z'_u$.
Coupling $\omega|_{\Omega_{\mathrm{unrev}}(\tilde{c}_u)}$ with an auxiliary i.i.d.-$p$ configuration $\tilde{\omega}$ on $T$, with conditional failure probability at most $3(1 - c'_{\mathrm{circ}})^{c \log(1/\eta)}$ the configuration $\tilde{\omega}$ contains:
(i) a full $\overline{\sigma}_u$-colored circuit $\tilde{\gamma}_{1,u}$ in some $A_l(z_u)$ with $4^l \in [\eta^{1/2} M, \frac{1}{2}\eta^{3/8} M]$; because $|z_u - p_{\mathrm{out}}(z_u)| \le d_{\max} \ll 1.1\eta^{1/2} M$, $\tilde{\gamma}_{1,u}$ separates $p_{\mathrm{out}}(z_u)$ from $\partial_{\mathrm{in}} D_N^+$ in $\mathbb{C}$, so $\tilde{\gamma}_{1,u} \cap L(\tilde{c}_u)$ separates $p_{\mathrm{out}}(z_u)$ from $\partial_{\mathrm{in}} D_N^+$ inside $L(\tilde{c}_u)$ and yields a simple $\overline{\sigma}_u$-colored crosscut $\gamma_{1,u} \subset (V(G_N^+) \cap L(\tilde{c}_u)) \cap A_l(z_u) \subset \Omega_{\mathrm{unrev}}(\tilde{c}_u)$ from a vertex $q_{1,u} \in V_{\mathrm{out}} \cap L(\tilde{c}_u)$ (with foot $p_{\mathrm{out}}(q_{1,u})$ strictly left of $p_{\mathrm{out}}(z_u)$) to a neighbor of $\tilde{c}_u$, blocking any $\sigma_u$-colored crossing $c_v$ ($v > u$) from landing within $1.1\eta^{1/2} M - 4 d_{\max}$ of $z_u$;
(ii) a full $\sigma_u$-colored circuit $\tilde{\gamma}_{2,u}$ in some $A_l(z_u)$ with $4^l \in [\eta^{3/8} M, \frac{1}{2}\eta^{1/4} M]$, similarly yielding a simple $\sigma_u$-colored crosscut $\gamma_{2,u} \subset (V(G_N^+) \cap L(\tilde{c}_u)) \cap A_l(z_u) \subset \Omega_{\mathrm{unrev}}(\tilde{c}_u)$ from $q_{2,u} \in V_{\mathrm{out}} \cap L(\tilde{c}_u)$ (with $p_{\mathrm{out}}(q_{2,u})$ strictly left of $p_{\mathrm{out}}(q_{1,u})$) to a neighbor of $\tilde{c}_u$, blocking any $\overline{\sigma}_u$-colored crossing $c_v$ ($v > u$) within $1.1\eta^{3/8} M - 4 d_{\max}$ of $z_u$; and
(iii) a full $\sigma_u$-colored circuit $\tilde{\gamma}_u$ in some $A_l(z_u)$ with $4^l \in [4\eta M, \frac{1}{2}\eta^{3/4} M]$ (so $\tilde{\gamma}_u \subset B(z_u, 0.9\eta^{3/4} M) \setminus B(z_u, 4.4\eta M)$ lies strictly inside $B(z'_u, \eta^{3/4} M)$).
Because $|z_u - p_{\mathrm{out}}(z_u)| \le d_{\max} \ll 4.4\eta M$, $\tilde{\gamma}_u$ separates $p_{\mathrm{out}}(z_u)$ from $\infty$ in $\mathbb{C}$, so $\tilde{\gamma}_u \cap \Omega_{\mathrm{left}}(\tilde{c}_u)$ disconnects a small neighborhood of $p_{\mathrm{out}}(z_u)$ from $\infty$ inside the simply connected open disk $\Omega_{\mathrm{left}}(\tilde{c}_u)$.
Since $\tilde{c}_u$ is a proper crossing of $G_N^+$, its only vertex in $V_{\mathrm{out}}$ is $z_u$ (whose neighbors lie within $d_{\max} \ll 4.4\eta M$ of $z_u$ and hence miss $\tilde{\gamma}_u$), so every vertex of $\tilde{\gamma}_u \cap \Omega_{\mathrm{left}}(\tilde{c}_u)$ adjacent to $\tilde{c}_u$ lies strictly inside $L(\tilde{c}_u)$.
Therefore $\tilde{\gamma}_u$ contains a simple $\sigma_u$-colored subpath $\alpha_u$ whose entire vertex set lies in $V(T) \cap \Omega_{\mathrm{left}}(\tilde{c}_u) \cap A_l(z_u) \subset \Omega_{\mathrm{unrev}}(\tilde{c}_u)$, starting at a neighbor of $\tilde{c}_u$ in $L(\tilde{c}_u)$ and ending at a vertex in $\mathbb{H} \setminus S_{M - 4 d_{\max} - \varepsilon_N}^+$ adjacent across $(\partial_{\mathrm{out}} D_N^+)_{\mathrm{right}}(p_{\mathrm{out}}(z_u))$ to $R(\tilde{c}_u)$ (outside $B(z_u, 4.4\eta M)$).
Moving inside $\Omega_{\mathrm{left}}(\tilde{c}_u) \cap (B(z_u, 0.9\eta^{3/4} M) \setminus B(z_u, 4.4\eta M))$ from $L(\tilde{c}_u)$ to $(\partial_{\mathrm{out}} D_N^+)_{\mathrm{right}}(p_{\mathrm{out}}(z_u))$ without crossing $\overline{\tilde{c}}_u$, the path $\alpha_u$ must cross the outward normal ray from $p_{\mathrm{out}}(z_u)$ at distance at least $4.4\eta M - d_{\max} > \eta M + 4 d_{\max} + \varepsilon_N$ outside $\partial_{\mathrm{out}} D_N^+$ (strictly beyond the outer face of $L_u$) without ever touching the side faces of $L_u$ (which lie at lateral distance $\eta^{3/4} M > 0.9\eta^{3/4} M + 5 d_{\max}$ from $z_u$).
Letting $v_{\mathrm{end}}$ be the \emph{first} vertex of $\alpha_u$ (moving from $\tilde{c}_u$) strictly outside the outer face of $L_u$ and letting $v_{\mathrm{start}}$ be the \emph{last} vertex of $\alpha_u$ before $v_{\mathrm{end}}$ that is adjacent to $\tilde{c}_u$, the trimmed subpath $\beta_u := \alpha_u[v_{\mathrm{start}}, v_{\mathrm{end}}] \subset V(T) \cap \Omega_{\mathrm{left}}(\tilde{c}_u) \cap B(z_u, 0.9\eta^{3/4} M) \subset \Omega_{\mathrm{unrev}}(\tilde{c}_u)$ is a simple $\sigma_u$-colored path present in $\omega$ connecting $\tilde{c}_u$ across $L_u$ to the outer face of $L_u$ inside $B(z'_u, \eta^{3/4} M) \cap \mathbb{H}$.
Averaging over all prefixes for each $u \in \{1, \dots, M_0-1\}$, taking a union bound over $u$, and choosing $\eta$ sufficiently small makes the total failure probability at most $\delta/4 + (3 M_0 + 8)(1 - c'_{\mathrm{circ}})^{c \log(1/\eta)} \le \delta$.

Whenever this good event $\mathcal{S}_N^{\mathrm{ext}}(\eta)$ occurs, let $R_{\mathrm{full}} := (S_{M - 4 d_{\max} - \varepsilon_N}^+ \setminus S_n^+) \cap \mathbb{H}$ and construct pairwise-disjoint monochromatic arms $\hat{\gamma}_1, \dots, \hat{\gamma}_{t'}$ across $R_{\mathrm{full}}$ from $\hat{u}_1, \dots, \hat{u}_{t'}$ to $z_{w_1}, \dots, z_{w_{t'}}$ ($1 \le w_1 < \dots < w_{t'} \le t$, matching colors, with every vertex of $\hat{\gamma}_m$ inside $S_{M - 4 d_{\max} - \varepsilon_N}^+$) by backward induction on $m = t', t'-1, \dots, 1$, maintaining:
(I0) $\hat{\gamma}_m = \gamma_m[\hat{u}_m, \hat{a}_m] \cup c_{w_m}[\hat{a}_m, z_{w_m}]$ is simple, with $\gamma_m[\hat{u}_m, \hat{a}_m)$ completely disjoint from $\bigcup_{v < w_{m+1}} c_v$ (setting $w_{t'+1} := t + 1$); and
(I1) for $m < t'$, $\hat{\gamma}_m$ lies strictly in the right-hand open subdisk $R_{\mathrm{full}}^+(\hat{\gamma}_{m+1})$ of $R_{\mathrm{full}} \setminus (\hat{\gamma}_{m+1} \cup [z_{w_{m+1}}, p_{\mathrm{out}}(z_{w_{m+1}})])$ (containing $\hat{u}_1, \dots, \hat{u}_m$).
For $m = t'$, the final crossing leg of $\gamma_{t'}$ in $G_N^+$ (starting at the endpoint in $V_{\mathrm{in}}$ immediately after its last edge intersecting $\partial_{\mathrm{in}} D_N^+$, so all subsequent edges lie strictly in $\operatorname{int}(D_N^+)$ and hence in $E(G_N^+)$) crosses $G_N^+$ from $V_{\mathrm{in}}$ to $V_{\mathrm{out}}$ and therefore hits $\bigcup_{v \le t} c_v$ by maximality of $\{c_1, \dots, c_t\}$; let $\hat{a}_{t'}$ be the \emph{first} vertex along the entire arm $\gamma_{t'}$ that hits $\bigcup_{v \le t} c_v$ (say $\hat{a}_{t'} \in c_{w_{t'}}$), and set $\hat{\gamma}_{t'} := \gamma_{t'}[\hat{u}_{t'}, \hat{a}_{t'}] \cup c_{w_{t'}}[\hat{a}_{t'}, z_{w_{t'}}]$, establishing (I0).
For $m < t'$, let $\hat{P}_m$ be the prefix of the full arm $\gamma_m$ from $\hat{u}_m$ up to (excluding) its first hit $p^*$ on $\hat{\gamma}_{m+1}$ (or all of $\gamma_m$ if $\gamma_m \cap \hat{\gamma}_{m+1} = \emptyset$); thus $\hat{P}_m \subset R_{\mathrm{full}}^+(\hat{\gamma}_{m+1})$.
We claim $\hat{P}_m$ intersects $\bigcup_{v < w_{m+1}} c_v$.
Suppose not.
If $p^*$ does not exist, then $\hat{P}_m = \gamma_m$ ends at a vertex $y_m \in V_{\mathrm{out}}$ whose foot $p_{\mathrm{out}}(y_m)$ lies strictly right of $p_{\mathrm{out}}(z_{w_{m+1}})$; its final crossing leg $\lambda_m$ in $G_N^+$ (starting at the endpoint in $V_{\mathrm{in}}$ immediately after its last edge intersecting $\partial_{\mathrm{in}} D_N^+$) avoids $c_1, \dots, c_{w_{m+1}-1}$ and hence, since no edge of $G_N^+$ crosses $\overline{c}_1, \dots, \overline{c}_{w_{m+1}-1}$, lies either in $L(c_{v-1}) \cap R(c_v)$ for some $1 \le v \le w_{m+1}-1$ (setting $L(c_0) := D_N^+$, immediately contradicting rightmostness of $c_v$ in $G_N^+ \cap L(c_{v-1})$) or else in $L(c_{w_{m+1}-1})$ (where, after its last contact with $c_{w_{m+1}}$ if any, it yields a crossing of $G_N^+$ strictly right of $\overline{c}_{w_{m+1}}$ and strictly left of $\overline{c}_{w_{m+1}-1}$, contradicting rightmostness of $c_{w_{m+1}}$).
If $p^*$ exists, then since $\gamma_m \cap \gamma_{m+1} = \emptyset$, we have $p^* \in c_{w_{m+1}}(\hat{a}_{m+1}, z_{w_{m+1}}]$ (so $\gamma_m$ and $c_{w_{m+1}}$ have the same color).
Because $\hat{\gamma}_{m+1} \cup [z_{w_{m+1}}, p_{\mathrm{out}}(z_{w_{m+1}})]$ is a simple crossing of $R_{\mathrm{full}}$ from $\partial^+ S_n$ to $\partial_{\mathrm{out}} D_N^+$ whose orientation along its terminal arc $c_{w_{m+1}}(\hat{a}_{m+1}, z_{w_{m+1}}]$ agrees with $c_{w_{m+1}}$, the path $\hat{P}_m \subset R_{\mathrm{full}}^+(\hat{\gamma}_{m+1})$ must arrive at $p^*$ from the right side of $c_{w_{m+1}}$; tracing $\hat{P}_m$ backward from $p^*$ along edges of $E(G_N^+)$ (noting that no edge of $\hat{P}_m$ before $p^*$ crosses $\partial_{\mathrm{out}} D_N^+$ or $\partial \mathbb{H}$, so the first backward edge outside $E(G_N^+)$ must intersect $\partial_{\mathrm{in}} D_N^+$ and thus departs from $V_{\mathrm{in}}$) to its first hit on $V_{\mathrm{in}} \cup c_{w_{m+1}}[b(c_{w_{m+1}}), \hat{a}_{m+1})$ gives a same-color right bypass of $c_{w_{m+1}}$ strictly left of $\overline{c}_{w_{m+1}-1}$, again contradicting rightmostness of $c_{w_{m+1}}$.
Thus $\hat{P}_m$ hits $\bigcup_{v < w_{m+1}} c_v$.
Let $\hat{a}_m$ be the \emph{first} vertex along the entire prefix $\hat{P}_m$ on $\bigcup_{v < w_{m+1}} c_v$ (say $\hat{a}_m \in c_{w_m}$ with $w_m < w_{m+1}$), and set $\hat{\gamma}_m := \gamma_m[\hat{u}_m, \hat{a}_m] \cup c_{w_m}[\hat{a}_m, z_{w_m}]$.
Then (I0) holds immediately by minimality of $\hat{a}_m$.
Furthermore, $\gamma_m[\hat{u}_m, \hat{a}_m] \subset \hat{P}_m$ is disjoint from $\hat{\gamma}_{m+1}$, while $c_{w_m}$ is disjoint from both $c_{w_{m+1}}$ and $\gamma_{m+1}[\hat{u}_{m+1}, \hat{a}_{m+1})$ (by (I0) for $m+1$, since $w_m < w_{m+1} < w_{m+2}$); hence $\hat{\gamma}_m$ is completely disjoint from $\hat{\gamma}_{m+1}$ and starts at $\hat{u}_m \in R_{\mathrm{full}}^+(\hat{\gamma}_{m+1})$, preserving (I1) (and hence pairwise disjointness from all $\hat{\gamma}_k$, $k > m$).

Finally, for each $m \in \{1, \dots, t'\}$, the $\overline{\sigma}_{w_m}$-colored crosscut $\gamma_1 := \gamma_{1, w_m} \subset (V(G_N^+) \cap L(c_{w_m})) \cap (B(z_{w_m}, 0.9\eta^{3/8} M) \setminus B(z_{w_m}, 1.1\eta^{1/2} M))$ from (i), running from $q_1 := q_{1,w_m} \in V_{\mathrm{out}} \cap L(c_{w_m})$ (with foot $p_{\mathrm{out}}(q_1)$ left of $p_{\mathrm{out}}(z_{w_m})$) to its neighbor $x_1 \in c_{w_m}$, extends via $[q_1, p_{\mathrm{out}}(q_1)]$ to crosscut $L(c_{w_m})$ into a corner subdisk $U_{\mathrm{near}}$ (whose $c_{w_m}$-boundary is $c_{w_m}[x_1, z_{w_m}] \cup [z_{w_m}, p_{\mathrm{out}}(z_{w_m})]$ and whose $\partial_{\mathrm{out}} D_N^+$-boundary is the segment $[p_{\mathrm{out}}(q_1), p_{\mathrm{out}}(z_{w_m})]$) and a main subdisk $U_{\mathrm{far}}$ (containing $\partial_{\mathrm{in}} D_N^+ \cap \overline{L(c_{w_m})}$ and bounded along $c_{w_m}$ by $c_{w_m}[b(c_{w_m}), x_1]$).
Similarly, the $\sigma_{w_m}$-colored crosscut $\gamma_2 := \gamma_{2, w_m} \subset (V(G_N^+) \cap L(c_{w_m})) \cap (B(z_{w_m}, 0.9\eta^{1/4} M) \setminus B(z_{w_m}, 1.1\eta^{3/8} M))$ from (ii), running from $q_2 := q_{2,w_m} \in V_{\mathrm{out}} \cap L(c_{w_m})$ (with $p_{\mathrm{out}}(q_2)$ left of $p_{\mathrm{out}}(q_1)$) to its neighbor $x_2 \in c_{w_m}$, crosscuts $L(c_{w_m})$ into a larger corner subdisk $U_{\mathrm{near}}^{(2)} \supset \gamma_1 \cup U_{\mathrm{near}}$ (since $\gamma_1 \subset B(z_{w_m}, 0.9\eta^{3/8} M)$ is disjoint from $\gamma_2$ and $p_{\mathrm{out}}(q_1) \in [p_{\mathrm{out}}(q_2), p_{\mathrm{out}}(z_{w_m})]$) and a complementary subdisk $U_{\mathrm{far}}^{(2)}$ containing $\partial_{\mathrm{in}} D_N^+ \cap \overline{L(c_{w_m})}$.
Because $\gamma_m[\hat{u}_m, \hat{a}_m)$ is disjoint from $c_1, \dots, c_{w_m}$ by (I0) and has color $\sigma_{w_m}$ opposite to $\gamma_1$, for $\hat{a}_m \neq b(c_{w_m})$ (otherwise $\hat{a}_m = b(c_{w_m}) \preceq x_1$ trivially) its last excursion inside $G_N^+$ before $\hat{a}_m$ (starting from $V_{\mathrm{in}}$) cannot lie strictly right of $\overline{c}_{w_m}$ (by rightmostness of $c_{w_m}$) and must therefore stay in $U_{\mathrm{far}} \subset L(c_{w_m})$, forcing $\hat{a}_m \preceq x_1$ along $c_{w_m}$; likewise, every earlier excursion of $\gamma_m[\hat{u}_m, \hat{a}_m)$ into $L(c_{w_m})$ enters across $V_{\mathrm{in}} \subset U_{\mathrm{far}}$ without hitting $\gamma_1$ and stays wholly inside $U_{\mathrm{far}}$, disjoint from $U_{\mathrm{near}}$.
Because $\beta_{w_m} \subset V(T) \cap \Omega_{\mathrm{left}}(c_{w_m}) \cap B(z_{w_m}, 0.9\eta^{3/4} M)$ starts at $v_{\mathrm{start}}$ (choose a contact vertex $x_3 \in c_{w_m}$ adjacent to $v_{\mathrm{start}}$; no later vertex of $\beta_{w_m}$ is adjacent to $c_{w_m}$) and stays strictly inside $B(z_{w_m}, 1.1\eta^{1/2} M)$ (disjoint from $\gamma_1$), every entry of $\beta_{w_m}$ into $L(c_{w_m})$ crosses $[p_{\mathrm{out}}(q_1), p_{\mathrm{out}}(z_{w_m})] \subset \partial U_{\mathrm{near}}$; hence $\beta_{w_m} \cap G_N^+ \subset U_{\mathrm{near}}$ and $x_3 \in \partial U_{\mathrm{near}} \cap c_{w_m} = c_{w_m}[x_1, z_{w_m}] \subset c_{w_m}[\hat{a}_m, z_{w_m}] \subset \hat{\gamma}_m$.
For every $k > m$, we have $w_m < w_k < w_{k+1}$, so by (I0) for $k$ the entire path $\hat{\gamma}_k$ is disjoint from $c_{w_m}$ and stays inside $S_{M - 4 d_{\max} - \varepsilon_N}^+$: if $\hat{\gamma}_k$ has color $\sigma_{w_m}$ then $p_{\mathrm{out}}(z_{w_k})$ lies strictly left of $p_{\mathrm{out}}(q_1)$ (blocked by $\gamma_1$) and every component of $\hat{\gamma}_k \cap L(c_{w_m})$ enters $L(c_{w_m})$ only across $\partial U_{\mathrm{far}}$ without crossing $\gamma_1$, hence stays in $U_{\mathrm{far}}$; if $\hat{\gamma}_k$ has color $\overline{\sigma}_{w_m}$ then $p_{\mathrm{out}}(z_{w_k})$ lies strictly left of $p_{\mathrm{out}}(q_2)$ (blocked by $\gamma_2$) and every component of $\hat{\gamma}_k \cap L(c_{w_m})$ enters $L(c_{w_m})$ only across $\partial U_{\mathrm{far}}^{(2)}$ without crossing $\gamma_2$, hence stays in $U_{\mathrm{far}}^{(2)}$. In both cases $\hat{\gamma}_k$ is disjoint from $U_{\mathrm{near}} \supset \beta_{w_m} \cap G_N^+$ (and has no vertices in $\mathbb{H} \setminus S_{M - 4 d_{\max} - \varepsilon_N}^+$).
For every $k < m$, $\hat{\gamma}_k$ lies strictly in $R_{\mathrm{full}}^+(\hat{\gamma}_m)$ by (I1) (and stays inside $S_{M - 4 d_{\max} - \varepsilon_N}^+$); because $\gamma_m[\hat{u}_m, \hat{a}_m) \cap U_{\mathrm{near}} = \emptyset$ and $c_{w_m}[x_1, z_{w_m}] \subset c_{w_m}[\hat{a}_m, z_{w_m}] \subset \hat{\gamma}_m$, the connected open set $U_{\mathrm{near}}$ lies wholly in the left-hand subdisk $R_{\mathrm{full}}^-(\hat{\gamma}_m)$, so $\hat{\gamma}_k$ is also disjoint from $U_{\mathrm{near}} \supset \beta_{w_m} \cap G_N^+$.
Finally, since the balls $B(z'_{w_k}, \eta^{3/4} M)$ ($1 \le k \le t'$) are pairwise disjoint (as $|z'_{w_k} - z'_{w_m}| \ge 1.1\eta^{1/2} M - 15 d_{\max} > \eta^{1/2} M \gg 2\eta^{3/4} M$) and satisfy $\operatorname{dist}(z'_{w_m}, \mathcal{Z}_{\mathrm{ext}}(M)) \ge 1.1\eta^{1/8} M - 15 d_{\max} > \eta^{1/8} M$, the outward extension arcs $\beta_{w_1}, \dots, \beta_{w_{t'}}$ are pairwise disjoint and disjoint from all $\hat{\gamma}_k$ ($k \neq m$), so replacing $\hat{\gamma}_m$ by $\hat{\gamma}_m[\hat{u}_m, x_3] \cup \beta_{w_m}$ extends every arm cleanly across $\partial^+ S_M$ and its external $(2\eta^{3/4} M) \times (\eta M)$ landing box $L_{w_m}$ inside $B(z'_{w_m}, \eta^{3/4} M) \cap (\mathbb{H} \setminus S_M^+)$ with the exact parameter $\eta$.
Interchanging the roles of $\partial_{\mathrm{in}} D_N^+$ and $\partial_{\mathrm{out}} D_N^+$ (scaling the internal protecting annuli by the inner scale $N$, so $\mathcal{S}_N^{\mathrm{int}}(\eta)$ depends only on vertices in $B_{\ell_\infty}(0, 2N - 2 d_{\max}) \setminus B_{\ell_\infty}(0, 0.75 N)$, trimming each arm at its first hit on $V_{\mathrm{in}}$ so all prior edges lie strictly outside $S_{N + 4 d_{\max} + \varepsilon_N}^+$, and applying the identical full-arm backward induction from outer endpoints on $\partial^+ S_{N'}$ for any $N' \ge M$) proves the identical internal separation lemma $\mathcal{S}_N^{\mathrm{int}}(\eta)$ on $\partial^+ S_N$ with failure probability at most $\delta$.

\emph{Step 5c: Dyadic induction, circular passage, extendability, quasi-multiplicativity, and defect arms in $H_\phi$.}
Fix $\bar{\eta}_0 \in (0, 2^{-48})$ with $\bar{\eta}_0^{1/2} < 1/(16 j)$, let $C_0 = C_0(j, \bar{\eta}_0, T, c(\cdot))$ be the one-step extension constant from Step~5a, and choose $\delta \in (0, 1/(2 C_0^2))$ and $\eta' = \eta(\delta, T, c(\cdot))$ from Step~5b.
For powers of two $2^k < 2^{K-3}$ with $\eta' 2^k \ge 10 r_*$, step downward by factors of $4$ at scales $N_i := 2^{K - 2i}$ for $i = 1, \dots, m_{\max} := \lfloor (K - k - 1)/2 \rfloor$ (so $2 m_{\max} \ge K - k - 2$ and $N_{m_{\max}} \ge 2^k$).
Because $\mathcal{S}_{N_i}^{\mathrm{ext}}(\eta')$ depends only on vertices in $B_{\ell_\infty}(0, 2.25 N_i) \setminus B_{\ell_\infty}(0, N_i + 2 d_{\max})$ while $2.25 N_{i+1} = 0.5625 N_i < N_i$, the events $\{\mathcal{S}_{N_i}^{\mathrm{ext}}(\eta')\}_{i=1}^{m_{\max}}$ are mutually independent, and for each $i$ the event $\widetilde{B}_{j,\sigma}^{+, \cdot/\eta'}(2^k, 2 N_i)$ (which depends only on vertices in $B_{\ell_\infty}(0, (1 + \eta') 2 N_i) \subset B_{\ell_\infty}(0, 0.6 N_{i-1})$) is independent of $(\mathcal{S}_{N_1}^{\mathrm{ext}}(\eta'))^c, \dots, (\mathcal{S}_{N_{i-1}}^{\mathrm{ext}}(\eta'))^c$.
Decomposing $B_{j,\sigma}^+(2^k, 2^K) \subset B_{j,\sigma}^+(2^k, 2^{K-1})$ according to the first index $i \in \{1, \dots, m_{\max}\}$ for which $\mathcal{S}_{N_i}^{\mathrm{ext}}(\eta')$ occurs (or all $m_{\max}$ fail) gives
\[
\mathbb{P}_p(B_{j,\sigma}^+(2^k, 2^K))
\le \sum_{i=1}^{m_{\max}} \delta^{i-1} \mathbb{P}_p\big(\widetilde{B}_{j,\sigma}^{+, \cdot/\eta'}(2^k, 2^{K-2i+1})\big) + \delta^{m_{\max}}.
\]
Covering $\partial^+ S_{2^{K-2i+1}}$ by $O((\eta')^{-3/4})$ intervals of length $\frac{1}{2}(\eta')^{3/4} 2^{K-2i+1}$ (so each $z'_u$ lies inside a grid-centered $(3(\eta')^{3/4} 2^{K-2i+1}) \times (\eta' 2^{K-2i+1})$ landing box), passing to the optimal landing sequence at cost $C_1(\eta', j)$, extending one dyadic step to a prescribed $\bar{\eta}_0$-separated sequence $\bar{I}'$ at cost $C_2(\eta', \bar{\eta}_0, j)$, extending the remaining $2i - 2$ dyadic steps at cost $C_0^{2i - 2}$ (where $\sum_{i \ge 1} (\delta C_0^2)^{i-1} < 2$), and absorbing $\delta^{m_{\max}} \le C_0^2 C_0^{-(K-k)}$ via the a priori lower bound $c' C_0^{-(K-k)}$ from Step~5a yields $\mathbb{P}_p(B_{j,\sigma}^+(2^k, 2^K)) \le C_3 \mathbb{P}_p(\widetilde{B}_{j,\sigma}^{+, \cdot/\bar{\eta}_0, \bar{I}'}(2^k, 2^K))$.
Repeating the identical factor-$4$ induction inward at scales $N'_i := 2^{k + 2i - 1}$ ($1 \le i \le m_{\max}$) using the mutually independent events $\mathcal{S}_{N'_i}^{\mathrm{int}}(\eta')$ (whose supports $B_{\ell_\infty}(0, 2 N'_i - 2 d_{\max}) \setminus B_{\ell_\infty}(0, 0.75 N'_i)$ satisfy $2 N'_i = 0.5 N'_{i+1} < 0.75 N'_{i+1}$) yields full square half-plane arm separation $\mathbb{P}_p(B_{j,\sigma}^+(2^k, 2^K)) \le C_4 \mathbb{P}_p(\widetilde{B}_{j,\sigma}^{+, \bar{\eta}_0, \bar{I} / \bar{\eta}_0, \bar{I}'}(2^k, 2^K))$.

To pass to circular half-annuli $(B(0, R) \setminus B(0, r)) \cap \mathbb{H}$ with arbitrary $\eta_0, \eta'_0$-separated landing arcs $I, I'$: for $2r \le R < 256r$, $A_{j,\sigma}^{+,\phi, I, I'}(0; r, R)$ is realized directly by $j$ disjoint bounded-aspect-ratio RSW corridors inside $(B(0, R) \setminus B(0, r)) \cap \{v \ge c(\eta_0, \eta'_0) r\}$; for $R \ge 256r$, choosing dyadic powers $2^k \in [2r, 4r)$ and $2^K \in (R/4, R/2]$ gives $2^K > 64r > 16 \cdot 2^k$ (hence $2^k < 2^{K-3}$) together with the inclusions $B(0, r) \cap \mathbb{H} \subset S_{2^k}^+$ and $S_{2^K}^+ \subset B(0, R) \cap \mathbb{H}$, so $A_{j,\sigma}^{+,\phi}(0; r, R) \subset B_{j,\sigma}^+(2^k, 2^K)$, and separating $B_{j,\sigma}^+(2^k, 2^K)$ to fixed landing windows on $\partial^+ S_{2^k}, \partial^+ S_{2^K}$ followed by local-monotone FKG corridor extensions inside $(S_{2^k}^+ \setminus B(0, r)) \cap \{v \ge c(\eta_0) r\}$ and $(B(0, R) \setminus S_{2^K}^+) \cap \{v \ge c(\eta'_0) R\}$ into the middle halves of $I_i$ and $I'_i$ proves half-plane arm separation (1) uniformly in $\phi$ and $x \in e^{i\phi}\mathbb{R}$.
Half-plane extendability (2) and quasi-multiplicativity (3) follow immediately from (1), independence across annuli separated by $2 d_{\max}$, and local-monotone FKG gluing across $(B(0, r_2) \setminus B(0, r_2/2)) \cap \mathbb{H}$.
Finally, the half-plane defect-arm bound (4) follows by induction on $d$: for $d \ge 1$, locating the first dyadic half-annulus $(B(0, 2^{i+1}) \setminus B(0, 2^i)) \cap \mathbb{H}$ containing an opposite-colored defect site and excising the $2 d_{\max}$-buffered half-annulus $(B(0, 2^{i+1} + 2 d_{\max}) \setminus B(0, 2^i - 2 d_{\max})) \cap \mathbb{H}$ leaves independent events $A_{j,\sigma}^{+,\phi}(0; 2^k, 2^i - 2 d_{\max})$ (defect-free) and $A_{j,\sigma}^{+,\phi,(d-1)}(0; 2^{i+1} + 2 d_{\max}, 2^K)$ (at most $d - 1$ defects); summing over $i$ via (2)--(3) gives the factor $C(j, d, T, c(\cdot))(1 + \log(R/r))^d$.

\emph{Items (1)--(4) (self-contained proof for bulk arms on arbitrary periodic triangulations $T$).}
Shift coordinates so $x = 0$ and let $S_L := [-L, L]^2$ for $L > 0$, writing $B_{j,\sigma}(n, N)$ for the event of $j$ vertex-disjoint primal arms in $T$ across $S_N \setminus S_n$ in counterclockwise cyclic order with color sequence $\sigma$.
Defining external (resp.\ internal) $\eta$-well-separateness $\widetilde{B}_{j,\sigma}^{\cdot/\eta}(n, N)$ on $\partial S_N$ (resp.\ $\partial S_n$) identically to Step~5a (pairwise distance $\ge \eta^{1/2} N$, distance $\ge \eta^{1/8} N$ from the four corners $\{(\pm N, \pm N)\}$, and outward $(2\eta^{3/4} N) \times (\eta N)$ landing boxes $L_i$ inside $B(z'_i, \eta^{3/4} N) \cap (\mathbb{C} \setminus S_N)$), uniform Euclidean RSW and local-monotone Harris--FKG (\cite[Lemma~12]{Nolin2008}) yield the identical one-step dyadic extension bound (with fixed internal square-box separation $\bar{\eta}_0 \in (0, 2^{-128})$ satisfying $\bar{\eta}_0^{1/2} < 1/(16 j)$ and constant $C_0 = C_0(j, \bar{\eta}_0, T, c(\cdot))$) and a priori lower bound $\mathbb{P}_p(\widetilde{B}_{j,\sigma}^{\bar{\eta}_0, \bar{I} / \bar{\eta}_0, \bar{I}'}(2^k, 2^K)) \ge c' C_0^{-(K - k)}$.

To establish the single-annulus bulk external separation event $\mathcal{S}_N^{\mathrm{bulk}, \mathrm{ext}}(\eta)$ (supported strictly in $B_{\ell_\infty}(0, 2.25 N) \setminus B_{\ell_\infty}(0, N + 2 d_{\max})$ with failure probability $\le \delta$) for any $N \in [r_0, L_0/2]$ and $M := 2N$, fix $\eta \in (0, 2^{-128})$ with $\eta N \ge 100 r_*$ (so $\eta^{1/32} < 1/16$ and $\eta^{1/64} < 1/4$).
Set $M' := M - 4 d_{\max} - \varepsilon_N$ and $N' := N + 4 d_{\max} + \varepsilon_N$ with a generic pair $(\varepsilon_N, \delta_N) \in (0, 10^{-6} d_{\max})^2$ such that no vertex of $T$ lies on $\partial S_{N'} \cup \partial S_{M'} \cup R_0 \cup \partial B((M', \delta_N), \eta^{1/16} M)$ (where $R_0 := [N', M' - \eta^{1/16} M] \times \{\delta_N\}$) and no primal edge of $T$ passes through any corner of $\partial S_{N'}, \partial S_{M'}$ or the points $Z_\pm := (M', \delta_N \pm \eta^{1/16} M)$ and $(M' - \eta^{1/16} M, \delta_N)$.
Slitting the buffered square annulus $A_N := S_{M'} \setminus S_{N'}$ along $R_0$ and removing the small half-disk $\overline{B((M', \delta_N), \eta^{1/16} M)}$ yields the single simply connected topological rectangle
\[
D_N^{\mathrm{cut}} := A_N \setminus \big(R_0 \cup \overline{B((M', \delta_N), \eta^{1/16} M)}\big),
\]
with outer boundary $\partial_{\mathrm{out}} D_N^{\mathrm{cut}} := \partial S_{M'} \setminus \overline{B((M', \delta_N), \eta^{1/16} M)}$ (ordered counterclockwise from $Z_+$ to $Z_-$), inner boundary $\partial_{\mathrm{in}} D_N^{\mathrm{cut}} := \partial S_{N'} \cup R_0^+ \cup R_0^-$ (the two banks of $R_0$, treated as distinct prime-end boundary arcs, together with $\partial S_{N'}$), and side walls $B_R, B_L \subset \partial B((M', \delta_N), \eta^{1/16} M) \cap A_N$.
Define the finite interior-edge graph $G_N^{\mathrm{cut}}$ with $V(G_N^{\mathrm{cut}}) := V(T) \cap D_N^{\mathrm{cut}}$ and $E(G_N^{\mathrm{cut}}) := \{\{u, v\} \in E(T) : [u, v] \subset \operatorname{int}(D_N^{\mathrm{cut}})\}$, inner and outer boundary vertex sets $V_{\mathrm{in}}^{\mathrm{cut}} := \{v \in V(G_N^{\mathrm{cut}}) : v \text{ is incident to a primal edge } [v, w] \text{ whose first exit from } \operatorname{int}(D_N^{\mathrm{cut}}) \text{ lies on } \partial_{\mathrm{in}} D_N^{\mathrm{cut}}\}$ and $V_{\mathrm{out}}^{\mathrm{cut}} := \{v \in V(G_N^{\mathrm{cut}}) : v \text{ is incident to a primal edge } [v, w] \text{ whose first exit from } \operatorname{int}(D_N^{\mathrm{cut}}) \text{ lies on } \partial_{\mathrm{out}} D_N^{\mathrm{cut}}\}$, and distinct witness feet $p_{\mathrm{in}}(v) \in \partial_{\mathrm{in}} D_N^{\mathrm{cut}}$ and $p_{\mathrm{out}}(v) \in \partial_{\mathrm{out}} D_N^{\mathrm{cut}}$ at those first exit points (so $[v, p_{\mathrm{in}}(v)), [v, p_{\mathrm{out}}(v)) \subset \operatorname{int}(D_N^{\mathrm{cut}})$ are pairwise disjoint with no concave boundary clipping) exactly as in Step~5b.
Let $c_1, \dots, c_t$ be the maximal greedy sequence of successive rightmost (closest to $Z_+$) monochromatic proper crossings of $G_N^{\mathrm{cut}}$ from $V_{\mathrm{in}}^{\mathrm{cut}}$ to $V_{\mathrm{out}}^{\mathrm{cut}}$, with colors $\sigma_1, \dots, \sigma_t$ and outer endpoints $z_1, \dots, z_t \in V_{\mathrm{out}}^{\mathrm{cut}}$.

First, we bound $\mathbb{P}_p(t \ge M_0(\eta))$ (noting that the event $\{t < M_0(\eta)\}$ depends only on $G_N^{\mathrm{cut}} \subset S_{M'} \setminus S_{N'}$, while the blocking circuits below are used solely to estimate its probability).
Crossings starting on $\partial S_{N'}$ cross $S_{1.8N} \setminus S_{1.2N}$, where a full black (resp.\ white) circuit occurs with probability $\ge c'_{\mathrm{circ}} > 0$, so by Theorem~\ref{thm:reimer} at most $K_0(\delta, c(\cdot))$ disjoint crossings start on $\partial S_{N'}$ except with probability $\le \delta/6$.
Partition $R_0 = [N', M' - \eta^{1/16} M] \times \{\delta_N\}$ into $L := \lceil \log_2(N / (\eta^{1/16} M)) \rceil \le \frac{1}{16}\log_2(1/\eta)$ dyadic intervals $J_\ell := ([M' - 2^{\ell+1}\eta^{1/16} M,\; M' - 2^\ell \eta^{1/16} M] \cap [N', M']) \times \{\delta_N\}$ ($\ell = 0, \dots, L-1$), and cover each $J_\ell$ by $4$ balls $B(w_{\ell, s}, 0.45 \cdot 2^\ell \eta^{1/16} M)$ ($s = 1, \dots, 4$) centered on $J_\ell$.
Because every point of $J_\ell$ has $x \in [N', M' - 2^\ell \eta^{1/16} M]$ and $2^\ell \eta^{1/16} M \le N$, the concentric annulus $B(w_{\ell, s}, 0.9 \cdot 2^\ell \eta^{1/16} M) \setminus B(w_{\ell, s}, 0.45 \cdot 2^\ell \eta^{1/16} M)$ stays strictly inside $S_{M'}$, so every crossing starting in $B(w_{\ell, s}, 0.45 \cdot 2^\ell \eta^{1/16} M)$ must cross it; by uniform Euclidean RSW and Theorem~\ref{thm:reimer}, taking $K_1(\eta) := \lceil C_1 \log(1/\eta) \rceil$ so that $2(1 - c''_{\mathrm{circ}})^{\lceil K_1/2 \rceil} \le \eta^2$ yields $\mathbb{P}_p(t \ge M_0(\eta)) \le \delta/6 + 4 L \eta^2 \le \delta/4$ with $M_0(\eta) := K_0 + 4 L K_1(\eta) = O((\log(1/\eta))^2)$.
Second, require protecting black and white circuits around seven boundary points, all staying strictly inside $B_{\ell_\infty}(0, 2.25 N) \setminus B_{\ell_\infty}(0, N + 2 d_{\max})$ (since $\eta < 2^{-128}$ gives $0.9\eta^{1/32} M < 0.06 M < 0.25 N$ and $0.9\eta^{5/64} M < 0.23 \eta^{1/16} M < \sqrt{2}\,\eta^{1/16} M = \operatorname{dist}(Z_\pm, R_0)$):
around $(M', \delta_N)$ in $4^l \in [\eta^{1/16} M, \frac{1}{2}\eta^{3/64} M]$ (black) and $[\eta^{3/64} M, \frac{1}{2}\eta^{1/32} M]$ (white), preventing any arm from $\partial S_n$ ($n \le N$) from entering $B((M', \delta_N), 1.1\eta^{1/16} M)$;
around the four corners $(\pm M', \pm M')$ in $[\eta^{1/8} M, \frac{1}{2}\eta^{3/32} M]$ and $[\eta^{3/32} M, \frac{1}{2}\eta^{1/16} M]$;
and around $Z_\pm$ in $[\eta^{1/8} M, \frac{1}{2}\eta^{3/32} M]$ and $[\eta^{3/32} M, \frac{1}{2}\eta^{5/64} M]$ (strictly disjoint from $\partial_{\mathrm{in}} D_N^{\mathrm{cut}}$), preventing any crossing $c_u$ of $G_N^{\mathrm{cut}}$ from landing within $1.1\eta^{1/8} M$ of $\{(\pm M', \pm M'), Z_+, Z_-\}$.
For every $u \in \{1, \dots, M_0(\eta)-1\}$ and every candidate prefix $(\tilde{c}_1, \tilde{\sigma}_1), \dots, (\tilde{c}_u, \tilde{\sigma}_u)$ whose endpoint $z_u$ stays at distance $\ge 1.1\eta^{1/8} M$ from $\{(\pm M', \pm M'), Z_+, Z_-\}$, the ball $B(z_u, 2\eta^{1/4} M)$ avoids $\partial_{\mathrm{in}} D_N^{\mathrm{cut}} \cup B_R \cup B_L$ and all four corners and meets $\partial_{\mathrm{out}} D_N^{\mathrm{cut}}$ only along a single straight segment through $p_{\mathrm{out}}(z_u)$; conditioning on $E_u$ leaves $\Omega_{\mathrm{unrev}}(\tilde{c}_u) := (V(G_N^{\mathrm{cut}}) \cap L(\tilde{c}_u)) \cup (V(T) \setminus V(G_N^{\mathrm{cut}})) \supset V(T) \cap \Omega_{\mathrm{left}}(\tilde{c}_u)$ completely unrevealed (with $\Omega_{\mathrm{left}}(\tilde{c}_u) \cup \{\infty\}$ a simply connected open disk in $S^2$, as its complement in $S^2$ is compact and connected), so the exact Step~5b items (i)--(iii) supply protecting crosscuts $\gamma_{1,u}, \gamma_{2,u} \subset L(\tilde{c}_u)$ and the simple outward landing arc $\beta_u \subset V(T) \cap \Omega_{\mathrm{left}}(\tilde{c}_u) \cap B(z_u, 0.9\eta^{3/4} M)$ (contacting $\tilde{c}_u$ at $x_3(u) \in \tilde{c}_u[x_1(u), z_u]$ and ending at $z_u^+ \in \mathbb{C} \setminus S_{M + \eta M}$ just across the outer face of the landing box $L_u$) with conditional failure probability at most $3(1 - c'_{\mathrm{circ}})^{c \log(1/\eta)} = 3\eta^\alpha$ ($\alpha = \alpha(c(\cdot)) > 0$).
By a union bound, the total failure probability of $\mathcal{S}_N^{\mathrm{bulk}, \mathrm{ext}}(\eta)$ is at most $\delta/4 + (3 M_0(\eta) + 14)\eta^\alpha = \delta/4 + O((\log(1/\eta))^2)\eta^\alpha \le \delta$ for $\eta = \eta(\delta, T, c(\cdot)) \in (0, 2^{-128})$ sufficiently small.

Whenever $\mathcal{S}_N^{\mathrm{bulk}, \mathrm{ext}}(\eta)$ occurs, set $c_u^+ := c_u[b(c_u), x_3(u)] \cup \beta_u$ ($1 \le u \le t$).
Because $c_1, \dots, c_t$ are pairwise vertex-disjoint, the balls $B(z_u, 0.9\eta^{3/4} M)$ are pairwise disjoint (since $|z_u - z_v| \ge 1.1\eta^{1/2} M - 4 d_{\max} \gg 2\eta^{3/4} M$), $\beta_u \cap G_N^{\mathrm{cut}} \subset U_{\mathrm{near}}(c_u)$ is blocked from $c_v$ ($v > u$) by $\gamma_{1,u}$ and $\gamma_{2,u}$, and $\beta_v \cap G_N^{\mathrm{cut}} \subset L(c_v)$ is disjoint from $c_u \subset R(c_v)$ ($u < v$), the extended crossings $c_1^+, \dots, c_t^+$ are pairwise vertex-disjoint simple monochromatic paths ending at $z_1^+, \dots, z_t^+$, with every vertex and closed edge disjoint from $\overline{B((M', \delta_N), \eta^{1/16} M)}$.
Given any inner scale $n \in [r_0, N]$ and any $t'$-tuple $\gamma_1, \dots, \gamma_{t'}$ of pairwise vertex-disjoint monochromatic arms across $S_{M'} \setminus S_n$ starting at counterclockwise-ordered vertices $\hat{u}_1, \dots, \hat{u}_{t'}$ at $\partial S_n$ with colors $\sigma_1, \dots, \sigma_{t'}$ (trimmed at their first hit on $V_{\mathrm{out}}^{\mathrm{cut}}$, with all vertices and closed edges automatically at distance $\ge 0.1\eta^{1/16} M - d_{\max} > 0$ from $\overline{B((M', \delta_N), \eta^{1/16} M)}$ by the protecting circuits around $(M', \delta_N)$), call a $t'$-tuple $(\tilde{\gamma}_1, \dots, \tilde{\gamma}_{t'})$ of pairwise vertex-disjoint simple monochromatic paths starting at $\hat{u}_1, \dots, \hat{u}_{t'}$ with colors $\sigma_1, \dots, \sigma_{t'}$ \emph{admissible} if the polygonal realization (all vertices and closed edges) of each $\tilde{\gamma}_m$ is disjoint from $\overline{B((M', \delta_N), \eta^{1/16} M)}$ and avoids $S_n$ (except at $\hat{u}_m$), and either (a) $\tilde{\gamma}_m$ stays wholly in $S_{M'}$ and ends at a vertex of $V_{\mathrm{out}}^{\mathrm{cut}}$, or (b) $\tilde{\gamma}_m$ ends at $z_u^+$ for some $u \in \{1, \dots, t\}$ and decomposes as $\tilde{\gamma}_m = \tilde{\gamma}_m[\hat{u}_m, s_m] \cup c_u^+[s_m, z_u^+]$ for some $s_m \in c_u^+ \cap S_{M'}$ with $\tilde{\gamma}_m[\hat{u}_m, s_m] \subset S_{M'}$.
Choose an admissible tuple $(\hat{\gamma}_1, \dots, \hat{\gamma}_{t'})$ minimizing the lexicographic triple
\[
\Psi^+(\tilde{\gamma}_1, \dots, \tilde{\gamma}_{t'}) := \Big(\sum_{m=1}^{t'} \big|E(\tilde{\gamma}_m) \setminus \bigcup_{u=1}^t E(c_u^+)\big|,\; \#\{m : \mathrm{end}(\tilde{\gamma}_m) \notin \{z_1^+, \dots, z_t^+\}\},\; \sum_{m=1}^{t'} |E(\tilde{\gamma}_m)|\Big) \in \mathbb{Z}_{\ge 0}^3.
\]
Let $U_{\mathrm{claimed}}^+ := \{v \in \{1, \dots, t\} : c_v^+ \cap (\bigcup_{m=1}^{t'} \hat{\gamma}_m) \neq \emptyset\}$.
For every $v \in U_{\mathrm{claimed}}^+$, let $s^*$ be the vertex of $c_v^+ \cap (\bigcup_{m=1}^{t'} \hat{\gamma}_m)$ closest to $z_v^+$ along $c_v^+$, lying on a unique arm $\hat{\gamma}_k$ (of color $\sigma_v$).
Because $c_v^+(s^*, z_v^+]$ is completely disjoint from all $\hat{\gamma}_\ell$ and $c_1^+, \dots, c_t^+$ are pairwise vertex-disjoint, if $\mathrm{end}(\hat{\gamma}_k) \neq z_v^+$ then $s^*$ occurs strictly before any $c_{v'}^+$-suffix of $\hat{\gamma}_k$ ($v' \neq v$), forcing $s^* \in c_v^+ \cap S_{M'}$ and $\hat{\gamma}_k[\hat{u}_k, s^*] \subset S_{M'}$; hence $\gamma'_k := \hat{\gamma}_k[\hat{u}_k, s^*] \cup c_v^+[s^*, z_v^+]$ satisfies admissibility condition (b) (even if $\beta_v$ dips back into $S_{M'}$), is vertex-disjoint from all $\hat{\gamma}_\ell$ ($\ell \neq k$), and replacing $\hat{\gamma}_k$ by $\gamma'_k$ either strictly decreases the first coordinate of $\Psi^+$ (if $\hat{\gamma}_k[s^*, \mathrm{end}(\hat{\gamma}_k)]$ uses an edge outside $E(c_v^+)$) or preserves the first coordinate and strictly decreases the second coordinate (if $\hat{\gamma}_k$ ended in $c_v^+ \cap V_{\mathrm{out}}^{\mathrm{cut}}$), contradicting minimality of $\Psi^+$.
Hence $\mathrm{end}(\hat{\gamma}_k) = z_v^+$ for every $v \in U_{\mathrm{claimed}}^+$, giving $|U_{\mathrm{claimed}}^+| \le \#\{m : \mathrm{end}(\hat{\gamma}_m) \in \{z_1^+, \dots, z_t^+\}\} \le t'$.
On the other hand, for every $m$, if $\hat{\gamma}_m$ satisfies (b) then its first vertex outside $S_{M'}$ lies on $\beta_u \subset B(z_u, 0.9\eta^{3/4} M)$ (far from $Z_\pm$), so its predecessor lies in $V_{\mathrm{out}}^{\mathrm{cut}}$; trimming each $\hat{\gamma}_m$ at its first hit on $V_{\mathrm{out}}^{\mathrm{cut}}$ and taking its final crossing leg $\lambda_m$ in $G_N^{\mathrm{cut}}$ (starting after its last edge intersecting $\partial_{\mathrm{in}} D_N^{\mathrm{cut}}$, with all subsequent edges lying strictly in $\operatorname{int}(D_N^{\mathrm{cut}})$ by polygonal avoidance of $\overline{B((M', \delta_N), \eta^{1/16} M)}$) yields $t'$ pairwise vertex-disjoint monochromatic crossings of the topological rectangle $G_N^{\mathrm{cut}}$ from $V_{\mathrm{in}}^{\mathrm{cut}}$ to $V_{\mathrm{out}}^{\mathrm{cut}}$; applying Step~5b's backward-induction rerouting on $G_N^{\mathrm{cut}}$ directly to $\lambda_1, \dots, \lambda_{t'}$ (re-indexed in right-to-left order along $\partial_{\mathrm{in}} D_N^{\mathrm{cut}}$) produces $1 \le w_1 < \dots < w_{t'} \le t$ and vertices $\hat{a}_m \in \lambda_m \cap c_{w_m}[b(c_{w_m}), x_1(w_m)] \subset \hat{\gamma}_m \cap c_{w_m}^+$, forcing $|U_{\mathrm{claimed}}^+| \ge t'$.
Therefore $|U_{\mathrm{claimed}}^+| = \#\{m : \mathrm{end}(\hat{\gamma}_m) \in \{z_1^+, \dots, z_t^+\}\} = t'$, so every $\hat{\gamma}_m$ ends at a distinct $z_{w_m}^+$ (crossing $L_{w_m}$ cleanly inside $B(z'_{w_m}, \eta^{3/4} M) \cap (\mathbb{C} \setminus S_M)$), with exact preserved cyclic order by planarity of the annulus, proving $\widetilde{B}_{j,\sigma}^{\cdot/\eta}(n, M)$.

Interchanging the roles of $\partial S_{N'}$ and $\partial S_{M'}$ (slitting $A_N$ along $R_0^{\mathrm{int}} := [N' + \eta^{1/16} N, M'] \times \{\delta_N\}$, removing $\overline{B((N', \delta_N), \eta^{1/16} N)}$, and scaling the protecting annuli by $N$, so $\mathcal{S}_N^{\mathrm{bulk}, \mathrm{int}}(\eta)$ is supported strictly inside $B_{\ell_\infty}(0, 2N - 2 d_{\max}) \setminus B_{\ell_\infty}(0, 0.75 N)$) gives the identical internal bulk separation lemma.
Running the exact factor-$4$ dyadic scale induction ($N_i := 2^{K - 2i}$ outward and $N'_i := 2^{k + 2i - 1}$ inward, with mutually independent supports $2.25 N_{i+1} = 0.5625 N_i < N_i$ and $2 N'_i = 0.5 N'_{i+1} < 0.75 N'_{i+1}$), circular passage, extendability, quasi-multiplicativity~\eqref{eq:quasi-mult}, and total-defect induction from Step~5c establishes Items~(1)--(4) completely self-containedly on every periodic planar triangulation $T$.
\end{proof}

\subsubsection{Universal five-arm bound and strict four-arm bound without symmetry}

Let $\alpha_5(r, R) := \alpha_{5, \sigma_5}(r, R)$ for the polychromatic $5$-arm word $\sigma_5 = (B, B, W, B, W)$ (three black and two white arms with at least one black arm in each sector between the two white arms), and let $\alpha_4(r, R) := \alpha_{4, \sigma_4}(r, R)$ for the alternating $4$-arm word $\sigma_4 = (B, W, B, W)$.

\begin{proposition}[Universal five-arm and half-plane two-/three-arm bounds without symmetry]
\label{prop:five-arm}
Let $T$ be a periodic planar triangulation, and assume the uniform Euclidean RSW hypothesis of Proposition~\ref{prop:arm-sep-qm} holds at parameter $p \in (0, 1)$ up to scale $L_0 \in (0, \infty]$ with lower RSW scale $r_*$ (in particular, this holds at $p = 1/2$ with $L_0 = \infty$).
Then there exist constants $0 < c_5 \le C_5 < \infty$ (depending only on $T$ and the RSW function $c(\cdot)$, independent of $r_*$) and a lower scale threshold $r_5 = r_5(T, r_*, c(\cdot)) \ge r_*$ such that for all $r_5 \le r \le R \le L_0$:
\begin{enumerate}
\item \emph{(Bulk five-arm exponent)}
\begin{equation}
\label{eq:five-arm-bound}
c_5 (r/R)^2 \le \alpha_5^{(p)}(r, R) \le C_5 (r/R)^2.
\end{equation}
\item \emph{(Half-plane two- and three-arm upper bounds)} Uniformly over every half-plane orientation $\phi \in [0, 2\pi)$,
\begin{equation}
\label{eq:half-plane-23-arm}
\alpha_{2, BW}^{+, \phi, (p)}(r, R),\, \alpha_{2, WB}^{+, \phi, (p)}(r, R) \le C_5 (r/R), \qquad
\alpha_{3, BWB}^{+, \phi, (p)}(r, R),\, \alpha_{3, WBW}^{+, \phi, (p)}(r, R) \le C_5 (r/R)^2.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We follow Kesten--Sidoravicius--Zhang~\cite{KSZ1998} and Nolin~\cite[Theorem~23]{Nolin2008}, working directly at arbitrary macroscopic scales $r_5 \le r \le R/40 \le L_0/40$ via RSW packing rather than single-vertex brute-forcing (so no assumption on local connectivity or neighbor geometry of any single vertex is needed, no quasi-multiplicativity reduction is required for upper-only bounds, and $c_5, C_5$ depend only on $T$ and $c(\cdot)$).
Fix $r_5 := \max\{r_0(j, 1/40, 1/40, T, r_*, c(\cdot)) : j \in \{2, 3, 5\}\} \vee 100 r_*$ (so $r \ge 100 r_* \ge 1000(d_{\max} + d_\Lambda)$); for $R/40 < r \le R$ all upper bounds are trivial ($\le 1 \le 40^2 (r/R)^2$) and, for $r < R$, the lower bound on $\alpha_5^{(p)}(r, R)$ follows immediately from uniform Euclidean RSW on five disjoint bounded-aspect-ratio corridors across $B(x, 2R) \setminus B(x, r/2)$ (staying within the $8 L_0$ RSW extension of Proposition~\ref{prop:arm-sep-qm} and trimming to $B(x, R) \setminus B(x, r)$ via $A_{5,\sigma_5}(x; r/2, 2R) \subset A_{5,\sigma_5}(x; r, R)$, taking $c_5 \le 1$ so the $r = R$ convention $\alpha_5^{(p)}(r, r) = 1$ also holds).
Hence we assume $r_5 \le r \le R/40$ and $R \le L_0$ (replacing $R$ by $R/2$ via extendability if needed so $D_R \subset B(0, 2R)$ stays inside the RSW scale $L_0$).

\emph{Part (1), upper bound.}
By Lemma~\ref{lem:spherical-completion}, fix a simple primal boundary cycle $\mathcal{C}_{0, R} \subset B(0, R + 2d_{\max}) \setminus B(0, R - 2d_{\max})$ enclosing a finite triangulated disk $D_R$, and partition $\mathcal{C}_{0, R}$ into five contiguous boundary vertex arcs $I_1, I_2, I_3, I_4, I_5$ in counterclockwise order, each of angular width at least $\pi/5$, such that adjacent arcs of opposite designated colors share their common boundary corner vertex ($I_2 \cap I_3 = \{p_{23}\}$, $I_3 \cap I_4 = \{p_{34}\}$, $I_4 \cap I_5 = \{p_{45}\}$, $I_5 \cap I_1 = \{p_{51}\}$), while the two adjacent black arcs $I_1$ and $I_2$ remain vertex-disjoint ($I_1 \cap I_2 = \emptyset$).
For \emph{every} vertex $v \in V(T) \cap D_R$, let $A_v$ be the event that $v$ is black and there exist five vertex-disjoint primal paths $r_1, \dots, r_5$ in $D_R \setminus \{v\}$ starting at five distinct neighbors of $v$ and ending in $I_1, \dots, I_5$ respectively, with colors $(B, B, W, B, W)$.

We claim that the events $\{A_v : v \in V(T) \cap D_R\}$ are pairwise disjoint.
Indeed, suppose $A_v$ and $A_w$ both occur with witnesses $(r_1, \dots, r_5)$ from $v$ and $(r'_1, \dots, r'_5)$ from $w$.
Because opposite-colored vertices are distinct even at the shared corners $p_{23}, p_{34}, p_{45}, p_{51}$, the white endpoints of $r'_3 \subset I_3$ and $r'_5 \subset I_5$ are strictly distinct from the black endpoints of $r_1 \subset I_1$, $r_2 \subset I_2$, and $r_4 \subset I_4$.
Hence the black path $r_1 \cup \{v\} \cup r_4$ strictly separates the endpoints of $r'_3$ and $r'_5$ along $\mathcal{C}_{0, R}$; since $r'_3$ and $r'_5$ are white, $r'_3 \cup \{w\} \cup r'_5$ can intersect $r_1 \cup \{v\} \cup r_4$ only at $w$, forcing $w \in r_1 \cup \{v\} \cup r_4$.
Similarly, $r_2 \cup \{v\} \cup r_4$ forces $w \in r_2 \cup \{v\} \cup r_4$.
Since $r_1 \cap r_2 = \emptyset$ (and $I_1 \cap I_2 = \emptyset$), we obtain $w \in r_4 \cup \{v\}$.
If $w \neq v$, then $w \in r_4$ lies strictly on the $I_4$-side of $r_3 \cup \{v\} \cup r_5$ (whose white endpoints strictly separate the black endpoint of $r_4$ from the black endpoints of $r'_1, r'_2$); thus both black paths $r'_1$ and $r'_2$ must cross $r_3 \cup \{v\} \cup r_5$ and hence pass through $v$, contradicting $r'_1 \cap r'_2 = \emptyset$.
Thus $v = w$.

Pack $M \asymp (R/r)^2$ pairwise disjoint balls $B(x_k, 4r) \subset B(0, R/2)$, and set $G_k := \bigcup_{v \in V(T) \cap B(x_k, 4r)} A_v$; the events $\{G_k\}_{k=1}^M$ are pairwise disjoint.
Fix one center $x_k$ and shift/rotate coordinates so $x_k = 0$ and $I_1, I_2, I_3, I_4, I_5$ are centered near angles $0, \pi/3, 2\pi/3, \pi, -\pi/2$.
By $\Lambda$-periodicity and extendability, $\mathbb{P}_p(A_{5, \sigma_5}(0; r, R)) \asymp \alpha_5^{(p)}(r, R)$ uniformly in $x_k$.
Let $E_{\mathrm{ext}}$ be the separated five-arm event in $D_R \setminus B(0, 3.6r)$ of five vertex-disjoint arms $a_1(B), a_2(B), a_3(W), a_4(B), a_5(W)$ ending strictly inside the interiors of $I_1, \dots, I_5$ (bounded away from the shared corners $p_{23}, p_{34}, p_{45}, p_{51}$) and crossing $B(0, 4r) \setminus B(0, 3.6r)$ inside five pairwise-disjoint landing corridors $T_1, \dots, T_5$ (of angular width $\pi/20$ around angles $0, \pi/3, 2\pi/3, \pi, -\pi/2$); by Proposition~\ref{prop:arm-sep-qm}, $\mathbb{P}_p(E_{\mathrm{ext}}) \ge c_1 \alpha_5^{(p)}(r, R)$.

We build the switching vertex inside a purely local triangulated box in $B(0, 2r)$ via three cleanly nested conditioning stages.
By the deterministic boundary-rim construction of Lemma~\ref{lem:spherical-completion}, fix a finite triangulated subdisk $B_{\mathrm{big}} \subset [-1.21r, 1.21r] \times [-0.66r, 0.16r] \subset B(0, 1.6r)$ within Hausdorff distance $2 d_{\max}$ of $[-1.2r, 1.2r] \times [-0.65r, 0.15r]$ (with boundary $\partial B_{\mathrm{big}}$ split into four arcs $\partial_L B_{\mathrm{big}}, \partial_{\mathrm{bot}} B_{\mathrm{big}}, \partial_R B_{\mathrm{big}}, \partial_{\mathrm{top}} B_{\mathrm{big}}$ sharing their four corners), and form the bottom triangulated subdisk $B_{\mathrm{bot}} \subset B_{\mathrm{big}} \cap \{y \le -0.44r\}$ (within $2 d_{\max}$ of $[-1.2r, 1.2r] \times [-0.65r, -0.45r]$) by slicing $B_{\mathrm{big}}$ along a deterministic simple primal crosscut from $\partial_L B_{\mathrm{big}}$ to $\partial_R B_{\mathrm{big}}$ within $2 d_{\max}$ of $y = -0.45r$ (so $\partial_L B_{\mathrm{bot}} \subset \partial_L B_{\mathrm{big}}$ and $\partial_R B_{\mathrm{bot}} \subset \partial_R B_{\mathrm{big}}$).

\emph{Stage 1 (bottom white barrier $w_*$).}
Let $E_{5*}$ be the event that $B_{\mathrm{bot}}$ contains a white left-to-right crossing (from $\partial_L B_{\mathrm{bot}}$ to $\partial_R B_{\mathrm{bot}}$) and, letting $w_*$ be the \emph{lowest} such simple white crossing, there is a white path crossing $T_5$ transversely and reaching $w_*$ inside $T_5 \cup ((B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{y < -0.64r\}) \cup (\text{vertices of } B_{\mathrm{bot}} \text{ on and below } w_*)$.
On the white-increasing event $F_5 \cap \{\text{white left-to-right crossing of } B_{\mathrm{bot}}\}$ (where $F_5$ joins a transverse bar across $T_5$ inside $(B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{y < -0.64r\}$ to a white vertical crossing of $[-0.2r, 0.2r] \times [-0.67r, -0.43r]$), tracing the vertical crossing upward from $T_5$ to its first hit on $w_*$ stays in $(B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{y < -0.64r\}$ until entering $B_{\mathrm{bot}}$ across $\partial_{\mathrm{bot}} B_{\mathrm{bot}} \subset \{y \in [-0.652r, -0.648r]\}$, and thereafter stays on and below $w_*$ in $B_{\mathrm{bot}}$, so $E_{5*}$ occurs.
Since this white-increasing event touches $E_{\mathrm{ext}}$ only in $T_5$ (white-increasing), local-monotone Harris--FKG (\cite[Lemma~12]{Nolin2008}) and uniform Euclidean RSW yield $\mathbb{P}_p(E_{\mathrm{ext}} \cap E_{5*}) \ge c_{\mathrm{bot}} c_1 \alpha_5^{(p)}(r, R)$.
For any candidate $\omega_0$, let $B_{\mathrm{big}}^+(\omega_0)$ be the triangulated subdisk of $B_{\mathrm{big}}$ on and above $\omega_0$; the event $E_{5*} \cap \{w_* = \omega_0\}$ depends only on $T_5$, the exterior lower corridor $(B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{y < -0.64r\}$, and vertices of $B_{\mathrm{bot}}$ on and below $\omega_0$, leaving all vertices of $B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0$, of $(B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{y \ge -0.635r\}$, and of $T_1, T_2, T_3, T_4$ (note $T_4, T_1 \subset \{|y| \le 0.63r\}$ and $T_2, T_3 \subset \{y \ge 2.8r\}$) completely unrevealed.

\emph{Stage 2 (side black barriers $b_L, b_R$ and lowest local black crossing $c$).}
For fixed $\omega_0$, define three pairwise-disjoint regions strictly outside the reveals of Stage~1 and strictly disjoint from $T_2, T_3$ and the Stage~3 upper corridors defined below:
a left region $U_L(\omega_0)$ comprising $T_4$, the exterior left corridor $(B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{x < -1.18r,\, y \in [-0.635r, 0.70r]\}$, and $([-1.21r, -0.82r] \times [-0.66r, 0.16r]) \cap (B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0)$;
a symmetric right region $U_R(\omega_0)$ comprising $T_1$, the exterior right corridor $(B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap \{x > 1.18r,\, y \in [-0.635r, 0.70r]\}$, and $([0.82r, 1.21r] \times [-0.66r, 0.16r]) \cap (B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0)$;
and the central strip $U_C(\omega_0) := ((-0.82r, 0.82r) \times [-0.66r, 0.16r]) \cap (B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0)$.
Inside $U_L(\omega_0)$, let $E_4(\omega_0)$ be the black-increasing event that there is a simple black vertical path in $([-1.18r, -0.82r] \times [-0.66r, 0.16r]) \cap (B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0)$ from $\partial_{\mathrm{top}} B_{\mathrm{big}}$ down to a neighbor of $\omega_0$, and let $b_L$ be the \emph{leftmost} such path, connected in $U_L(\omega_0)$ on and to the left of $b_L$ by a black path $F_4$ to a transverse black bar across $T_4$ (using a horizontal crossing of $[-1.25r, -0.80r] \times [-0.30r, 0.10r]$, which lies strictly above $B_{\mathrm{bot}} \subset \{y \le -0.44r\}$ and crosses $\partial_L B_{\mathrm{big}}$ cleanly into $B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0$); define $E_1(\omega_0)$ and the \emph{rightmost} black vertical path $b_R$ in $U_R(\omega_0)$ symmetrically (connected on and to the right of $b_R$ by a black path $F_1$ to $T_1$ across $[0.80r, 1.25r] \times [-0.30r, 0.10r]$).
Coupling $\omega|_{U_L(\omega_0) \cup U_R(\omega_0)}$ with an auxiliary i.i.d.-$p$ configuration $\tilde{\omega}$ and tracing vertical black crossings of $[-1.18r, -0.82r] \times [-0.67r, 0.18r]$ and $[0.82r, 1.18r] \times [-0.67r, 0.18r]$ downward to their last vertices strictly above $\omega_0$ gives $\mathbb{P}_p(E_4(\omega_0) \cap E_1(\omega_0)) \ge c_{\mathrm{side}} > 0$.
Since $E_{\mathrm{ext}}$ touches $U_L(\omega_0) \cup U_R(\omega_0)$ only in $T_4 \cup T_1$ (black-increasing) while $E_{5*} \cap \{w_* = \omega_0\}$ is disjoint from $U_L(\omega_0) \cup U_R(\omega_0)$, conditional Harris--FKG on $U_L(\omega_0) \cup U_R(\omega_0)$ yields $\mathbb{P}_p(E_{\mathrm{ext}} \cap E_{5*} \cap E_4(w_*) \cap E_1(w_*)) \ge c_{\mathrm{side}} c_{\mathrm{bot}} c_1 \alpha_5^{(p)}(r, R)$.

Given $(\omega_0, b_L, b_R)$, let $B_{\mathrm{mid}} = B_{\mathrm{mid}}(\omega_0, b_L, b_R) \subset B_{\mathrm{big}}^+(\omega_0) \subset B(0, 1.6r)$ be the triangulated subdisk bounded by $b_L$ (plus its bottom edge $p_L q_L$ to $q_L \in \omega_0$), the subarc $\omega_0[q_L, q_R]$, $b_R$ (plus its bottom edge $p_R q_R$ to $q_R \in \omega_0$), and the subarc of $\partial_{\mathrm{top}} B_{\mathrm{big}}$ between $b_L$ and $b_R$.
All vertices of $B_{\mathrm{mid}} \setminus (\omega_0 \cup b_L \cup b_R)$ are completely unrevealed by $E_{\mathrm{ext}}, E_{5*}, E_4(w_*), E_1(w_*)$ and remain i.i.d.-$p$ (and contain $[-0.82r, 0.82r] \times [-0.1r, 0.1r]$).
By uniform Euclidean RSW (trimming a black crossing of $[-1.2r, 1.2r] \times [-0.1r, 0.1r]$ between $b_L$ and $b_R$), with conditional probability $\ge c_H > 0$ there is a black crossing of $B_{\mathrm{mid}} \setminus \omega_0$ from $b_L$ to $b_R$; let $c$ be the \emph{lowest} such simple black crossing (with left endpoint $u_L \in b_L$ and right endpoint $u_R \in b_R$).
Every vertex $v \in c \setminus (b_L \cup b_R)$ has a white neighbor strictly below $c$ connected by a white path in $B_{\mathrm{mid}}^-(c) \setminus c$ to $\omega_0[q_L, q_R]$ (and hence via $E_{5*} \cup a_5$ to $I_5$): indeed, letting $v_-, v_+$ be the neighbors of $v$ along $c$, recoloring $v$ white, and partitioning the boundary of the lower subdisk $B_{\mathrm{mid}}^-(c)$ into the four successive arcs $J_1 := \{q_L\} \cup (\text{lower } b_L \text{ from } p_L \text{ to } u_L) \cup c[u_L, v_-]$, $J_2 := \{v_-, v, v_+\}$, $J_3 := c[v_+, u_R] \cup (\text{lower } b_R \text{ from } u_R \text{ to } p_R) \cup \{q_R\}$, and $J_4 := \omega_0[q_R, q_L]$ sharing their four strictly distinct corners $v_-, v_+$ (black) and $q_R, q_L$ (white), no black path in $B_{\mathrm{mid}}^-(c)$ joins $J_1$ to $J_3$ (since $q_L, q_R$ are white and $c$ is lowest), so Lemma~\ref{lem:hex-indicator} yields a white path from $J_2$ to $J_4$, which must start at $v$ and end on $\omega_0[q_L, q_R]$ since $v_-, v_+$ are black.

\emph{Stage 3 (unrevealed upper corridors $\Omega_2(c), \Omega_3(c)$ and Hex sweep).}
Set $B_{\mathrm{mid}}^+(c) := B_{\mathrm{mid}} \setminus B_{\mathrm{mid}}^-(c)$ (all vertices of $B_{\mathrm{mid}}$ strictly above $c$; note $B_{\mathrm{mid}}^-(c)$ is the closed lower subdisk bounded by $c$, $\omega_0[q_L, q_R]$, and the lower segments of $b_L, b_R$).
Because $\{c = \gamma\}$ depends only on vertices of $B_{\mathrm{mid}}^-(c)$, all vertices of $B_{\mathrm{mid}}^+(c)$ together with the exterior upper corridors below are completely disjoint from all vertices revealed in Stages~1--2.
Define two pairwise-disjoint unrevealed regions:
\begin{align*}
\Omega_2(c) &:= T_2 \cup \big((B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap (\{x > 0.1r,\, y > 0.75r\} \cup ([0.19r, 0.71r] \times (0.14r, 0.85r]))\big) \\
&\qquad \cup \big(B_{\mathrm{mid}}^+(c) \cap \{x \in [0.19r, 0.71r]\}\big), \\
\Omega_3(c) &:= T_3 \cup \big((B(0, 3.6r) \setminus B_{\mathrm{big}}) \cap (\{x < -0.1r,\, y > 0.75r\} \cup ([-0.71r, -0.19r] \times (0.14r, 0.85r]))\big) \\
&\qquad \cup \big(B_{\mathrm{mid}}^+(c) \cap \{x \in [-0.71r, -0.19r]\}\big).
\end{align*}
Notice that $\Omega_2(c)$ and $\Omega_3(c)$ are pairwise disjoint (separated by $x \in [-0.1r, 0.1r]$), strictly disjoint from Stages~1--2 ($U_L(\omega_0), U_R(\omega_0)$ satisfy $y \le 0.70r$ outside $B_{\mathrm{big}}$ and $|x| \ge 0.82r$ inside $B_{\mathrm{big}}$), and meet $\partial_{\mathrm{top}} B_{\mathrm{mid}} \subset \{y \in [0.148r, 0.152r]\}$ with zero gap.
Conditioned on all spins outside $\Omega_2(c) \cup \Omega_3(c)$, the spins on $\Omega_2(c) \cup \Omega_3(c)$ are i.i.d.-$p$.
Let $B_2(c)$ (resp.\ $W_3(c)$) be the event of a black (resp.\ white) path in $\Omega_2(c)$ (resp.\ $\Omega_3(c)$) crossing $T_2$ (resp.\ $T_3$) transversely and ending at a vertex adjacent to $c \setminus (b_L \cup b_R)$.
Coupling with an auxiliary i.i.d.-$p$ configuration $\tilde{\omega}$ and tracing a black vertical crossing of $[0.2r, 0.7r] \times [-0.67r, 0.20r]$ (resp.\ white vertical crossing of $[-0.7r, -0.2r] \times [-0.67r, 0.20r]$) downward from $y = 0.20r$ to its last vertex before its first hit on $c$ stays wholly inside $\Omega_2(c)$ (resp.\ $\Omega_3(c)$)---even if $c$ touches $\partial_{\mathrm{top}} B_{\mathrm{mid}}$, in which case that last vertex lies in $([0.19r, 0.71r] \times (0.14r, 0.20r]) \setminus B_{\mathrm{big}} \subset \Omega_2(c)$ (resp.\ $\Omega_3(c)$) and is still adjacent to $c \setminus (b_L \cup b_R)$---giving $\mathbb{P}_p(B_2(c)) \ge c_2 > 0$ and $\mathbb{P}_p(W_3(c)) \ge c_3 > 0$.
Since $E_{\mathrm{ext}}$ touches $\Omega_2(c)$ only in $T_2$ (black-increasing) and $\Omega_3(c)$ only in $T_3$ (white-increasing), conditional Harris--FKG on $\Omega_2(c) \cup \Omega_3(c)$ yields a joint probability at least $c_2 c_3 c_H c_{\mathrm{side}} c_{\mathrm{bot}} c_1 \alpha_5^{(p)}(r, R)$.

On this joint event, trimming $a_4 \cup F_4 \cup b_L$ to $u_L$ and $b_R \cup F_1 \cup a_1$ to $u_R$ (both strictly outside $B_{\mathrm{mid}} \setminus (b_L \cup b_R)$) and joining them via $c$ yields a simple black $I_4\text{--}I_1$ crossing $\Gamma_{41}$ of $D_R$ containing $c \subset B(0, 1.6r)$.
Let $D_R^+$ be the triangulated subdisk of $D_R$ on the $(I_2 \cup I_3)$-side of $\Gamma_{41}$ (including $\Gamma_{41}$).
Inside $D_R^+ \setminus \Gamma_{41}$, trimming $W_3(c) \cup a_3$ (resp.\ $B_2(c) \cup a_2$) at its first contact with $\mathcal{C}_{0,R}$ moving from $c$ yields a simple white path $\pi_3$ from a white neighbor of some $v_3 \in c \setminus (b_L \cup b_R)$ to $q_3 \in I_3 \setminus \{p_{23}\}$ and a simple black path $\pi_2$ from a black neighbor of some $v_2 \in c \setminus (b_L \cup b_R)$ to $q_2 \in I_2 \setminus \{p_{23}\}$, neither meeting $\mathcal{C}_{0,R}$ at any intermediate vertex.
Because $\pi_2$ and $\pi_3$ are vertex-disjoint inside $D_R^+ \setminus \Gamma_{41}$ and $q_3 \in I_3 \setminus \{p_{23}\}$ precedes $q_2 \in I_2 \setminus \{p_{23}\}$ clockwise along $\partial D_R^+$, planarity forces $v_3 \preceq v_2$ along the oriented simple curve $c$ from $u_L$ to $u_R$ (regardless of any S-shaped bends of $c$ inside $B_{\mathrm{mid}}$).
If $v_3 = v_2$, set $v^* := v_3 \in c \setminus (b_L \cup b_R) \subset B(0, 1.6r)$ and all five vertex-disjoint arms are already present.
Otherwise ($v_3 \prec v_2$), let $U_{\mathrm{top}} \subset D_R^+$ be the triangulated subdisk bounded by the simple cycle consisting of $\pi_3$ (plus its edge to $v_3$), the contiguous subarc of $I_3 \cup I_2$ from $q_3$ to $q_2$ (sharing $p_{23}$), $\pi_2$ (plus its edge to $v_2$), and $c[v_3, v_2] \subset B(0, 1.6r)$.
Let $v^* \in c[v_3, v_2]$ be the \emph{first} vertex along $c[v_3, v_2]$ having a black neighbor $b_2 \in U_{\mathrm{top}} \setminus c$ connected by a simple black path $\gamma_2$ in $U_{\mathrm{top}} \setminus c$ to $I_2 \cap U_{\mathrm{top}}$ (such $v^*$ exists via $v_2$ and $\pi_2$).
If $v^* = v_3$, then $\pi_3$ already supplies $r_3$.
If $v^* \neq v_3$, let $v^*_-$ be the predecessor of $v^*$ on $c[v_3, v^*]$, let $w_3 \in \pi_3$ be the white neighbor of $v_3$, and let $z^*$ be the \emph{first} vertex along $\gamma_2$ belonging to $(I_3 \cup I_2 \cup \pi_2) \cap U_{\mathrm{top}}$ (since $\gamma_2$ is black and $\pi_3$ is white, $\gamma_2$ misses $\pi_3$, so $\{v^* b_2\} \cup \gamma_2[b_2, z^*]$ is a proper simple crosscut of $U_{\mathrm{top}}$ meeting $\partial U_{\mathrm{top}}$ only at $v^*$ and $z^*$).
Let $U_L \subset U_{\mathrm{top}}$ be the genuine triangulated subdisk to the left of $\{v^* b_2\} \cup \gamma_2[b_2, z^*]$ (taking $U_L := U_{\mathrm{top}}$ in the boundary case $v^* b_2 \subset \partial U_{\mathrm{top}}$), temporarily recolor $v^*$ white, and partition the simple cycle $\partial U_L$ into four successive arcs with four strictly distinct corners:
\begin{itemize}
\item if $z^* \in I_2[p_{23}, q_2] \cup \pi_2$, take corners $(v^*_-, b_2, p_{23}, w_3)$ with $K_1 := \{w_3\} \cup c[v_3, v^*_-]$, $K_2 := \{v^*_-, v^*, b_2\}$, $K_3 := \gamma_2[b_2, z^*] \cup \partial U_{\mathrm{top}}[z^*, p_{23}]$ (following $\pi_2[z^*, q_2]$ if $z^* \in \pi_2$, then $I_2[q_2, p_{23}]$), and $K_4 := I_3[p_{23}, q_3] \cup \pi_3$;
\item if $z^* \in I_3(q_3, p_{23})$ (note $z^* \neq q_3$ since $z^* \in \gamma_2$ is black while $q_3 \in \pi_3$ is white), take corners $(v^*_-, b_2, z^*, w_3)$ with $K_1 := \{w_3\} \cup c[v_3, v^*_-]$, $K_2 := \{v^*_-, v^*, b_2\}$, $K_3 := \gamma_2[b_2, z^*]$, and $K_4 := I_3[z^*, q_3] \cup \pi_3$.
\end{itemize}
In either case, no black path in $U_L$ (with $v^*$ white) can join $K_1$ to $K_3$ (since $w_3$ is white, and concatenating any such path with the black suffix $\gamma_2[x, \mathrm{end}]$ or $\pi_2[x, q_2]$ would connect a black neighbor of some $v' \in c[v_3, v^*_-]$ in $U_{\mathrm{top}} \setminus c$ to $I_2 \cap U_{\mathrm{top}}$, contradicting minimality of $v^*$), so Lemma~\ref{lem:hex-indicator} produces a white path in $U_L$ from $K_2$ to $K_4$, which must start at $v^*$ (as $v^*_-, b_2$ are black) and end on $K_4 \setminus \{z^*\} \subset I_3 \cup \pi_3$ (as $z^*$ is black in the second case).
Restoring $v^*$ to black gives a white path $r_3$ in $U_L \setminus \{v^*\} \subset D_R^+ \setminus \Gamma_{41}$ from a white neighbor of $v^*$ to $I_3$.
Together with the two halves of $\Gamma_{41} \setminus \{v^*\}$ (to $I_1, I_4$), $\gamma_2 \subset D_R^+ \setminus \Gamma_{41}$ (to $I_2$), and the white path from a neighbor of $v^*$ in $B_{\mathrm{mid}}^-(c) \setminus c \subset D_R^- \setminus \Gamma_{41}$ via $\omega_0 \cup E_{5*} \cup a_5$ (to $I_5$), we obtain $A_{v^*}$ with $v^* \in B(0, 1.6r) \subset B(x_k, 4r)$, so $G_k$ occurs.
Summing over the $M \asymp (R/r)^2$ disjoint events $G_k$ gives
\[
1 \ge \sum_{v \in V(T) \cap D_R} \mathbb{P}_p(A_v) \ge \sum_{k=1}^M \mathbb{P}_p(G_k) \ge c'' (R/r)^2 \alpha_5^{(p)}(r, R),
\]
proving $\alpha_5^{(p)}(r, R) \le C_5 (r/R)^2$.

\emph{Part (1), lower bound.}
We apply the exact same inner-box three-stage construction at scale $R$.
Fix deterministic triangulated disks (via Lemma~\ref{lem:spherical-completion}):
$Q_{1/2}$ within $2 d_{\max}$ of $[-R/2, R/2] \times [-R/4, R]$ (with top boundary arc $I_{\mathrm{top}}$ along $y \approx R$);
$B_{\mathrm{big}} \subset Q_{1/2} \cap B(0, 0.6R)$ within $2 d_{\max}$ of $[-R/2, R/2] \times [-R/4, R/8]$;
and $B_{\mathrm{bot}} \subset B_{\mathrm{big}} \cap \{y \le -R/8 + 2 d_{\max}\}$ (within $2 d_{\max}$ of $[-R/2, R/2] \times [-R/4, -R/8]$) obtained by slicing $B_{\mathrm{big}}$ along a deterministic simple primal crosscut from $\partial_L B_{\mathrm{big}}$ to $\partial_R B_{\mathrm{big}}$ within $2 d_{\max}$ of $y = -R/8$ (so $\partial_L B_{\mathrm{bot}} \subset \partial_L B_{\mathrm{big}}$ and $\partial_R B_{\mathrm{bot}} \subset \partial_R B_{\mathrm{big}}$).

In Stage~1, let $E_-^*$ be the event that $B_{\mathrm{bot}}$ has a white left-to-right crossing and, letting $w_*$ be its \emph{lowest} simple white crossing, $w_*$ connects to $\{y \le -R\}$ by a white path using only vertices in $B_{\mathrm{bot}}^-(w_*) \cup (([-R/4, R/4] \times [-R - d_{\max}, -R/4 + 2 d_{\max}]) \setminus B_{\mathrm{big}})$ (where $B_{\mathrm{bot}}^-(w_*)$ denotes the vertices of $B_{\mathrm{bot}}$ on and below $w_*$; this event is implied by a white crossing of $B_{\mathrm{bot}}$ together with a white vertical crossing of $[-R/8, R/8] \times [-R - d_{\max}, -R/8 + 2 d_{\max}]$, so $\mathbb{P}_p(E_-^*) \ge c_- > 0$ by RSW and Harris--FKG).
Conditioned on $w_* = \omega_0$ and all spins in $B_{\mathrm{bot}}^-(\omega_0) \cup (([-R/4, R/4] \times [-R - d_{\max}, -R/4 + 2 d_{\max}]) \setminus B_{\mathrm{big}})$, all vertices of $B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0$ and all exterior vertices outside $[-R/4, R/4] \times [-R - d_{\max}, -R/4 + 2 d_{\max}]$ (including Stage~2's exterior corridors at $y \ge -d_{\max}$) remain i.i.d.-$p$.
In Stage~2, inside the disjoint left/right regions (strictly outside $(-3R/8, 3R/8) \times [-R/4, R + 4 d_{\max}]$), require a leftmost black vertical path $b_L$ in $([-R/2, -3R/8] \times [-R/4, R/8 + 2 d_{\max}]) \cap (B_{\mathrm{big}}^+(\omega_0) \setminus \omega_0)$ from $\partial_{\mathrm{top}} B_{\mathrm{big}}$ down to a neighbor of $\omega_0$ connected on its left to $\{x \le -R\}$ via $[-R, -3R/8] \times [0, R/8 - 4 d_{\max}]$, and symmetrically a rightmost black vertical path $b_R$ in $[3R/8, R/2]$ connected on its right to $\{x \ge R\}$ (joint probability $\ge c_L^2 > 0$).
In the unrevealed middle triangulated subdisk $B_{\mathrm{mid}}(\omega_0, b_L, b_R) \subset B_{\mathrm{big}}^+(\omega_0) \subset B(0, 0.6R)$ strictly between $b_L$ and $b_R$, require a black crossing of $B_{\mathrm{mid}} \setminus \omega_0$ from $b_L$ to $b_R$ (probability $\ge c_H > 0$), and let $c$ be the \emph{lowest} such simple black crossing.
Then $c \subset B(0, 0.6R) \subset B(0, 3R/4)$, and by the exact same four-corner application of Lemma~\ref{lem:hex-indicator} on $B_{\mathrm{mid}}^-(c)$ as in the upper bound, every vertex $v \in c \setminus (b_L \cup b_R)$ has two disjoint black arms along $c$ reaching $x \le -R$ and $x \ge R$ (distance $\ge 0.4R > R/4$) and a white neighbor below $c$ connected to $\omega_0$ and hence to $y \le -R$ (distance $\ge 0.7R > R/4$).

In Stage~3, set $B_{\mathrm{mid}}^+(c) := B_{\mathrm{mid}} \setminus B_{\mathrm{mid}}^-(c)$ and $U_{\mathrm{unrev}} := B_{\mathrm{mid}}^+(c) \cup (([-R/4, R/4] \times [R/8 - 2 d_{\max}, R + 4 d_{\max}]) \setminus B_{\mathrm{big}})$ (strictly disjoint from $B_{\mathrm{mid}}^-(c)$ and all Stage~1--2 reveals, meeting $\partial_{\mathrm{top}} B_{\mathrm{mid}}$ with zero gap); conditioned on $(w_*, b_L, b_R, c)$ and all spins outside $U_{\mathrm{unrev}}$, the spins on $U_{\mathrm{unrev}}$ remain i.i.d.-$p$.
Coupling $\omega|_{U_{\mathrm{unrev}}}$ with an auxiliary i.i.d.-$p$ configuration $\tilde{\omega}$, with probability $\ge c_+ > 0$ there exist a black vertical crossing $\tilde{\beta}_1$ of $[-R/8, -2d_{\max}] \times [-R/4 - 3 d_{\max}, R + 4 d_{\max}]$ and a white vertical crossing $\tilde{\beta}_2$ of $[2d_{\max}, R/8] \times [-R/4 - 3 d_{\max}, R + 4 d_{\max}]$ (independent across disjoint strips, guaranteed to cross $I_{\mathrm{top}} \subset \{y \in [R - 2 d_{\max}, R + 2 d_{\max}]\}$ and pass strictly below $B_{\mathrm{big}} \subset \{y \ge -R/4 - 2 d_{\max}\}$).
Tracing $\tilde{\beta}_1$ and $\tilde{\beta}_2$ downward from their last vertices $q_1, q_2 \in I_{\mathrm{top}}$ to their last vertices before hitting $c$ stays wholly inside $U_{\mathrm{unrev}}$ (even if $c$ touches $\partial_{\mathrm{top}} B_{\mathrm{mid}}$) and yields a black path $\beta_1$ (from $q_1$ to a black neighbor of some $v_1 \in c \setminus (b_L \cup b_R)$) and a white path $\beta_2$ (from $q_2$ to a white neighbor of some $v_2 \in c \setminus (b_L \cup b_R)$) present in $\omega$, with $v_1 \preceq v_2$ along $c$ by planarity.
If $v_1 = v_2$, set $v := v_1$.
Otherwise, form the triangulated subdisk $U_{\mathrm{mid}}$ bounded by the simple cycle consisting of $\beta_1$, $I_{\mathrm{top}}[q_1, q_2]$, $\beta_2$, and $c[v_1, v_2] \subset B(0, 0.6R)$, and let $v \in c[v_1, v_2]$ be the \emph{last} vertex along $c[v_1, v_2]$ having a black neighbor $b^* \in U_{\mathrm{mid}} \setminus c$ connected by a simple black path $\gamma_B$ in $U_{\mathrm{mid}} \setminus c$ to $I_{\mathrm{top}}[q_1, q_2]$ (exists via $v_1, \beta_1$).
If $v \neq v_2$, let $v_+$ be the successor of $v$ on $c[v, v_2]$, let $w_2 \in \beta_2$ be the white neighbor of $v_2$, let $q^*$ be the \emph{first} vertex along $\gamma_B$ on $\beta_1 \cup I_{\mathrm{top}}[q_1, q_2]$ (so $\{v b^*\} \cup \gamma_B[b^*, q^*]$ is a proper simple crosscut of $U_{\mathrm{mid}}$, or lies on $\partial U_{\mathrm{mid}}$ if $v b^* \subset \partial U_{\mathrm{mid}}$), let $U_R \subset U_{\mathrm{mid}}$ be the genuine triangulated subdisk to the right of $\{v b^*\} \cup \gamma_B[b^*, q^*]$ (taking $U_R := U_{\mathrm{mid}}$ if $v b^* \subset \partial U_{\mathrm{mid}}$), temporarily recolor $v$ white, and partition $\partial U_R$ into the four successive arcs $L_1 := \gamma_B[b^*, q^*] \cup \partial U_{\mathrm{mid}}[q^*, q_2]$ (following $\beta_1[q^*, q_1]$ if $q^* \in \beta_1$, then $I_{\mathrm{top}}$ to $q_2$), $L_2 := \beta_2$, $L_3 := \{w_2\} \cup c[v_+, v_2]$, and $L_4 := \{v_+, v, b^*\}$ sharing their four strictly distinct corners $q_2$ (on $I_{\mathrm{top}}$), $w_2$ (white in $U_{\mathrm{mid}} \setminus c$), $v_+$ (black on $c$), and $b^*$ (black in $U_{\mathrm{mid}} \setminus c$).
Because no black path joins $L_1$ to $L_3$ in $U_R$ (by maximality of $v$, since $q_2, w_2$ are white and every black vertex of $L_1$ connects in $U_{\mathrm{mid}} \setminus c$ to $I_{\mathrm{top}}[q_1, q_2]$), Lemma~\ref{lem:hex-indicator} yields a white path from $L_4$ to $L_2 = \beta_2$, which must start at $v$ and end on $\beta_2$ (hence reaching $q_2 \in I_{\mathrm{top}}$, distance $\ge 0.8R > R/4$); restoring $v$ to black gives the fifth arm.
Thus $v \in B(0, 0.6R) \subset B(0, 3R/4)$ admits five vertex-disjoint arms in cyclic order $(B, B, W, B, W)$ reaching $\partial B(v, R/4)$ with probability at least $c_- c_L^2 c_H c_+ > 0$.
Covering $B(0, 3R/4)$ by $O((R/r)^2)$ balls $B(y_j, r/2)$ (so $v \in B(y_j, r/2)$ implies $A_{5, \sigma_5}(y_j; r, R/8)$) and applying a union bound and extendability yields $c_- c_L^2 c_H c_+ \le C' (R/r)^2 \alpha_5^{(p)}(r, R)$, proving $\alpha_5^{(p)}(r, R) \ge c_5 (r/R)^2$.

\emph{Part (2), half-plane two- and three-arm upper bounds without symmetry.}
Fix $\phi \in [0, 2\pi)$ and $x \in e^{i\phi}\mathbb{R}$, and rotate/translate coordinates so $H_\phi = \mathbb{H} = \{y > 0\}$ and $x = 0$ (without assuming any lattice symmetry along $\mathbb{R}$).
Notice that for any $y_0 \in \mathbb{R}$ and any $s \in \mathbb{R}$, there exists a lattice vector $\lambda \in \Lambda$ within $d_\Lambda$ of $(y_0, s + 2 d_\Lambda)$, so $\operatorname{Im}(\lambda) \in [s + d_\Lambda, s + 3 d_\Lambda] \subset (s, s + r/10]$ and $|\operatorname{Re}(\lambda) - y_0| \le d_\Lambda \le r/100$; thus the translated half-plane $\{y > \operatorname{Im}(\lambda)\}$ is contained in $\{y > s\}$, and by $\Lambda$-invariance and extendability (Proposition~\ref{prop:arm-sep-qm}(5)),
\begin{equation}
\label{eq:half-plane-shift}
\mathbb{P}_p\big(A_{j, \sigma}^{+, \phi}((y_0, s); 3r, R/3)\big) \ge c_{\mathrm{ext}}\, \mathbb{P}_p\big(A_{j, \sigma}^{+, \phi}(0; r, R)\big)
\end{equation}
for every $j \in \{2, 3\}$ and every $(y_0, s) \in \mathbb{R}^2$ (using the half-plane $\{y > s\}$ on the left-hand side).

For $A_{2, BW}^{+, \phi}$ (which in counterclockwise right-to-left order on $\mathbb{H} = \{y > 0\}$ requires a black right arm and a white left arm), fix $\varepsilon \in (0, 10^{-9} d_{\max})$ so that no vertex of $T$ within distance $d_{\max}$ of $D_R$ lies on $\{y = \varepsilon\}$ and $V(T \cap D_R \cap \{y > 0\}) = V(T \cap D_R \cap \{y > \varepsilon\})$.
Observe that every vertex $v \in V(T \cap B(0, R/2) \cap \{y > \varepsilon\})$ connects in $T[V(T \cap D_R \cap \{y > \varepsilon\})]$ to $\{y \ge 2 d_{\max}\} \cap B(0, R/2 + 3 d_{\max})$: indeed, every triangle intersected by the vertical segment $[v, v + i(2 d_{\max})]$ stays inside $B(0, R/2 + 3 d_{\max}) \subset D_R$ and meets $\{y > \varepsilon\}$ in a nonempty clique, while each edge shared by two consecutive intersected triangles crosses $[v, v + i(2 d_{\max})]$ at height $> \varepsilon$ and therefore has at least one endpoint in $\{y > \varepsilon\}$.
Since any two vertices in $\{y \ge 2 d_{\max}\} \cap B(0, R/2 + 3 d_{\max})$ are joined by a straight segment whose intersected triangles lie wholly in $D_R \cap \{y \ge d_{\max}\}$, all vertices of $B(0, R/2) \cap \{y > \varepsilon\}$ lie in a single connected component $G_R^+$ of $T[V(T \cap D_R \cap \{y > \varepsilon\})]$.
Partition the main connected upper arc of $\mathcal{C}_{0, R}$ inside $\{y \ge R/4\}$ into two contiguous disjoint boundary vertex arcs $I_1$ (\emph{right}) and $I_2$ (\emph{left}).
Let $V_{\mathrm{bot}} \subset V(G_R^+)$ be the set of vertices incident in $T$ to at least one primal edge crossing $\{y = \varepsilon\}$; for each $u \in V_{\mathrm{bot}}$, fix one such edge $e_u$, let $p(u) \in \mathbb{R} \times \{\varepsilon\}$ be its intersection point with $\{y = \varepsilon\}$, and set $s_u := [u, p(u)]$.
By straight-edge planarity of $T$, the open segments $(u, p(u))$ are pairwise disjoint and the feet $\{p(u) : u \in V_{\mathrm{bot}}\}$ are strictly distinct points ordered along $\mathbb{R} \times \{\varepsilon\}$.
For each $u \in V_{\mathrm{bot}}$, define $E_u^{(2)}$ to be the event that the black cluster of $I_1$ (right) in $G_R^+$ meets $V_{\mathrm{bot}}$ and $u$ is the unique vertex \emph{minimizing} $p(u)$ among all vertices of $V_{\mathrm{bot}}$ in that black cluster.
By uniqueness of the minimum, $\{E_u^{(2)} : u \in V_{\mathrm{bot}}\}$ are pairwise disjoint.
Pack $M_2 \asymp R/r$ pairwise disjoint intervals $J_k := [x_k - 2r, x_k + 2r] \subset [-R/2, R/2]$, and set $G_k^{(2)} := \bigcup_{u \in V_{\mathrm{bot}} : p(u) \in J_k} E_u^{(2)}$.
For each $k$, combining~\eqref{eq:half-plane-shift} (with $s = 0$), half-plane arm separation (Proposition~\ref{prop:arm-sep-qm}(5)) outside $B(x_k, 4r) \cap \mathbb{H}$, and local-monotone Harris--FKG with two disjoint RSW corridors inside $B(x_k, 4r) \cap \mathbb{H}$---a black corridor connecting the right ($I_1$) arm down across $\{y = \varepsilon\}$ inside $[x_k + 0.5r, x_k + 1.5r]$ and a white corridor connecting the left ($I_2$) arm down across $\{y = \varepsilon\}$ inside $[x_k - 1.5r, x_k - 0.5r]$---produces both a black path in $G_R^+$ from $I_1$ to some $u_1 \in V_{\mathrm{bot}}$ with $p(u_1) \in [x_k + 0.4r, x_k + 1.6r]$ and a white Jordan crosscut in $D_R \cap \{y \ge \varepsilon\}$ from $I_2$ to some $p(w_2) \in [x_k - 1.6r, x_k - 0.4r]$ blocking any black path from $I_1$ to $\{p(w) < p(w_2)\}$.
Thus the minimizing foot lies in $[p(w_2), p(u_1)] \subset [x_k - 1.6r, x_k + 1.6r] \subset J_k$, so $G_k^{(2)}$ occurs with probability $\ge c' \mathbb{P}_p(A_{2, BW}^{+, \phi}(0; r, R))$.
Summing over $k = 1, \dots, M_2$ gives $1 \ge \sum_k \mathbb{P}_p(G_k^{(2)}) \ge c'' (R/r) \mathbb{P}_p(A_{2, BW}^{+, \phi}(0; r, R))$, hence $\alpha_{2, BW}^{+, \phi, (p)}(r, R) \le C_5 (r/R)$.
Mirroring left and right (taking $I_1$ on the left for black and maximizing $p(u)$ while placing the white corridor on the right) gives the identical bound $\alpha_{2, WB}^{+, \phi, (p)}(r, R) \le C_5 (r/R)$ without assuming color or reflection symmetry.

For $A_{3, BWB}^{+, \phi}$, choose a tiny tilt angle $\theta$ with $|\theta| < d_{\max}/(100 R)$ such that the tilted height $y_\theta(z) := \operatorname{Im}(e^{-i\theta} z)$ takes strictly distinct values on all vertices $v \in V(T) \cap D_R$ while satisfying $|y_\theta(z) - y(z)| \le 0.02 d_{\max}$ throughout $D_R$.
Partition the main connected upper arc of $\mathcal{C}_{0, R}$ inside $\{y_\theta \ge R/2\}$ into three contiguous disjoint boundary vertex arcs $I_1, I_2, I_3$ (with $I_2$ between $I_1$ and $I_3$, each of angular width at least $\pi/6$).
Whenever a black primal path in $D_R$ joins $I_1$ to $I_3$, there is a unique \emph{highest} (closest to $I_2$) simple black $I_1\text{--}I_3$ crossing $\Gamma^*$ in $D_R$ (obtained as in Lemma~\ref{lem:ordered-colors} as the boundary facing $I_2$ of the biconnected union of all black $I_1\text{--}I_3$ crossings with an exterior bottom arc).
For every $v \in V(T) \cap D_R$, define $F_v^{(3)}$ to be the event that a black $I_1\text{--}I_3$ crossing exists in $D_R$ and $v$ is the unique vertex minimizing $y_\theta$ along $\Gamma^*$; by uniqueness of $\Gamma^*$ and injectivity of $y_\theta$, $\{F_v^{(3)} : v \in V(T) \cap D_R\}$ are pairwise disjoint.
Pack $M_3 \asymp (R/r)^2$ pairwise disjoint balls $B(x_k, 4.5r) \subset [-R/4, R/4]^2$ (on each of which $y_\theta \le R/3 < R/2$), and set $G_k^{(3)} := \bigcup_{v \in V(T) \cap B(x_k, 4.5r)} F_v^{(3)}$.
For each $k$, let $H_k^+ := \{y_\theta \ge y_\theta(x_k) + r\}$.
Combining~\eqref{eq:half-plane-shift} (at $y_0 = \operatorname{Re}(x_k)$, $s = \operatorname{Im}(x_k) + 1.2r$, so $\{y > \operatorname{Im}(\lambda)\} \cap D_R \subset H_k^+ \cap D_R$ and $B((y_0, s), 3r) \subset B(x_k, 4.2r) \subset B(x_k, 4.5r)$), half-plane arm separation and extendability (Proposition~\ref{prop:arm-sep-qm}(5)) in $(D_R \setminus B(x_k, 4.5r)) \cap H_k^+$, and local-monotone Harris--FKG with two disjoint RSW corridors inside $B(x_k, 4.5r)$---a white corridor extending the $I_2$-arm down to a white vertex $w_0 \in B(x_k, 0.5r) \cap \{y_\theta < y_\theta(x_k)\}$ and a black corridor joining the $I_1$- and $I_3$-arms below $B(x_k, 0.5r)$ inside $B(x_k, 3.5r)$---yields with probability $\ge c' \mathbb{P}_p(A_{3, BWB}^{+, \phi}(0; r, R))$ both a black $I_1\text{--}I_3$ crossing $\Gamma_0$ staying inside $H_k^+$ everywhere outside $B(x_k, 4.5r)$ and a white path from $I_2$ to $w_0 \in \{y_\theta < y_\theta(x_k)\}$.
Let $D_{\mathrm{above}}$ be the region of $D_R$ on the $I_2$-side of $\Gamma_0$.
Because $\partial D_{\mathrm{above}} \subset H_k^+ \cup B(x_k, 4.5r)$ and $\mathbb{C} \setminus (H_k^+ \cup B(x_k, 4.5r))$ is connected and unbounded, we have $\overline{D_{\mathrm{above}}} \subset H_k^+ \cup B(x_k, 4.5r)$.
Since $\Gamma^* \subset \overline{D_{\mathrm{above}}}$, every vertex of $\Gamma^* \setminus B(x_k, 4.5r)$ satisfies $y_\theta \ge y_\theta(x_k) + r$.
On the other hand, the white path from $I_2$ to $w_0$ cannot cross $\Gamma^*$, so $w_0$ lies on the $I_2$-side of $\Gamma^*$; following the downward ray (decreasing $y_\theta$) from $w_0$ to the bottom of $\partial D_R$ must cross $\Gamma^*$ at some point with $y_\theta < y_\theta(w_0) < y_\theta(x_k)$.
Hence $\min_{v \in \Gamma^*} y_\theta(v) < y_\theta(x_k) < y_\theta(x_k) + r$, forcing the unique minimizer $v^*$ of $y_\theta$ on $\Gamma^*$ to lie in $B(x_k, 4.5r)$, so $G_k^{(3)}$ occurs.
Summing over $k = 1, \dots, M_3$ gives $1 \ge \sum_k \mathbb{P}_p(G_k^{(3)}) \ge c'' (R/r)^2 \mathbb{P}_p(A_{3, BWB}^{+, \phi}(0; r, R))$, proving $\alpha_{3, BWB}^{+, \phi, (p)}(r, R) \le C_5 (r/R)^2$.
Interchanging black and white gives the identical bound for $\alpha_{3, WBW}^{+, \phi, (p)}(r, R)$.
\end{proof}

Next we adapt Garban's multiscale four-arm argument~\cite[Appendix~B]{SchrammSmirnov2011} to every periodic planar triangulation $T$, taking care to eliminate the $90^\circ$ rotation symmetry used implicitly on $\mathbb{Z}^2$.

\begin{proposition}[Strict multiscale four-arm bound without symmetry]
\label{prop:four-arm}
For every periodic planar triangulation $T$ at $p = 1/2$, there exist constants $c_4 = c_4(T) > 0$ and $C_4 = C_4(T) < \infty$ such that for all $1 \le r \le R$,
\begin{equation}
\label{eq:four-arm-bound}
\alpha_4(r, R) \le C_4(T) (r/R)^{1 + c_4}.
\end{equation}
\end{proposition}

\begin{proof}
We follow \cite[Appendix~B, Lemma~B.1]{SchrammSmirnov2011} with two adaptations for a general periodic triangulation $T$: (a) black and white share the exact same vertex set $V(T)$ at $p = 1/2$, giving exact color symmetry $\mathbb{E}[C_j] = 0$ on a single annulus $S_j$; and (b) the lower bound on $\mathbb{E}[X C_j \mid Q_j \text{ pivotal}]$ is proved directly via the \emph{difference} of conditional expectations using FKG and RSW, avoiding any symmetry assumption on $\mathbb{P}(X = 1 \mid Q_j \text{ pivotal})$.

Fix $x \in \mathbb{C}$; by $\Lambda$-invariance and extendability (Proposition~\ref{prop:arm-sep-qm}) it suffices to assume $x = 0$, $R \ge 100 r$, and $r \ge r_2(\delta, T)$ large enough that $\delta r \ge 20(1 + d_{\max} + d_\Lambda + r_5(T))$ (with $r_5(T)$ from Proposition~\ref{prop:five-arm} at $p = 1/2$), where $\delta \in (0, 2^{-13})$ is a small constant depending only on $T$ to be chosen below (so $2\delta^{1/4} < 1/4$).
Let $Q := [-R/2, R/2]^2$.
By the same deterministic boundary-rim construction as Lemma~\ref{lem:spherical-completion} (coloring vertices inside $Q$ black and outside $Q$ white), fix a simple primal cycle $\mathcal{C}_Q$ within Hausdorff distance $2 d_{\max}$ of $\partial Q$ enclosing a finite triangulated disk $Q_T$, and partition $\mathcal{C}_Q$ into four successive boundary vertex arcs $\partial_0 Q_T$ (left), $\partial_1 Q_T$ (bottom), $\partial_2 Q_T$ (right), $\partial_3 Q_T$ (top) sharing only their four corner vertices (each within $2 d_{\max}$ of the corresponding corner of $Q$).
Let $H_B(Q_T)$ denote the event of a black primal path in $Q_T$ from $\partial_0 Q_T$ to $\partial_2 Q_T$, and $V_W(Q_T)$ the event of a white primal path in $Q_T$ from $\partial_1 Q_T$ to $\partial_3 Q_T$; by Lemma~\ref{lem:hex-indicator} below, $H_B(Q_T)^c = V_W(Q_T)$ holds with exact complementarity.
Partition the concentric square $\frac{1}{3} Q = [-R/6, R/6]^2$ into $M = \lfloor R/(3r) \rfloor^2 \asymp (R/r)^2$ disjoint $r \times r$ squares $Q_1, \dots, Q_M$, and set $X := 2 \mathbf{1}_{H_B(Q_T)} - 1 \in \{-1, +1\}$.
Call $Q_j$ \emph{pivotal for $X$} (event $\mathrm{Piv}_j$) if recoloring all vertices in $Q_j$ black yields $X = +1$ while recoloring all vertices in $Q_j$ white yields $X = -1$.
By exact complementarity $H_B(Q_T)^c = V_W(Q_T)$, $\mathrm{Piv}_j$ depends only on the colors outside $Q_j$.
On the one hand, $\mathrm{Piv}_j$ implies four alternating arms in $Q_T \setminus Q_j$ from vertices adjacent to $Q_j$ to $\partial_0 Q_T, \partial_1 Q_T, \partial_2 Q_T, \partial_3 Q_T$ (black to $\partial_0 Q_T, \partial_2 Q_T$ and white to $\partial_1 Q_T, \partial_3 Q_T$).
On the other hand, every two vertices in the concentric core $(1 - 4 d_{\max}/r) Q_j$ belong to a single connected component of the induced subgraph $T[V(T) \cap Q_j]$ (because every triangle intersected by the straight segment between them has all three vertices inside $Q_j$), so four alternating arms in $Q_T$ reaching $(1 - 4 d_{\max}/r) Q_j$ from $\partial_0 Q_T, \partial_1 Q_T, \partial_2 Q_T, \partial_3 Q_T$ imply $\mathrm{Piv}_j$.
By Proposition~\ref{prop:arm-sep-qm} (arm separation and extendability),
\begin{equation}
\label{eq:garban-piv}
\mathbb{P}(\mathrm{Piv}_j) \asymp_T \alpha_4(r, R) \qquad \text{uniformly in } j = 1, \dots, M
\end{equation}
(and identically for $F_j := \mathrm{Piv}((1 - \delta) Q_j)$ below, using the interior core $(1 - \delta - 4 d_{\max}/r) Q_j$).

Inside each $Q_j$, define the concentric annulus $S_j := (1 - \delta) Q_j \setminus (1 - 2\delta) Q_j$ (separated from $\partial Q_j$ by distance $\delta r/2 \ge 10 d_{\max}$); call a circuit in $S_j$ \emph{essential} if it surrounds $(1 - 2\delta)Q_j$, and set
\[
C_j := \begin{cases}
+1 & \text{if } S_j \text{ contains an essential black circuit and no essential white circuit},\\
-1 & \text{if } S_j \text{ contains an essential white circuit and no essential black circuit},\\
0 & \text{otherwise}.
\end{cases}
\]
By exact black/white symmetry at $p = 1/2$ and Theorem~\ref{thm:all-scales-rsw}, $\mathbb{E}[C_j] = 0$ and $\rho_j := \mathbb{P}(C_j = 1) = \mathbb{P}(C_j = -1) \in [c'(\delta, T), 1/2]$ uniformly in $j$ (since $\{C_j = 1\}$ is implied by an essential black circuit in $(1 - \delta)Q_j \setminus (1 - 1.4\delta)Q_j$ and a black crossing across $S_j$, which blocks any essential white circuit).
Moreover, $\{C_j = 1\}$ is an \emph{increasing} event (it is the intersection of two increasing events: existence of an essential black circuit and nonexistence of an essential white circuit), and symmetrically $\{C_j = -1\}$ is decreasing.

\emph{Step 1: Lower bound $\mathbb{E}[X C_j] \ge c''(\delta, T) \alpha_4(r, R)$.}
Let $F_j := \mathrm{Piv}((1 - \delta)Q_j)$ be the event that the inner square $(1 - \delta)Q_j$ is pivotal for $X$ (recoloring $(1 - \delta)Q_j$ all black gives $X = +1$ and all white gives $X = -1$).
Note that $F_j$ depends only on the exterior configuration $\omega_{\mathrm{out}} := \omega|_{Q_T \setminus (1 - \delta)Q_j}$ (hence is independent of $C_j$, which depends only on $S_j \subset (1 - \delta)Q_j$), and $\mathbb{P}(F_j) \asymp_T \alpha_4(r, R)$ uniformly in $j$ by~\eqref{eq:garban-piv} and extendability.
On $F_j^c$, $X$ is determined by $\omega_{\mathrm{out}}$ and is independent of $C_j$, so $\mathbb{E}[X C_j \mathbf{1}_{F_j^c}] = 0$.
For any fixed $\omega_{\mathrm{out}} \in F_j$, writing $p_+(\omega_{\mathrm{out}}) := \mathbb{P}(X = +1 \mid C_j = +1, \omega_{\mathrm{out}})$ and $p_-(\omega_{\mathrm{out}}) := \mathbb{P}(X = +1 \mid C_j = -1, \omega_{\mathrm{out}})$, we have
\[
\mathbb{E}[X C_j \mid \omega_{\mathrm{out}}]
= \rho_j\big((2 p_+ - 1) - (2 p_- - 1)\big)
= 2\rho_j\big(p_+(\omega_{\mathrm{out}}) - p_-(\omega_{\mathrm{out}})\big) \ge 0
\]
by Harris--FKG on $(1 - \delta)Q_j$ (since $\{X = +1\}$ and $\{C_j = +1\}$ are increasing while $\{C_j = -1\}$ is decreasing).

Now define the full-$Q_T$ events
\begin{align*}
E_B &:= \big\{\text{both } \partial_0 Q_T \text{ and } \partial_2 Q_T \text{ connect by black paths in } Q_T \text{ to vertices inside } (1 - 2\delta)Q_j\big\},\\
E_W &:= \big\{\text{both } \partial_1 Q_T \text{ and } \partial_3 Q_T \text{ connect by white paths in } Q_T \text{ to vertices inside } (1 - 2\delta)Q_j\big\}.
\end{align*}
On $E_B \cap \{C_j = +1\}$, both black paths cross the annulus $S_j$ and intersect the essential black circuit in $S_j$, forcing $H_B(Q_T)$ ($X = +1$); since $E_B$ and $\{C_j = +1\}$ are both increasing in $(1 - \delta)Q_j$, conditional Harris--FKG gives $p_+(\omega_{\mathrm{out}}) \ge \mathbb{P}(E_B \mid C_j = +1, \omega_{\mathrm{out}}) \ge \mathbb{P}(E_B \mid \omega_{\mathrm{out}})$.
Symmetrically, on $E_W \cap \{C_j = -1\}$, both white paths hit the essential white circuit in $S_j$, forcing $V_W(Q_T) = H_B(Q_T)^c$ ($X = -1$), so $1 - p_-(\omega_{\mathrm{out}}) \ge \mathbb{P}(E_W \mid \omega_{\mathrm{out}})$.
Averaging $p_+ - p_- = p_+ + (1 - p_-) - 1$ over $F_j$ yields
\begin{equation}
\label{eq:garban-diff-bound}
\mathbb{E}[X C_j]
\ge 2\rho_j\big(\mathbb{P}(E_B \cap F_j) + \mathbb{P}(E_W \cap F_j) - \mathbb{P}(F_j)\big)
= 2\rho_j\big(\mathbb{P}(F_j) - \mathbb{P}(F_j \setminus E_B) - \mathbb{P}(F_j \setminus E_W)\big).
\end{equation}

We bound $\mathbb{P}(F_j \setminus E_B)$ in the \emph{unconditioned} measure $\mathbb{P}$.
Let $x_j$ be the center of $Q_j$.
On $F_j \setminus E_B$, two events on vertex-disjoint regions occur simultaneously:
(i) outside $2 Q_j$, the four-arm event $A_{4, \sigma_4}(x_j; 2r + 2 d_{\max}, R/4)$ occurs (since $F_j$ forces four alternating arms in $Q_T$ from $(1 - \delta)Q_j$ to $\partial Q_T$, and $\operatorname{dist}(x_j, \partial Q_T) \ge R/3 - 2 d_{\max} > R/4$, while restricting outside radius $2r + 2 d_{\max}$ ensures strict vertex-disjointness from $2 Q_j$); and
(ii) inside $2 Q_j$, some black path from $\partial(2 Q_j)$ reaches a vertex $v_1$ adjacent to $(1 - \delta)Q_j$ while being blocked from reaching $(1 - 2\delta)Q_j$ inside $2 Q_j \setminus (1 - 2\delta)Q_j$ by a white obstruction---either a simple white path passing between $v_1$ and $(1 - 2\delta)Q_j$ that exits $2 Q_j$ on both sides of $v_1$, or an essential simple white circuit in $2 Q_j \setminus (1 - 2\delta)Q_j$ surrounding $(1 - 2\delta)Q_j$ and passing between $v_1$ and $(1 - 2\delta)Q_j$.
Consider the position of $v_1$ along $\partial((1 - \delta)Q_j)$:
\begin{itemize}
\item If $v_1$ lies within distance $\delta^{1/4} r$ of one of the $4$ corners $c_k$ of $(1 - 2\delta)Q_j$, then since $\delta < 2^{-13}$ ensures $2\delta^{1/4} < 1/4$ (and $2\delta^{1/4} r > 4\delta r \ge 80 r_5(T)$), the black path from $v_1$ to $\partial(2 Q_j)$ yields a $1$-arm event across the nonempty annulus $B(c_k, r/4) \setminus B(c_k, 2\delta^{1/4} r)$, which by Proposition~\ref{prop:inf-vol-bessel}(1) has probability at most $4 C(T)\bigl((2\delta^{1/4} r)/(r/4)\bigr)^{c_1} = 4 \cdot 8^{c_1} C(T)\,\delta^{c_1 / 4}$.
\item Otherwise, $v_1$ lies along one of the $4$ flat sides of $\partial((1 - \delta)Q_j)$ at distance at least $\delta^{1/4} r$ from all corners.
Cover the four flat sides by $O(1/\delta)$ balls of radius $2\delta r$ centered on $\partial((1 - 2\delta)Q_j)$.
If $v_1$ falls in the ball centered at $z$, let $H_\phi$ be the exterior half-plane bounded by that flat side of $(1 - 2\delta)Q_j$ shifted inward into $(1 - 2\delta)Q_j$ by $2 d_{\max}$ (still $\ll \delta r$, so every white vertex of the obstruction---even one up to $d_{\max}$ inside $(1 - 2\delta)Q_j$---lies strictly inside $H_\phi$, and let $z'$ be the orthogonal projection of $z$ onto $\partial H_\phi$).
Because $z$ lies at distance at least $\delta^{1/4} r - 2\delta r > \frac{3}{4}\delta^{1/4} r$ from the corners of $(1 - 2\delta)Q_j$, the ball $B(z', \frac{1}{2}\delta^{1/4} r)$ stays strictly away from all corners, so in both obstruction cases (whether the white barrier exits $2Q_j$ or is an essential circuit surrounding $(1 - 2\delta)Q_j$, whose diameter exceeds $(1 - 2\delta)r \gg \delta^{1/4} r$), both white branches departing the segment $[v_1, z']$ must exit $B(z', \frac{1}{2}\delta^{1/4} r)$ inside $H_\phi$; together with the black path from $v_1$, this supplies a half-plane $3$-arm event $A_{3, WBW}^{+, \phi}(z'; 3\delta r, \frac{1}{2}\delta^{1/4} r)$.
By Proposition~\ref{prop:five-arm}(2) and a union bound over the $O(1/\delta)$ centers, this case has probability at most $O(1/\delta) \cdot C_5(T) (6\delta / \delta^{1/4})^2 = C'(T) \delta^{1/2}$.
\end{itemize}
Because $2 Q_j$ and $\mathbb{C} \setminus B(x_j, 2r + 2 d_{\max})$ depend on disjoint vertex sets, and $\mathbb{P}(A_{4, \sigma_4}(x_j; 2r + 2 d_{\max}, R/4)) \asymp_T \mathbb{P}(F_j)$ by extendability, we obtain
\[
\mathbb{P}(F_j \setminus E_B) \le C''(T)\big(\delta^{c_1/4} + \delta^{1/2}\big) \mathbb{P}(F_j).
\]
Because $H_B(Q_T)^c = V_W(Q_T)$ holds with exact complementarity on $Q_T$, the exact same argument with black and white (and $\partial_0 Q_T, \partial_2 Q_T \leftrightarrow \partial_1 Q_T, \partial_3 Q_T$) interchanged gives the identical bound for $\mathbb{P}(F_j \setminus E_W)$.
Fixing $\delta = \delta(T) \in (0, 2^{-13})$ small enough that $C''(T)(\delta^{c_1/4} + \delta^{1/2}) \le 1/4$ and substituting into~\eqref{eq:garban-diff-bound} yields
\begin{equation}
\label{eq:garban-XCj}
\mathbb{E}[X C_j] \ge \rho_j \mathbb{P}(F_j) \ge c''(T) \alpha_4(r, R).
\end{equation}

\emph{Step 2: Exploration interface and orthogonality.}
Attach two exterior cap vertices $u_B$ (colored black, fanned onto all of $\partial_0 Q_T$) and $u_W$ (colored white, fanned onto all of $\partial_1 Q_T \cup \partial_2 Q_T \cup \partial_3 Q_T$, including both shared corners $c_{01} \in \partial_0 Q_T \cap \partial_1 Q_T$ and $c_{30} \in \partial_0 Q_T \cap \partial_3 Q_T$) plus the exterior edge $u_B u_W$ to triangulate the exterior of $Q_T$ cleanly into a finite simple spherical triangulation (with exterior corner triangles $(u_B, u_W, c_{01})$ and $(u_B, u_W, c_{30})$).
Let $\gamma$ be the canonical occupied dual exploration interface (obtained by deleting the dual edge crossing $u_B u_W$) running between the two corners $c_{01}, c_{30}$ of $\partial_0 Q_T$ that separates the black cluster of $u_B$ from the white cluster of $u_W$.
Let $Y_j$ be the indicator that $\gamma$ visits a triangle having a vertex within distance $2 d_{\max}$ of $Q_j$.
Let $\mathcal{F}_{\mathrm{out}, j}$ be the $\sigma$-algebra generated by all vertices outside $(1 - \delta) Q_j$.
Because $\operatorname{dist}(\partial Q_j, (1 - \delta)Q_j) = \delta r/2 \ge 10 d_{\max}$, stopping $\gamma$ when it first enters the $2 d_{\max}$-neighborhood of $Q_j$ reveals only vertices outside $(1 - \delta) Q_j$, so $Y_j$ is $\mathcal{F}_{\mathrm{out}, j}$-measurable.
Moreover, because every black vertex of $\partial_0 Q_T$ is adjacent to $u_B$ and every white vertex of $\partial_1 Q_T \cup \partial_3 Q_T$ (including $c_{01}, c_{30}$) is adjacent to $u_W$, whenever $\mathrm{Piv}_j$ occurs (and in particular whenever $F_j \subset \mathrm{Piv}_j$ occurs) $\partial Q_j$ touches both the black cluster of $u_B$ and the white cluster of $u_W$, forcing $\gamma$ to separate them and hence $Y_j = 1$; thus $\{Y_j = 0\} \subset \mathrm{Piv}_j^c \subset F_j^c$, so $X(1 - Y_j)$ is also $\mathcal{F}_{\mathrm{out}, j}$-measurable.
Since $C_j$ depends only on vertices inside $S_j \subset (1 - \delta) Q_j$, it is independent of $\mathcal{F}_{\mathrm{out}, j}$ with $\mathbb{E}[C_j] = 0$, giving $\mathbb{E}[X C_j (1 - Y_j)] = 0$ and hence $\mathbb{E}[X C_j] = \mathbb{E}[X C_j Y_j]$.
Moreover, $Y_j = 1$ implies a black arm from $B(Q_j, 3 d_{\max})$ to $\partial_0 Q_T$ (distance $\ge R/4$), so Proposition~\ref{prop:inf-vol-bessel}(1) gives
\begin{equation}
\label{eq:garban-Yj}
\mathbb{E}[Y_j] \le C(T) (r/R)^{c_1}.
\end{equation}
For $i \neq j$, stop $\gamma$ at the first step when both $Y_i$ and $Y_j$ have been triggered (or when $\gamma$ ends); let $k \in \{i, j\}$ be the index triggered first (breaking ties deterministically by $k = \min(i, j)$ if a single triangle triggers both on the same step, or $k = i$ if neither is triggered) and let $\ell$ be the other index.
Conditioned on the revealed vertices adjacent to $\gamma$ up to this stopping time together with all vertices of $Q_k$, the random variables $Y_i, Y_j, C_k$ are determined, while every vertex of $S_\ell$ remains unrevealed (because $\gamma$ stopped at distance $\ge \delta r/2 - 3 d_{\max} \ge 7 d_{\max} > 0$ from $S_\ell$, and $Q_k \cap S_\ell = \emptyset$).
Hence $\mathbb{E}[C_i Y_i C_j Y_j] = 0$ for all $i \neq j$.

Summing~\eqref{eq:garban-XCj} over $j = 1, \dots, M$ and applying Cauchy--Schwarz with $X^2 = 1$, orthogonality of $\{C_j Y_j\}$, $|C_j| \le 1$, and~\eqref{eq:garban-Yj} yields
\begin{align*}
c''(T) M \, \alpha_4(r, R)
\lesssim \sum_{j=1}^M \mathbb{E}[X C_j Y_j]
&\le \left(\mathbb{E}\!\left[\Big(\sum_{j=1}^M C_j Y_j\Big)^2\right]\right)^{1/2} \\
&= \left(\sum_{j=1}^M \mathbb{E}[C_j^2 Y_j^2]\right)^{1/2}
\le C'(T) \sqrt{M} (r/R)^{c_1/2}.
\end{align*}
Dividing by $M \asymp (R/r)^2$ gives $\alpha_4(r, R) \le C_4(T) (r/R)^{1 + c_1/2}$, proving~\eqref{eq:four-arm-bound} with $c_4 := c_1/2 > 0$.
\end{proof}

\subsubsection{Reimer's inequality and deterministic planar plug lemmas}

We now record Reimer's disjoint-witness inequality~\cite{Reimer2000} and prove the planar combinatorial and arm lemmas required for local-plug transport on periodic triangulations.
Because $T$ is deterministic and $\mathbb{P}$ is an i.i.d.\ product measure on $\{B, W\}^{V(T)}$, all Poisson-mesh conditioning is absent and the estimates hold directly at every scale $r_0 \le s < S$.

\begin{theorem}[Reimer's inequality~\cite{Reimer2000}]
\label{thm:reimer}
For any two events $A, B$ depending on finitely many vertices of $T$ under a product measure $\mathbb{P}_p$,
\[
\mathbb{P}_p(A \mathbin{\square} B) \le \mathbb{P}_p(A)\mathbb{P}_p(B),
\]
where $A \mathbin{\square} B$ denotes the event that $A$ and $B$ occur on disjoint sets of witness vertices.
\end{theorem}

\begin{lemma}[Hex and indicator colorings]
\label{lem:hex-indicator}
Let $D$ be a finite triangulated disk with $|V(\partial D)| \ge 4$ whose boundary cycle is partitioned into four successive vertex arcs $I_1, I_2, I_3, I_4$ sharing four distinct corner vertices (so $I_1 \cap I_3 = \emptyset$ and $I_2 \cap I_4 = \emptyset$).
For every $2$-coloring of $V(D)$, either there is a black primal path in $D$ joining $I_1$ to $I_3$, or there is a white primal path in $D$ joining $I_2$ to $I_4$.
In particular, if a subset $X \subset V(D)$ meets every path in $D$ joining $I_2$ to $I_4$, then $X$ contains a path in $D$ joining $I_1$ to $I_3$.
\end{lemma}

\begin{proof}
Attach four exterior vertices $u_1, u_2, u_3, u_4$ colored black, white, black, white respectively, fan each $u_k$ onto the arc $I_k$, and triangulate the remaining exterior face with a $4$-cycle $(u_1, u_2, u_3, u_4)$ plus one diagonal to obtain a triangulated sphere.
There are exactly four color switches along the exterior $4$-cycle $(u_1, u_2, u_3, u_4)$, giving four endpoints of occupied dual disagreement strands entering its complementary disk $D^*$ (the union of $D$ and the four fans).
Their noncrossing pairing inside $D^*$ separates either $u_1$ from $u_3$ (yielding a white primal path in $D^* \setminus \{u_1, u_2, u_3, u_4\} = D$ along one strand between $I_2$ and $I_4$) or $u_2$ from $u_4$ (yielding a black primal path in $D$ between $I_1$ and $I_3$).
For the second assertion, color $X$ black and $V(D) \setminus X$ white; no white crossing from $I_2$ to $I_4$ exists, so a black crossing from $I_1$ to $I_3$ exists inside $X$.
\end{proof}

\begin{lemma}[Ordered colors in a rectangle]
\label{lem:ordered-colors}
Let $G$ be a finite planar graph drawn in a closed topological rectangle with opposite bottom and top end sides $S_0, S_1$ (vertices may be deleted arbitrarily from a triangulated rectangle), with independent fair $\{B, W\}$-colors on $V(G)$.
For every $k \ge 1$ and every prescribed linear sequence $\tau = (\tau_1, \dots, \tau_k) \in \{B, W\}^k$, the probability that $G$ contains $k$ vertex-disjoint crossings from $S_0$ to $S_1$ ordered from left to right with colors $\tau_1, \dots, \tau_k$ depends only on $k$ (and $G$), not on $\tau$.
\end{lemma}

\begin{proof}
Fan $S_0$ and $S_1$ to two uncolored exterior terminals $s, t$, so proper crossings become internally vertex-disjoint simple $s$--$t$ paths ordered left to right.
Fix $\tau_1$.
If any $\tau_1$-colored simple $s$--$t$ path exists, adjoin an exterior edge $e_R$ from $s$ to $t$ along the right side of the rectangle; the union of $e_R$ with all $\tau_1$-colored simple $s$--$t$ paths is biconnected, so its left outer boundary is a unique simple $\tau_1$-colored $s$--$t$ path $\gamma^*$ (the \emph{leftmost} $\tau_1$-path), characterized by having no $\tau_1$-colored bypass strictly on its left between distinct vertices (including $s, t$).
Whether a fixed path $\gamma$ is the leftmost $\tau_1$-path depends only on the colors of $\gamma$ and the vertices strictly to its left; conditioned on $\{\gamma^* = \gamma\}$, all vertices strictly to the right of $\gamma$ remain i.i.d.\ fair.
In any ordered $k$-tuple of disjoint crossings $(\gamma_1, \dots, \gamma_k)$ with colors $(\tau_1, \dots, \tau_k)$, $\gamma^*$ lies weakly to the left of $\gamma_1$, so $(\gamma^*, \gamma_2, \dots, \gamma_k)$ is also a valid ordered $k$-tuple with $\gamma_2, \dots, \gamma_k$ lying strictly to the right of $\gamma^*$.
Conditioning on $\gamma^*$ and applying induction on $k$ to the subgraph strictly to the right of $\gamma^*$ shows that the probability is independent of $(\tau_2, \dots, \tau_k)$; global color swap shows independence of $\tau_1$.
\end{proof}

\begin{lemma}[Mixed-color four-arm bound]
\label{lem:mixed-four-arm}
For every periodic planar triangulation $T$ at $p = 1/2$, there exist constants $r_0 = r_0(T) < \infty$, $c_{\mathrm{mix}} = c_{\mathrm{mix}}(T) > 0$, and $C = C(T) < \infty$ such that for all $x \in \mathbb{C}$ and all $r_0 \le s < S$,
\begin{equation}
\label{eq:mixed-four-arm}
\mathbb{P}\!\left(\begin{array}{c}\text{four vertex-disjoint primal arms across } B(x, S) \setminus B(x, s)\\ \text{with both colors represented}\end{array}\right)
\le C (s/S)^{1 + c_{\mathrm{mix}}},
\end{equation}
where the four colors need not alternate.
\end{lemma}

\begin{proof}
We may assume $S/s \ge 20$ and $s \ge \max\{1,\, 10(d_{\max} + r_0(4, T)),\, 2 r_0(7, T)\}$ (absorbing smaller $s \ge r_0$ into $C(T)$).
By Lemma~\ref{lem:spherical-completion}, choose two disjoint simple primal cycles $\mathcal{C}_{\mathrm{in}} \subset B(x, 2s) \setminus B(x, 1.5s)$ and $\mathcal{C}_{\mathrm{out}} \subset B(x, 0.8S) \setminus B(x, 0.6S)$, forming a finite triangulated annulus $\mathcal{A}$.
Trim the four witness arms to vertex-disjoint proper paths between $\mathcal{C}_{\mathrm{in}}$ and $\mathcal{C}_{\mathrm{out}}$.
Since both colors occur, choose an adjacent pair of arms of opposite colors; in their annular gap there is an odd number of color switches at each boundary cycle, forcing a spanning occupied dual disagreement strand $\gamma$ across $\mathcal{A}$ (stopped at its first and last boundary edges on $\mathcal{C}_{\mathrm{in}}$ and $\mathcal{C}_{\mathrm{out}}$).
The primal vertices of triangles visited by $\gamma$ are disjoint from the two remaining arms (including endpoints, because the arms are proper).

Summing over every fixed candidate dual strand $\gamma$ across $\mathcal{A}$ and every consistent coloring on the set $V(\gamma)$ of primal vertices of triangles visited by $\gamma$: conditioned on the colors on $V(\gamma)$, slitting $\mathcal{A}$ along $\gamma$ and deleting $V(\gamma)$ yields a planar graph in a rectangle whose remaining vertices retain independent fair colors.
By Lemma~\ref{lem:ordered-colors}, the conditional probability of any of the four color sequences for the two avoiding arms is identical; hence the union over all four sequences has conditional probability at most $4$ times that of the unique sequence compatible with alternating four arms when paired with the opposite-colored black and white banks of $\gamma$.
Let $N$ count the proper spanning wall strands across $\mathcal{A}$ (obtained by cutting all occupied walls at all contacts with $\mathcal{C}_{\mathrm{in}}$ and $\mathcal{C}_{\mathrm{out}}$).
Summing over all candidates $\gamma$ yields
\begin{equation}
\label{eq:mixed-4-sum}
\mathbb{P}(\text{mixed four arms}) \le 4 \, \mathbb{E}\!\left[N \, \mathbf{1}_{A_{4, \sigma_4}(x; 2s, 0.6S)}\right].
\end{equation}

To control the moments of $N$, observe that every spanning strand has a black bank on one side and a white bank on the other.
Each gap between consecutive spanning strands contains at most two adjacent black banks, and black banks in distinct gaps are vertex-disjoint (including at $\mathcal{C}_{\mathrm{in}}, \mathcal{C}_{\mathrm{out}}$, since each black boundary vertex adjacent to a stopped strand belongs to only one gap).
Hence $\{N \ge 2k\}$ implies the disjoint occurrence of $k$ vertex-disjoint black crossings of $\mathcal{A}$.
In the fixed subannulus $B(x, 5s) \setminus B(x, 2.5s) \subset \mathcal{A}$ (ratio $2$, contained in $\mathcal{A}$ since $0.6S \ge 12s > 5s$ and $2.5s > 2s + 2d_{\max}$), Theorem~\ref{thm:all-scales-rsw} supplies a white circuit with probability at least $\delta = c_{\mathrm{circ}}(T) > 0$, blocking any black crossing of $\mathcal{A}$; thus each black crossing has probability at most $1 - \delta$.
By Reimer's inequality (Theorem~\ref{thm:reimer}), $\mathbb{P}(N \ge 2k) \le (1 - \delta)^k$ for every $k \ge 1$, so $\mathbb{E}[N^q] \le C_q(T)$ uniformly in $s, S$ for every $q < \infty$.
Applying H\"older's inequality to~\eqref{eq:mixed-4-sum} and Proposition~\ref{prop:four-arm} gives
\[
\mathbb{P}(\text{mixed four arms})
\le 4 (\mathbb{E}[N^q])^{1/q} \alpha_4(2s, 0.6S)^{1 - 1/q}
\le C'_q(T) (s/S)^{(1 + c_4)(1 - 1/q)}.
\]
Choosing $q$ large enough that $(1 + c_4)(1 - 1/q) > 1$ proves~\eqref{eq:mixed-four-arm}.
\end{proof}

\begin{lemma}[Near-return bound for rims]
\label{lem:near-return}
For every periodic planar triangulation $T$ at $p = 1/2$, there exist constants $r_0 = r_0(T) < \infty$, $c_{\mathrm{ret}} = c_1(T) > 0$, and $C = C(T) < \infty$ such that for all $x \in \mathbb{C}$ and all $r_0 \le s < S$, the event that some rim $P$ (in $T$ or in any finite simple spherical triangulation $T_{\mathrm{sph}}$ agreeing identically with $T$ on $B(x, 2S)$) makes two visits to $B(x, s)$ such that both complementary rim arcs between them leave $B(x, S)$ is contained in a purely local event $E_{\mathrm{ret}}(x; s, S)$, measurable with respect to the site colors inside $B(x, S)$, satisfying
\begin{equation}
\label{eq:near-return}
\mathbb{P}\big(E_{\mathrm{ret}}(x; s, S)\big)
\le C (s/S)^{2 + c_{\mathrm{ret}}}.
\end{equation}
\end{lemma}

\begin{proof}
Set $r_0(T) := \max\{1,\, 10(d_{\max} + r_5(T))\}$ (with $r_5(T)$ from Proposition~\ref{prop:five-arm} at $p = 1/2$).
If $S < 40 s$, take $E_{\mathrm{ret}}(x; s, S)$ to be the trivial full event (absorbing the bounded ratio $40^{2 + c_1}$ into $C(T)$).
Hence we assume $S/s \ge 40$ and $s \ge r_0(T)$, and suppose first that $P$ is a black rim.
By Lemma~\ref{lem:spherical-completion}, pick four nested pairwise-disjoint simple primal cycles $\mathcal{C}_1, \mathcal{C}_2, \mathcal{C}_3, \mathcal{C}_4$ near radii $2s, 5s, S/5, S/2$ respectively.
The two visits to $B(x, s)$ and both complementary excursions outside $B(x, S)$ yield four vertex-disjoint black journeys $P_1, P_2, P_3, P_4$ (in cyclic order) crossing the outer annulus between $\mathcal{C}_1$ and $\mathcal{C}_4$, trimmed properly between $\mathcal{C}_1$ and $\mathcal{C}_4$.
Every vertex of $P_1 \cup \dots \cup P_4$ between $\mathcal{C}_2$ and $\mathcal{C}_3$ is an interior vertex of the rim journey, retaining both incident rim edges.

Each oriented journey $P_i$ has its right-hand side facing one of its two adjacent annular gaps; since each gap has only two sides, at least two distinct gaps contain a right-facing rim side.
Fix such a gap $G$ between two consecutive journeys $P_i, P_{i+1}$.
In the disk $G$, $\mathcal{C}_2$ separates the $\mathcal{C}_1$-end from the $\mathcal{C}_4$-end; by Lemma~\ref{lem:hex-indicator} (with $X = V(G) \cap \mathcal{C}_2$), there is a proper transverse crosscut $\tau_2 \subset \mathcal{C}_2$ joining $P_i$ to $P_{i+1}$.
In the subdisk of $G$ between $\tau_2$ and $\mathcal{C}_4$, $\mathcal{C}_3$ still separates the ends, giving a second proper transverse crosscut $\tau_3 \subset \mathcal{C}_3$ joining $P_i$ to $P_{i+1}$.
In the quadrilateral $Q_G$ bounded by $P_i, P_{i+1}, \tau_2, \tau_3$, no black path can connect $P_i$ to $P_{i+1}$: starting just after the last contact of a simple such path with the right-facing rim side, its first edge enters the open right-hand disk of $P$, and following it to its first subsequent contact with $P$ would produce a black right bypass of $P$, contradicting Lemma~\ref{lem:no-right-bypass}.
By Lemma~\ref{lem:hex-indicator}, $Q_G$ therefore contains a white path joining $\tau_2$ to $\tau_3$, which trims to a white arm across the middle annulus $\mathcal{A}_{\mathrm{mid}}$ between $\mathcal{C}_2$ and $\mathcal{C}_3$.

Repeating this in two distinct right-facing gaps gives two vertex-disjoint white arms $W_1, W_2$ across $\mathcal{A}_{\mathrm{mid}}$ (disjoint because gap boundaries consist of black vertices of $P_1, \dots, P_4$).
These white arms split $\mathcal{A}_{\mathrm{mid}}$ into two complementary sectors $S^{(1)}, S^{(2)}$.
Let $X^{(1)} := (P_1 \cup P_2 \cup P_3 \cup P_4) \cap S^{(1)}$; every path in $S^{(1)}$ joining $W_1$ to $W_2$ must meet $X^{(1)}$ (otherwise it would connect two distinct original gaps without touching $P_1 \cup \dots \cup P_4$), so Lemma~\ref{lem:hex-indicator} supplies a black crossing of $\mathcal{A}_{\mathrm{mid}}$ inside $X^{(1)} \subset S^{(1)}$, and similarly inside $S^{(2)}$.
On the other hand, trimming $P_1, \dots, P_4$ arbitrarily inside $\mathcal{A}_{\mathrm{mid}}$ produces four vertex-disjoint black arms across $\mathcal{A}_{\mathrm{mid}}$.
If these four black arms already meet both $S^{(1)}$ and $S^{(2)}$, keep all four; if all four lie in one sector (say $S^{(1)}$), retain three of them and take the black crossing constructed in $S^{(2)}$.
In either case we obtain four vertex-disjoint black arms and two vertex-disjoint white arms across $\mathcal{A}_{\mathrm{mid}}$ with at least one black arm in each sector between $W_1$ and $W_2$.
Selecting one black arm in each sector plus one extra black arm together with $W_1, W_2$ gives a witness for $A_{5, \sigma_5}(x; 6s, S/6)$, while the fourth black arm is a vertex-disjoint witness for $A_{1, B}(x; 6s, S/6)$.
Defining the purely local event
\[
E_{\mathrm{ret}}(x; s, S) := \big(A_{5, \sigma_5}(x; 6s, S/6) \mathbin{\square} A_{1, B}(x; 6s, S/6)\big) \cup \big(A_{5, \overline{\sigma}_5}(x; 6s, S/6) \mathbin{\square} A_{1, W}(x; 6s, S/6)\big),
\]
where $\overline{\sigma}_5 = (W, W, B, W, B)$, observe that $E_{\mathrm{ret}}(x; s, S)$ depends only on the site colors inside $B(x, S/6 + 2 d_{\max}) \subset B(x, S)$ and contains the near-return event for both black and white rims.
By Reimer's inequality (Theorem~\ref{thm:reimer}), Proposition~\ref{prop:five-arm}, and Proposition~\ref{prop:inf-vol-bessel}(1),
\[
\mathbb{P}\big(E_{\mathrm{ret}}(x; s, S)\big)
\le 2\,\alpha_5(6s, S/6)\,\alpha_1(6s, S/6)
\le C (s/S)^{2 + c_1},
\]
establishing~\eqref{eq:near-return}.
\end{proof}

\begin{lemma}[Facing arms and two-site gates]
\label{lem:two-site-gates}
\begin{enumerate}
\item \emph{(Facing arms)} If a black (resp.\ white) rim $P$ visits $B(x, s)$ and leaves $B(x, S)$ ($s + 2d_{\max} < S - 2d_{\max}$), then $B(x, S - 2d_{\max}) \setminus B(x, s + 2d_{\max})$ is crossed by both a black arm (along $P$) and a white arm.
\item \emph{(Two-site gates)} Let $\mathcal{A}$ be a finite triangulated annulus in $T$ bounded by two disjoint simple primal cycles $\mathcal{C}_{\mathrm{in}}, \mathcal{C}_{\mathrm{out}}$.
If the maximum number of vertex-disjoint black paths in $\mathcal{A}$ joining $\mathcal{C}_{\mathrm{in}}$ to $\mathcal{C}_{\mathrm{out}}$ (including disjoint endpoints) is at most $2$, then $\mathcal{A}$ contains an essential simple primal circuit separating $\mathcal{C}_{\mathrm{in}}$ from $\mathcal{C}_{\mathrm{out}}$ (possibly intersecting $\mathcal{C}_{\mathrm{in}} \cup \mathcal{C}_{\mathrm{out}}$) with at most $2$ black vertices.
The color-interchanged statement holds symmetrically.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Pick a directed edge $e_{\mathrm{in}}$ of the black rim $P$ incident to a vertex in $B(x, s)$ and a directed edge $e_{\mathrm{out}}$ of $P$ incident to a vertex outside $B(x, S)$.
Their tagged right-hand triangles have white facing third vertices $w_{\mathrm{in}} \in B(x, s + d_{\max})$ and $w_{\mathrm{out}} \notin B(x, S - d_{\max})$.
By Lemma~\ref{lem:component-rims}(1), all facing third vertices of the tagged right-hand triangles of $P$ belong to a single white cluster of $T$ (connected along the white bank of the full occupied dual circuit $L$, wrapping around any dead-end black branches attached to $P$ in its open right-hand disk).
Trimming a white primal path in $T$ from $w_{\mathrm{in}}$ to $w_{\mathrm{out}}$ yields a white arm across $B(x, S - 2d_{\max}) \setminus B(x, s + 2d_{\max})$.

(2) By Menger's vertex-connectivity theorem, there exists a cut set $K \subset V(\mathcal{A})$ of at most $2$ black vertices (possibly on $\mathcal{C}_{\mathrm{in}} \cup \mathcal{C}_{\mathrm{out}}$) intersecting every black path from $\mathcal{C}_{\mathrm{in}}$ to $\mathcal{C}_{\mathrm{out}}$.
Temporarily recolor $K$ white so that no black path joins $\mathcal{C}_{\mathrm{in}}$ to $\mathcal{C}_{\mathrm{out}}$.
Attach two black cap vertices $c_{\mathrm{in}}, c_{\mathrm{out}}$ fanned onto $\mathcal{C}_{\mathrm{in}}, \mathcal{C}_{\mathrm{out}}$ respectively to form a finite triangulated sphere; then $c_{\mathrm{in}}$ and $c_{\mathrm{out}}$ lie in distinct black clusters.
Consequently, at least one occupied dual circuit $L$ separates $c_{\mathrm{in}}$ from $c_{\mathrm{out}}$ (two vertices in the same component of the complement of all occupied dual circuits can be joined by a primal path using only primal edges whose dual edges are unoccupied, hence monochromatic).
The adjacent white primal walk along $L$ uses only vertices of $\mathcal{A}$ (avoiding the black caps $c_{\mathrm{in}}, c_{\mathrm{out}}$) and is homotopic to $L$ in $S^2 \setminus \{c_{\mathrm{in}}, c_{\mathrm{out}}\}$ (inside each triangle $t$ visited by $L$, $\overline{t} \setminus \{c_{\mathrm{in}}, c_{\mathrm{out}}\}$ is convex and contains both $L \cap \overline{t}$ and its white bank), hence has nonzero winding around $c_{\mathrm{in}}$.
Decomposing this closed walk into simple cycles yields an essential simple primal circuit in $\mathcal{A}$ that is entirely white after recoloring $K$; restoring the original colors of $K$ leaves at most $|K| \le 2$ black vertices on this circuit.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{1}

\bibitem{BollobasRiordan2010}
B\'ela Bollob\'as and Oliver Riordan.
\newblock Percolation on self-dual polygon configurations.
\newblock In {\em An Irregular Mind: Szemer\'edi is 70}, volume~21 of {\em
  Bolyai Society Mathematical Studies}, pages 131--217. Springer, 2010.
\newblock arXiv:1001.4674.

\bibitem{KSZ1998}
Harry Kesten, Vladas Sidoravicius, and Yu~Zhang.
\newblock Almost all words are seen in critical site percolation on the
  triangular lattice.
\newblock {\em Electronic Journal of Probability}, 3:Paper no.~10, 1--75, 1998.

\bibitem{KohlerSchindlerTassion2023}
Laurin K\"ohler-Schindler and Vincent Tassion.
\newblock Crossing probabilities for planar percolation.
\newblock {\em Duke Mathematical Journal}, 172(4):809--838, 2023.

\bibitem{Nolin2008}
Pierre Nolin.
\newblock Near-critical percolation in two dimensions.
\newblock {\em Electronic Journal of Probability}, 13:1562--1623, 2008.
\newblock arXiv:0711.4948.

\bibitem{OpenAIMath224}
{OpenAI Math}.
\newblock Cardy's formula for critical {P}oisson--{V}oronoi percolation, 2026.
\newblock Preprint (framework inspiration credited; all results in this paper
  are proved self-contained).

\bibitem{Reimer2000}
David Reimer.
\newblock Proof of the van den {B}erg--{K}esten conjecture.
\newblock {\em Combinatorics, Probability and Computing}, 9(1):27--32, 2000.

\bibitem{SchrammSmirnov2011}
Oded Schramm and Stanislav Smirnov.
\newblock On the scaling limits of planar percolation.
\newblock {\em The Annals of Probability}, 39(5):1768--1814, 2011.
\newblock With an Appendix by Christophe Garban; arXiv:1101.5820.

\bibitem{Tassion2016}
Vincent Tassion.
\newblock Crossing probabilities for {V}oronoi percolation.
\newblock {\em The Annals of Probability}, 44(5):3385--3398, 2016.

\end{thebibliography}
\end{document}